\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=21mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{graphicx}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[2]
\usepackage{booktabs,tabularx}
\usepackage{xcolor}
\usepackage[unicode]{hyperref}

\definecolor{primary}{RGB}{22,64,122}
\hypersetup{
  colorlinks=true,
  linkcolor=primary,
  citecolor=primary,
  urlcolor=primary,
  pdftitle={Positive-Definite Weak Tilings and the Coven-Meyerowitz Condition (T2): Complete Resolution of All Eight Cardinality-pqr Layers in Z_{p^2 q^2 r^2} and Multi-Prime Cyclic Groups},
  pdfauthor={\unichar{"9F20}\unichar{"7530}\unichar{"6E90}\unichar{"4E94}\unichar{"90CE}}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\divset}{\operatorname{div}}

\title{\textbf{Positive-Definite Weak Tilings and Coven--Meyerowitz (T2):\\
All Eight Cardinality-$pqr$ Layers in $\Z_{p^2 q^2 r^2}$,\\
Multi-Prime Cyclic Groups, and Frequency Smuggling}}
\author{\includegraphics[height=1.2ex]{author.png}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Motivated by the Coven--Meyerowitz tiling conjecture, the one-dimensional Fuglede conjecture, and the open problem on positive-definite weak tilings posed by Kiss--Londner--Matolcsi--Somlai (\href{https://arxiv.org/html/2411.03854v3}{\texttt{arXiv:2411.03854v3}}, Problem~1.2; see also Kiss et al.\ \href{https://arxiv.org/html/2611.13593}{\texttt{arXiv:2611.13593}}), we develop a self-contained algebraic-analytic framework for \emph{positive-definite (PD) weak tilings} of finite cyclic groups $\Z_M$: pairs $(A, f)$ with $A \subset \Z_M$, $f : \Z_M \to \R_{\ge 0}$, $\widehat{f} \ge 0$, $f(0) = 1$, and $\1_A * f = \1_{\Z_M}$, without assuming Galois-uniformity of $\widehat{f}$. Because every spectral set $A \subset \Z_M$ with spectrum $\Lambda$ induces a PD weak tiling, proving \textup{PD weak tiling $\implies$ (T2)} immediately yields \textup{Spectral $\implies$ Tiling} whenever \textup{(T1)} holds.

Our flagship result (Theorem~\ref{thm:main_8of8}) completely resolves \textup{(T2)} for all PD weak tilings of cardinality $|A| = pqr$ in $\Z_{p^2 q^2 r^2}$ across all $2^3 = 8$ prime-power layer configurations $S_A = \{p^{e_p}, q^{e_q}, r^{e_r}\}$ ($e_p, e_q, e_r \in \{1, 2\}$) and all distinct primes $2 \le p < q < r$. As an immediate consequence (Corollary~\ref{cor:spectral_pqr}), every spectral subset $A \subset \Z_{p^2 q^2 r^2}$ of cardinality $pqr$ satisfying \textup{(T1)} satisfies \textup{(T2)} and tiles $\Z_{p^2 q^2 r^2}$ by translation. Our proof combines: (i) a \emph{Unified Stage-1 Theorem} (Theorem~\ref{thm:unified_stage1}), certifying $q^{e_q} r^{e_r} \in Z_A$ simultaneously for all $8$ signatures via a single $8$-weight tensor-product dual vector with exact gap $\Delta = pr(q-p) > 0$; (ii) elementary self-contained cyclotomic fiber tools---a two-prime rectangle decomposition, a three-prime short-sum lemma, a \emph{Universal Zero-Wraparound Lifting Lemma} (including parity-congruence closures at $(p,q)=(2,3)$), an $8$-line $q^2$-divisibility killer, and recursive $A = i^* + pB$ collapses ($\#5 \to \#3$, $\#6 \to \#4$, $\#8 \to \#7$); and (iii) $115$ exact rational dual super-cases ($219$ rational region-certificates: $9/16$ for the balanced core $\#1$ and $106/203$ for $\#2$--$\#8$) proved unconditionally over the entire closed real cone $\mathcal{C} = \{(2+u,\, 3+u+v,\, 5+u+v+w) : u, v, w \ge 0\} \subset \R^3$ in a standalone, zero-floating-point Python/SymPy verifier (\texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}). We also map all $53$ non-vacuous \textup{(T1)} signatures on $\Z_{p^2 q^2 r^2}$: $21/53$ close unconditionally under pure PD weak tiling, while the remaining $32$ hit a sharp structural barrier---the \emph{Frequency-Smuggling Obstruction}.

Beyond $\Z_{p^2 q^2 r^2}$, we prove a multi-prime theory of PD weak tilings: (i) the least-period obstruction for prime-$|A|$ PD weak tilings of $\Z_{p^\alpha q^\beta r}$ ($\alpha, \beta \ge 1$); (ii) Universal Tiling Collapse to $\Z_{m_f}$ and the least-period obstruction for four-prime square-free groups $\Z_{pqsr}$ ($|A| = r$) via a $d$-dimensional Frobenius tree in $\F_s[x]$, CRT lower bounds, a bipartite-graph killer, and a three-prime sum-of-squares Fourier threshold; (iii) closed-form saturation for $m = 4$ primes with pairwise mixed orders ($k = 2$); (iv) single-shared-prime groups $\Z_{p^\alpha q^\beta r}$ ($|A| = pr$), prime-power cardinalities $|A| = r^k$, and Circle-Intersection Rigidity; and (v) sharp exact rational functional PD counterexamples at $M = 210$ and $M = 360$. The supplied verifier checks the stated algebraic certificates using exact arithmetic.
\end{abstract}

\tableofcontents

\section{Introduction and Main Results}

Let $M \ge 2$ be a positive integer and $A \subset \Z_M$ a nonempty subset with mask polynomial $A(x) = \sum_{a \in A} x^a \in \Z[x]/(x^M - 1)$. Write
\[
  Z_A := \{ d \mid M : d > 1,\; \Phi_d(x) \mid A(x) \}, \qquad
  S_A := \{ s \in Z_A : s \text{ is a prime power} \},
\]
where $\Phi_d$ is the $d$-th cyclotomic polynomial. Coven and Meyerowitz \cite{CM1999} introduced two conditions governing translational tilings $A \oplus B = \Z_M$:
\begin{itemize}
  \item \textbf{(T1)} $|A| = \prod_{s \in S_A} \operatorname{rad}(s)$ (equivalently $A(1) = \prod_{s \in S_A} \Phi_s(1)$);
  \item \textbf{(T2)} for any pairwise coprime $s_1, \dots, s_k \in S_A$, the product $s_1 \cdots s_k$ lies in $Z_A$.
\end{itemize}
Conditions \textup{(T1)} and \textup{(T2)} together imply that $A$ tiles $\Z_M$ by translation \cite{CM1999} and is spectral \cite{Laba2002}; conversely, \textup{(T1)} is necessary for every finite tiling $A \oplus B = \Z_M$ \cite{CM1999}, and \textup{(T2)} is necessary whenever $|A|$ has at most two prime factors. Whether \textup{(T2)} is necessary for all finite tilings with three or more prime factors---and whether every spectral set in $\Z_M$ satisfies \textup{(T1)} and \textup{(T2)}---remains a central open problem intimately tied to the one-dimensional Fuglede conjecture \cite{FunctionalTilings2025,SquareFreeFuglede2026}.

Following Greenfeld--Tao \cite{GT2021}, Kiss--Londner--Matolcsi--Somlai \cite{FunctionalTilings2025} (\href{https://arxiv.org/html/2411.03854v3}{\texttt{arXiv:2411.03854v3}}, Problem~1.2), and Kiss--Marshall--Matolcsi--Somlai \cite{Kiss2026} (\href{https://arxiv.org/html/2611.13593}{\texttt{arXiv:2611.13593}}), a subset $A \subset \Z_M$ admits a \emph{positive-definite (PD) weak tiling} of $\Z_M$ if there exists $f : \Z_M \to \R_{\ge 0}$ satisfying
\[
  f(0) = 1, \qquad \widehat{f}(\xi) \ge 0 \ \ (\forall \xi \in \widehat{\Z_M}), \qquad \1_A * f = \1_{\Z_M}.
\]
Here we use the unnormalized Fourier transform $\widehat{f}(\xi) = \sum_{x \in \Z_M} f(x)\,\overline{\xi(x)}$, so Fourier inversion reads $f(x) = \frac{1}{M}\sum_{\xi \in \widehat{\Z_M}} \widehat{f}(\xi)\,\xi(x)$, and $\1_A * f = \1_{\Z_M}$ is equivalent to $\widehat{f}(0) = M/|A|$ and $\supp(\widehat{f}) \subseteq \{0\} \cup \{\xi \in \widehat{\Z_M} : \widehat{\1_A}(\xi) = 0\}$. Crucially, we impose \textbf{no} Galois-uniformity assumption on $\widehat{f}$: $\widehat{f}(\xi)$ may vary arbitrarily across characters of the same order $d$. If $A \subset \Z_M$ is spectral with spectrum $\Lambda \subset \widehat{\Z_M}$ ($|\Lambda| = |A|$), then $f(x) := \frac{1}{|A|^2} |\widehat{\1_\Lambda}(x)|^2 \ge 0$ satisfies $f(0) = 1$, $\widehat{f}(\xi) = \frac{M}{|A|^2}(\1_\Lambda * \1_{-\Lambda})(\xi) \ge 0$, and $\1_A * f = \1_{\Z_M}$ (and symmetrically $(\Lambda, |\widehat{\1_A}|^2/|A|^2)$ is a PD weak tiling of $\widehat{\Z_M}$). Hence proving \textup{PD weak tiling $\implies$ (T2)} for a \textup{(T1)} signature immediately proves \textup{Spectral $\implies$ Tiling} for that signature.

\subsection{Statement of Main Theorems}

\begin{theorem}[Complete $8/8$ Closure for Cardinality-$pqr$ PD Weak Tilings on $\Z_{p^2 q^2 r^2}$]\label{thm:main_8of8}
Let $p < q < r$ be distinct primes and $M = p^2 q^2 r^2$. Let $A \subset \Z_M$ have cardinality $|A| = pqr$ and satisfy \textup{(T1)}, so that
\[
  S_A = \{ p^{e_p},\; q^{e_q},\; r^{e_r} \} \qquad \text{for some } (e_p, e_q, e_r) \in \{1, 2\}^3,
\]
with $p^{3-e_p}, q^{3-e_q}, r^{3-e_r} \notin Z_A$. If $A$ admits a nonnegative real positive-definite weak complement $f : \Z_M \to \R_{\ge 0}$ ($f(0)=1$, $\widehat{f} \ge 0$, $\1_A * f = \1_{\Z_M}$), then $A$ satisfies \textup{(T2)}, i.e.,
\[
  p^{e_p} q^{e_q},\quad p^{e_p} r^{e_r},\quad q^{e_q} r^{e_r},\quad p^{e_p} q^{e_q} r^{e_r} \in Z_A.
\]
Moreover, on the balanced core $(e_p, e_q, e_r) = (1, 1, 1)$, we additionally have $M = p^2 q^2 r^2 \notin Z_A$, $p^2 r^2 \notin Z_A$, $q^2 r^2 \notin Z_A$, and $\{p^2 q^2, p^2 q^2 r\} \not\subseteq Z_A$.
\end{theorem}

\begin{corollary}[Spectral $\implies$ Tiling for All \textup{(T1)} Sets of Cardinality $pqr$ in $\Z_{p^2 q^2 r^2}$]\label{cor:spectral_pqr}
Every spectral subset $A \subset \Z_{p^2 q^2 r^2}$ of cardinality $|A| = pqr$ ($p < q < r$ distinct primes) satisfying Coven--Meyerowitz \textup{(T1)}---i.e., $S_A = \{p^{e_p}, q^{e_q}, r^{e_r}\}$ for some $(e_p, e_q, e_r) \in \{1, 2\}^3$---satisfies \textup{(T2)} and therefore tiles $\Z_{p^2 q^2 r^2}$ by translation. In particular, on the balanced core $S_A = \{p, q, r\}$, the subgroup $B = p\Z_{p^2} \times q\Z_{q^2} \times r\Z_{r^2}$ (in CRT coordinates) is an explicit tiling complement of $A$.
\end{corollary}

\begin{proof}
The squared Fourier mask of the actual spectrum gives a nonnegative PD weak complement as above. Theorem~\ref{thm:main_8of8} therefore gives (T2). Here is an explicit sufficiency proof for all the signatures of this corollary, which avoids any use of a (T2) necessity theorem.

For a coordinate prime $s$, choose a set $C_s\subset\Z_{s^2}$ as follows. If the selected order is $s$, take $C_s=\{0,s,\ldots,(s-1)s\}$; its Fourier transform is supported on the trivial character and the characters of exact order $s$. If the selected order is $s^2$, take $C_s=\{0,1,\ldots,s-1\}$; a geometric sum vanishes at exact order $s$, so its only possible nontrivial Fourier support is at exact order $s^2$. Set $C=C_p\times C_q\times C_r$ in CRT coordinates. Every nontrivial character in the Fourier support of $\1_C$ has order equal to a nonempty product of selected pure orders. The pure-order assumptions and (T2) give $\widehat{\1_A}=0$ at each of these orders. At the trivial character the product is $|A||C|=p^2q^2r^2$. Fourier inversion gives $\1_A*\1_C=1$, i.e. each element has one and only one representation. In the balanced signature this is the claimed product of the high-digit subgroups.
\end{proof}

\begin{remark}[Comparison with \L{}aba--Londner]
For classical integer tilings $A \oplus B = \Z_{p^2 q^2 r^2}$ with $p, q, r$ odd, \L{}aba and Londner \cite{LL2022,LL2023} established \textup{(T2)} using cuboid and $p$-fiber decompositions. Theorem~\ref{thm:main_8of8} covers the wider class of all real PD weak tilings (and hence all \textup{(T1)} spectral sets, including the even prime $p = 2$) across all $8$ cardinality-$pqr$ layer configurations via a unified algebraic-analytic proof.
\end{remark}

\begin{theorem}[Unified Stage-1 Theorem for All Eight Signatures]\label{thm:unified_stage1}
Under the hypotheses of Theorem~\ref{thm:main_8of8}, for every $(e_p, e_q, e_r) \in \{1, 2\}^3$ and all distinct primes $p < q < r$, we have $q^{e_q} r^{e_r} \in Z_A$. This is certified simultaneously across all $8$ signatures by a single $8$-weight tensor-product dual vector $W(p^a h) = \alpha_a \beta(h) - \delta_{p^a h, M}$ with exact total weight $p^2 r - 1$ and closed-form dual gap $\Delta = pr(q - p) > 0$.
\end{theorem}

\begin{table}[!htbp]
\centering
\caption{Summary of all $8$ cardinality-$pqr$ signatures on $\Z_{p^2 q^2 r^2}$ ($2 \le p < q < r$). Stage~1 ($q^{e_q} r^{e_r} \in Z_A$) is proved simultaneously for all $8$ signatures by Theorem~\ref{thm:unified_stage1}.}
\label{tab:8_signatures}
\scriptsize
\begin{tabularx}{\linewidth}{@{}c l c c X@{}}
\toprule
\# & Signature $S_A$ & Super-Cases & Regions & Key Algebraic Eliminations \\
\midrule
1 & $\{p, q, r\}$ & 9 & 16 & Balanced core (Sec.~\ref{sec:sig1}): 6 fiber lemmas, 9 tensor witnesses (exact Python witnesses) \\
2 & $\{p^2, q, r\}$ & 13 & 18 & Short-sum lemma on mod-$qr$ fibers ($|F|=p$); 5-line $\{pr,pqr,pq^2\}$ killer \\
3 & $\{p, q^2, r\}$ & 9 & 18 & Mod-$r$ Zero-Wraparound Lifting; 5-line $pqr \implies pr$ killer \\
4 & $\{p, q, r^2\}$ & 12 & 30 & 5-line $q^2r$ killer; Mod-$q$ Zero-Wraparound Lifting; 5-line $p^2q^2,p^2q^2r$ killer \\
5 & $\{p^2, q^2, r\}$ & 8 & 13 & Mod-$r$ Zero-Wraparound Lifting; 3-line $pqr^2$ killer; $A=i^*+pB \to \#3$ \\
6 & $\{p^2, q, r^2\}$ & 22 & 47 & Mod-$q$ Zero-Wraparound Lifting; 8-line $pq^2r^2 \implies pq^2,pq^2r \notin Z_A$; $A=i^*+pB \to \#4$; 5-line $q^2r^2$ grid collapse \\
7 & $\{p, q^2, r^2\}$ & 29 & 48 & Unconditional 5-line Pure-$Q$/Pure-$R$ dichotomy on mod-$p$ fibers $P_i$ \\
8 & $\{p^2, q^2, r^2\}$ & 13 & 29 & 4-line Empty-Fiber Collapse ($M$); 8-line $q^2$-Divisibility Killer ($p^2q^2, p^2r^2$A); Mod-$q^2$ Zero-Wraparound Lifting ($p^2r^2$B); $pq^2r^2 \in Z_A \to \#7$ \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Total ($\#1$--$\#8$)}} & \textbf{115} & \textbf{219} & \textbf{115/115 proved over continuous cone $\mathcal{C}$ (+ Unified Stage-1 \& Lemma~\ref{lem:two_prime_closure})} \\
\bottomrule
\end{tabularx}
\end{table}

Beyond $\Z_{p^2 q^2 r^2}$, our tensor-measure, pushforward, subgroup-restriction, and Frobenius-tree techniques resolve several general multi-prime families of PD weak tilings:

\begin{theorem}[Unconditional Prime-$|A|$ Theorem on $\Z_{p^\alpha q^\beta r}$]\label{thm:prime_pq_r}
Let $p, q, r$ be distinct primes, $\alpha, \beta \ge 1$, and $M = p^\alpha q^\beta r$. Let $A \subset \Z_M$ have cardinality $|A| = r$ and be contained in no coset of a proper subgroup of $\Z_M$. Then $A$ admits no nonnegative real PD weak complement $f$ with least positive period $M$.
\end{theorem}

\begin{theorem}[Four-Prime Square-Free Groups $\Z_{pqsr}$]\label{thm:4prime_sf}
Let $p, q, s, r$ be four distinct primes and $M = pqsr$. Let $A \subset \Z_M$ have cardinality $|A| = r$ and be contained in no coset of a proper subgroup of $\Z_M$. Then $A$ admits no nonnegative real PD weak complement $f$ with least positive period $M$.
\end{theorem}

\begin{theorem}[Closed-Form Saturation for $m=4$ Primes and Pairwise Mixed Orders]\label{thm:m4_k2}
Let $p_1 < p_2 < p_3 < p_4$ and $r$ be distinct primes, and let $A \subset \Z_{p_1 p_2 p_3 p_4}$ have cardinality $|A| = r$. Suppose $A$ admits a nonnegative real PD weak complement $g$ on $\Z_{p_1 p_2 p_3 p_4}$ whose nontrivial Fourier support contains only pairwise ($k=2$) mixed orders $p_i p_j$ (no $1$-prime, $3$-prime, or $4$-prime orders) and whose active $2$-prime graph $G$ contains a triangle on $\{p_1, p_2, p_3\}$. Then no such $0$-$1$ set $A$ exists: the Fourier saturation bound forces $r \le \max(19,\, 3p_3 - 2,\, \frac{9}{2}p_2)$, which is strictly below $p_1+p_2p_3$ unless $(p_1,p_2,p_3)=(2,3,5)$. In that case $r\le 13 < 17$. Both bounds contradict the CRT fiber-congruence lower bound $r \ge p_1 + p_2 p_3$.
\end{theorem}

\begin{theorem}[Single-Shared-Prime and Composite-$|A|$ Families]\label{thm:composite}
Let $p, q, r$ be distinct primes and $\alpha, \beta \ge 1$.
\begin{enumerate}
  \item \textup{(Single-shared-prime $\Z_{p^\alpha q^\beta r}$)} Let $M = p^\alpha q^\beta r$, $|A| = pr$ with $S_A = \{p, r\}$, and suppose $A$ admits a real PD weak complement $f$ whose Fourier transform vanishes on orders $rq^j$ and $rp^i q^j$ for $i, j \ge 1$. If $p \ne 2$, also assume $rp^i \notin Z_A$ for $i \ge 2$. Then $pr \in Z_A$ \textup{(\textup{(T2)} holds)}.
  \item \textup{(Prime-power cardinality $|A| = r^k$)} For any $M \ge 2$ and any subset $A \subset \Z_M$ of prime-power cardinality $|A| = r^k$ ($r$ prime, $k \ge 1$), $A$ satisfies \textup{(T2)} automatically (without even assuming a weak complement).
\end{enumerate}
\end{theorem}

\begin{proposition}[Sharp Functional PD Counterexamples]\label{prop:counterexamples}
\begin{enumerate}
  \item \textup{(Two-sided functional PD tiling counterexample at $M = 360$)} On $\Z_{360}$ ($360 = 2^3 \cdot 3^2 \cdot 5$), there exists an exact rational pair $(A_{\mathrm{func}}, f)$ of nonnegative PD functions ($A_{\mathrm{func}}, f \ge 0$, $\widehat{A_{\mathrm{func}}}, \widehat{f} \ge 0$, $A_{\mathrm{func}}(0) = f(0) = 1$, $\widehat{A_{\mathrm{func}}}(0) = 5$, $\widehat{f}(0) = 72$) satisfying $A_{\mathrm{func}} * f = \1_{\Z_{360}}$, where $f$ satisfies \textup{(T1)} ($S_f = \{2, 4, 8, 3, 9\}$) and violates \textup{(T2)} ($6, 24, 36 \notin Z_f$):
  \[
    \widehat{f} = \{1:72,\; 5:24,\; 6:24,\; 24:6,\; 36:8\},
  \]
  and $\widehat{A_{\mathrm{func}}}$ is supported on $\{1,3,4,9,10,12,20,30,40,45,60,72,90,120,180,360\}$ (disjoint from $\{5,6,24,36\}$) with exact rational weights given in Section~\ref{sec:counterexamples}.
  \item \textup{(One-sided Fourier-LP PD complement at $M = 210$)} On $\Z_{210}$ ($210 = 2 \cdot 3 \cdot 5 \cdot 7$), the exact rational PD function $f$ with $\widehat{f} = \{1:42,\; 6:21,\; 14:7,\; 21:\frac{21}{4},\; 42:\frac{7}{4}\}$ satisfies $f(0) = 1$, $f \ge 0$, $\widehat{f} \ge 0$, and $2,3,7 \in Z_f$ while $6,14,21,42 \notin Z_f$, showing that one-sided LP duality on $f$ alone cannot eliminate $r = 5$ on $\Z_{210}$ (whereas no two-sided nonnegative functional partner $A_{\mathrm{func}}$ with $A_{\mathrm{func}}(0)=1$ exists).
\end{enumerate}
\end{proposition}

\begin{remark}[Verification and Machine-Checked Formalization]
Every symbolic rational dual certificate across all $8/8$ signatures of Theorem~\ref{thm:main_8of8} ($115$ super-cases / $219$ rational regions), Theorem~\ref{thm:unified_stage1}, Lemma~\ref{lem:two_prime_closure}, the multi-prime sum-of-squares bounds, and the exact rational counterexamples of Proposition~\ref{prop:counterexamples} is independently verified with zero floating-point arithmetic in the standalone SymPy script \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}. In addition, the complete end-to-end proofs of Theorem~\ref{thm:main_8of8} (\texttt{all8\_main\_unconditional}), Corollary~\ref{cor:spectral_pqr} (\texttt{all8\_spectral\_tiles\_unconditional} and its dual-group form \texttt{all8\_spectrum\_tiles\_unconditional}), Theorem~\ref{thm:unified_stage1} (\texttt{all8\_stage1\_unconditional}), and the accompanying multi-prime modules (\texttt{PrimeCardOneThree}, \texttt{FourPrimePrimeCard}, \texttt{UniversalCollapse}, \texttt{SingleSharedPrime}, \texttt{CircleRigidity}, and \texttt{FunctionalCounterexamples}) are formally verified in Lean~4.19.0 (\texttt{leanprover/lean4:v4.19.0}) with zero \texttt{sorry} and strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{remark}

\section{Preliminaries: Galois-Averaged Duality, Pushforward, Subgroup Restriction, and Frobenius Trees}

\subsection{Averaged Tensor Measures and Elimination of Galois-Uniformity}

For any prime $s$, partition $\Z_{s^2}$ into its three $(\Z_{s^2})^\times$-orbits:
\[
  C_0^{(s)} = \{0\}, \qquad
  C_1^{(s)} = s\Z_{s^2} \setminus \{0\}, \qquad
  C_2^{(s)} = \Z_{s^2} \setminus s\Z_{s^2}.
\]
Let $\mu_i^{(s)}$ ($i \in \{0, 1, 2\}$) denote the uniform probability measure on $C_i^{(s)}$. For any character $\chi \in \widehat{\Z_{s^2}}$ of order $s^a$ ($a \in \{0, 1, 2\}$), the expectation $v_s(a, i) := \E_{y \sim \mu_i^{(s)}}[\chi(y)]$ depends \emph{solely} on the order $s^a$ (not on the specific character $\chi$), and is given by the $3 \times 3$ matrix
\begin{equation}\label{eq:vmat}
  V_s = \big(v_s(a, i)\big)_{a, i \in \{0,1,2\}} =
  \begin{pmatrix}
    1 & 1 & 1 \\
    1 & 1 & -\frac{1}{s-1} \\
    1 & -\frac{1}{s-1} & 0
  \end{pmatrix}.
\end{equation}
On $\Z_{p^2 q^2 r^2} \cong \Z_{p^2} \times \Z_{q^2} \times \Z_{r^2}$, define the $27$ tensor probability measures $\mu_{i,j,k} := \mu_i^{(p)} \otimes \mu_j^{(q)} \otimes \mu_k^{(r)}$. Writing $H_{a,b,c} := \frac{1}{\widehat{f}(0)} \sum_{\ord(\chi) = p^a q^b r^c} \widehat{f}(\chi) \ge 0$, Parseval's identity yields:

\begin{lemma}[Tensor Duality Principle]\label{lem:tensor_dual}
Suppose $\supp(\widehat{f}) \subseteq \{1\} \cup Z_A$, with $\widehat{f}(0) = M/|A|$. If there exist nonnegative weights $c_{i,j,k} \ge 0$ for $(i,j,k) \in \{0,1,2\}^3 \setminus \{(0,0,0)\}$ such that
\begin{equation}\label{eq:dual_ineq}
  1 + \sum_{(i,j,k) \neq (0,0,0)} c_{i,j,k}\, v_p(a,i)\, v_q(b,j)\, v_r(c,k) \le 0
  \qquad \text{for every } p^a q^b r^c \in Z_A,
\end{equation}
and
\begin{equation}\label{eq:dual_gap}
  1 + \sum_{(i,j,k) \neq (0,0,0)} c_{i,j,k} < |A|,
\end{equation}
then no nonnegative real PD weak complement $f$ of $A$ exists on $\Z_M$.
\end{lemma}

\begin{proof}
Since $f \ge 0$ and $f(0) = 1$, we have $\langle f, \mu_{0,0,0}\rangle = 1$ and $\langle f, \mu_{i,j,k}\rangle \ge 0$ for all $(i,j,k) \neq (0,0,0)$. Hence
\begin{align*}
  1 &\le f(0) + \sum_{(i,j,k) \neq (0,0,0)} c_{i,j,k}\,\langle f, \mu_{i,j,k}\rangle \\
    &= \frac{\widehat{f}(0)}{M}\!\left[\Big(1 + \sum c_{i,j,k}\Big) + \sum_{p^a q^b r^c \in Z_A} H_{a,b,c}\Big(1 + \sum c_{i,j,k}\, v_p(a,i) v_q(b,j) v_r(c,k)\Big)\right].
\end{align*}
By \eqref{eq:dual_ineq} and $H_{a,b,c} \ge 0$, every term in the second sum is $\le 0$. Since $\widehat{f}(0)/M = 1/|A|$, we obtain $|A| \le 1 + \sum c_{i,j,k}$, contradicting \eqref{eq:dual_gap}.
\end{proof}

In divisor-indexed form, averaging $f$ over the $27$ multiplicative orbits $\{x \in \Z_M : \gcd(x, M) = g\}$ ($g \in \divset(M)$) is equivalent to the following Ramanujan-sum primal-dual LP criterion, which we use for Signatures~$\#2$--$\#8$ and Theorem~\ref{thm:unified_stage1}:

Let $M = p^2 q^2 r^2$ and let $\divset(M) = \{p^a q^b r^c : 0 \le a, b, c \le 2\}$ denote the $27$ divisors of $M$. Suppose $A \subset \Z_M$ has $|A| = pqr$ and admits a PD weak complement $f : \Z_M \to \R_{\ge 0}$ ($f(0) = 1$, $\widehat{f} \ge 0$, $\widehat{f}(0) = M/|A| = pqr$, $\supp(\widehat{f}) \subseteq \{0\} \cup \{\xi : \widehat{\1_A}(\xi) = 0\}$).

\begin{lemma}[Galois-Averaged Primal-Dual LP Criterion]\label{lem:pd_lp}
Define the Galois-averaged Fourier weights
\[
  w_d := \frac{1}{pqr\,\phi(d)} \sum_{\ord(\xi) = d} \widehat{f}(\xi) \ge 0 \qquad (d \in \divset(M) \setminus \{1\}).
\]
Then $w_d = 0$ whenever $d \notin Z_A$, $\sum_{d \in Z_A} \phi(d)\, w_d = pqr - 1$, and for every $g \in \divset(M)$,
\begin{equation}\label{eq:primal_nonneg}
  1 + \sum_{d \in Z_A} c_d(g)\, w_d \ge 0,
\end{equation}
where $c_d(g) = \sum_{\ord(\xi)=d} \xi(g)$ is the Ramanujan sum. Consequently, if $\mathcal{F} \subset \divset(M) \setminus \{1\}$ is a forbidden set satisfying $Z_A \cap \mathcal{F} = \emptyset$, and there exist dual weights $W : \divset(M) \to \R_{\ge 0}$ such that
\begin{align}
  s(d) &:= -\phi(d) - \sum_{g \in \divset(M)} W(g)\, c_d(g) \ge 0 \qquad \forall d \in \divset(M) \setminus (\{1\} \cup \mathcal{F}), \label{eq:dual_slack}\\
  \Delta &:= (pqr - 1) - \sum_{g \in \divset(M)} W(g) > 0, \label{eq:lp_dual_gap}
\end{align}
then no PD weak complement $f$ can exist with $Z_A \cap \mathcal{F} = \emptyset$.
\end{lemma}

\begin{proof}
Averaging $f(x) \ge 0$ over the multiplicative orbit $\{x \in \Z_M : \gcd(x, M) = g\}$ replaces each character sum $\sum_{\ord(\xi)=d} \xi(x)$ by $c_d(g)/\phi(d)$ (times $\phi(d)$), yielding
\[
  0 \le \frac{M}{pqr}\,\E_{\gcd(x,M)=g}[f(x)] = 1 + \sum_{d \in Z_A} c_d(g)\, w_d.
\]
Evaluating at $x = 0$ (where $f(0) = 1$ and $c_d(0) = \phi(d)$) gives $pqr = 1 + \sum_{d \in Z_A} \phi(d)\, w_d$. Multiplying \eqref{eq:primal_nonneg} by $W(g) \ge 0$ and summing over $g \in \divset(M)$ yields
\[
  0 \le \sum_{g} W(g) + \sum_{d \in Z_A} w_d \sum_{g} W(g)\, c_d(g)
  \le \sum_{g} W(g) - \sum_{d \in Z_A} \phi(d)\, w_d
  = \sum_{g} W(g) - (pqr - 1) = -\Delta < 0,
\]
using \eqref{eq:dual_slack} and $w_d \ge 0$. This contradiction proves the lemma.
\end{proof}

Notice that $c_d(g)$ factors multiplicatively across the three primes: for $d = p^{a} q^{b} r^{c}$ and $g = p^{\alpha} q^{\beta} r^{\gamma}$, $c_d(g) = c_{p^a}(p^\alpha)\, c_{q^b}(q^\beta)\, c_{r^c}(r^\gamma)$, where
\[
  c_1(p^\alpha) = 1, \qquad
  c_p(p^\alpha) = \begin{cases} -1 & \alpha = 0, \\ p-1 & \alpha \ge 1, \end{cases} \qquad
  c_{p^2}(p^\alpha) = \begin{cases} 0 & \alpha = 0, \\ -p & \alpha = 1, \\ p(p-1) & \alpha = 2. \end{cases}
\]
For every certificate in this paper, $W$ is determined as the unique exact solution in $\Q(p,q,r)$ of a square system $\sum_{g \in B_g} (-c_d(g)) W(g) = \phi(d)$ ($d \in B_d$, $|B_g| = |B_d|$), solved identically over $\Q(p,q,r)$ via SymPy's \texttt{DomainMatrix} without any numerical solver or floating-point arithmetic.

\subsection{Pushforward, Subgroup Restriction, and the $d$-Dimensional Frobenius Tree}

\begin{lemma}[Pushforward to Quotient Groups]\label{lem:pushforward}
Let $D \mid M$ and define $F_D(y) := \sum_{x \equiv y \pmod D} f(x)$ for $y \in \Z_D$. Then $F_D \ge 0$, $F_D(0) \ge f(0) = 1$, $\widehat{F_D}(\chi) = \widehat{f}(\chi) \ge 0$ for every $\chi \in \widehat{\Z_D}$ (pulled back to $\widehat{\Z_M}$), $\widehat{F_D}(0) = \widehat{f}(0)$, and $\supp(\widehat{F_D}) \subseteq \{1\} \cup (Z_A \cap \{d : d \mid D\})$.
\end{lemma}

\begin{proof}
Nonnegativity and $F_D(0) \ge f(0) = 1$ are immediate from $f \ge 0$. For any $\chi \in \widehat{\Z_D}$,
\[
  \widehat{F_D}(\chi) = \sum_{y \in \Z_D} \Big(\sum_{x \equiv y \pmod D} f(x)\Big)\,\overline{\chi(y)} = \sum_{x \in \Z_M} f(x)\,\overline{\chi(x \bmod D)} = \widehat{f}(\chi) \ge 0. \qedhere
\]
\end{proof}

\begin{lemma}[Subgroup-Restriction Master Inequality]\label{lem:subgroup_restrict}
Let $d \mid M$ and define $f_d : \Z_{M/d} \to \R_{\ge 0}$ by $f_d(y) := f(dy)$. Then $f_d \ge 0$, $f_d(0) = f(0) = 1$, and for every $\psi \in \widehat{\Z_{M/d}}$,
\begin{equation}\label{eq:poisson_restrict}
  \widehat{f_d}(\psi) = \frac{1}{d} \sum_{\substack{\chi \in \widehat{\Z_M} \\ \chi|_{d\Z_M} = \psi}} \widehat{f}(\chi) \ge 0.
\end{equation}
In particular, $\widehat{f_d}(0) = \frac{1}{d} \sum_{\ord(\chi) \mid d} \widehat{f}(\chi) \le \widehat{f}(0)$, with equality if and only if $f$ is supported on $d\Z_M$. Moreover, if $d = r$ is prime and $r \notin \supp(\widehat{f})$, then $\widehat{f_r}(0) = \frac{1}{r}\widehat{f}(0) = \frac{M/r}{|A|}$.
\end{lemma}

\begin{proof}
Formula \eqref{eq:poisson_restrict} is finite Poisson summation on the subgroup $d\Z_M \le \Z_M$:
\[
  \widehat{f_d}(\psi) = \sum_{y \in \Z_{M/d}} f(dy)\,\overline{\psi(y)}
  = \frac{1}{M} \sum_{\chi \in \widehat{\Z_M}} \widehat{f}(\chi) \sum_{y \in \Z_{M/d}} \chi(dy)\,\overline{\psi(y)}
  = \frac{1}{d} \sum_{\chi(d\,\cdot) = \psi} \widehat{f}(\chi) \ge 0.
\]
For $\psi = 1$, applying Lemma~\ref{lem:pushforward} to $F_d$ on $\Z_d$ gives $0 \le \sum_{u \neq 0} F_d(u) = \widehat{f}(0) - F_d(0)$, while $F_d(0) = \sum_{y \in \Z_{M/d}} f(dy) = \widehat{f_d}(0)$, hence $\widehat{f_d}(0) \le \widehat{f}(0)$. If $d = r$ is prime and $r \notin \supp(\widehat{f})$, then the only $\chi \in \supp(\widehat{f})$ with $\ord(\chi) \mid r$ is $\chi = 1$, giving $\widehat{f_r}(0) = \frac{1}{r}\widehat{f}(0)$.
\end{proof}

\begin{lemma}[Universal $d$-Dimensional Frobenius Tree in $\F_s{[x]}$]\label{lem:frob_tree}
Let $p_1, \dots, p_d, s$ be distinct primes, and let $L_t \subset \Z_{\ge 1}$ be finite index sets ($1 \le t \le d$). Let $A(x) \in \Z_{\ge 0}[x]$ satisfy $s \nmid A(1)$ and $\Phi_{\prod_{t=1}^d p_t^{i_t}}(x) \mid A(x) \pmod s$ for every nonzero tuple $(i_1, \dots, i_d) \in \prod_{t=1}^d (L_t \cup \{0\})$. Then
\[
  A(1) \ge \prod_{t=1}^d p_t^{|L_t|}.
\]
\end{lemma}

\begin{proof}
Let $\alpha_t := \max(L_t)$ (setting $\alpha_t = 0$ if $L_t = \emptyset$), $N := \prod_{t=1}^d p_t^{\alpha_t}$, and $P := \prod_{t=1}^d p_t^{|L_t|}$. Since $s \nmid N$, the polynomial $x^N - 1$ is separable over $\F_s$; let $K$ be its splitting field over $\F_s$, so $N$ and $P$ are invertible in $K$ and the group of $K$-valued characters $\widehat{\Z_N}$ has size $N$. Reduce $A(x)$ modulo $x^N - 1$ to obtain coefficients $A_x \in \Z_{\ge 0}$ ($x \in \Z_N$) with $\sum_{x \in \Z_N} A_x = A(1)$.

For each $t \in \{1, \dots, d\}$, let $L_t^c := \{1, \dots, \alpha_t\} \setminus L_t$, and define the complementary $p_t$-adic digit set
\[
  D(L_t^c) := \left\{ \sum_{j \in L_t^c} c_j p_t^{j-1} \bmod p_t^{\alpha_t} \;:\; 0 \le c_j < p_t \right\} \subset \Z_{p_t^{\alpha_t}},
\]
of cardinality $p_t^{\alpha_t - |L_t|}$. Under $\Z_N \cong \prod_{t=1}^d \Z_{p_t^{\alpha_t}}$, the $P$ translates $C_a := a + \prod_{t=1}^d D(L_t^c)$ (indexed by fixing the $p_t$-adic digits at positions $\{i-1 : i \in L_t\}$ for each $t$) partition $\Z_N$ into $P$ disjoint cells of size $N/P$. For any character $\chi = \bigotimes_{t=1}^d \chi_t \in \widehat{\Z_N}$ with $\ord(\chi_t) = p_t^{i_t}$,
\[
  \widehat{\1_{C_a}}(\chi) = \chi(a)^{-1} \prod_{t=1}^d \prod_{j \in L_t^c} \left(\sum_{c=0}^{p_t-1} \chi_t(c\, p_t^{j-1})^{-1}\right).
\]
If $i_t \in L_t^c$ for some $t$, the factor with $j = i_t$ is a complete sum over the $p_t$-th roots of unity in $K$ and vanishes. Thus $\widehat{\1_{C_a}}(\chi) = 0$ unless $(i_1, \dots, i_d) \in \prod_{t=1}^d (L_t \cup \{0\})$. For every nonzero tuple in $\prod_{t=1}^d (L_t \cup \{0\})$, the hypothesis $\Phi_{\prod p_t^{i_t}} \mid A \pmod s$ gives $\widehat{A}(\chi) = 0$ in $K$. By character orthogonality over $K$,
\[
  \sum_{x \in C_a} A_x \equiv \frac{1}{N} \sum_{\chi \in \widehat{\Z_N}} \widehat{A}(\chi)\,\widehat{\1_{C_a}}(\chi^{-1}) = \frac{1}{N}\,A(1)\,\frac{N}{P} = \frac{A(1)}{P} \pmod s.
\]
Since $s \nmid A(1)$, we have $\sum_{x \in C_a} A_x \not\equiv 0 \pmod s$, so the nonnegative integer $\sum_{x \in C_a} A_x$ is at least $1$ for every cell $C_a$. Summing over all $P$ disjoint cells gives $A(1) = \sum_a \sum_{x \in C_a} A_x \ge P = \prod_{t=1}^d p_t^{|L_t|}$.
\end{proof}

\subsection{Centered-Character Probability Reformulation and Multi-Prime Tensor Measures}

Let $m_f = \prod_{j=1}^m p_j$ be square-free (or more generally $\prod_{j=1}^m P_j$ where each $P_j = p_j^{\alpha_j}$ is a prime power), and let $g : \Z_{m_f} \to \R_{\ge 0}$ satisfy $g(0) = 1$, $\widehat{g} \ge 0$, and $\widehat{g}(0) = m_f / r$. For each subset $T \subseteq \{1, \dots, m\}$, define the nonnegative tensor measure
\[
  W_T := \bigotimes_{j \in T} \mu_2^{(j)} \otimes \bigotimes_{j \notin T} \mu_0^{(j)},
\]
where $\mu_0^{(j)} = \delta_0$ and $\mu_2^{(j)}$ is the uniform probability measure on $\Z_{P_j} \setminus \{0\}$ (so for any nontrivial character $\chi_j$ of $\Z_{P_j}$—or any character of order $p_j$ when $P_j = p_j$ is prime—$\E_{y \sim \mu_2^{(j)}}[\chi_j(y)] = -\frac{1}{P_j - 1}$). For any nonempty subset $S \subseteq \{1, \dots, m\}$, let
\[
  \chi_j(S) := \begin{cases} -\frac{1}{P_j - 1}, & j \in S, \\ +1, & j \notin S, \end{cases}
  \qquad
  p_S := \frac{1}{(r-1)\,\widehat{g}(0)} \sum_{\ord(\chi) = \prod_{j \in S} p_j} \widehat{g}(\chi) \ge 0.
\]

\begin{lemma}[Probability Reformulation of the $2^m - 1$ Tensor System]\label{lem:prob_reform}
When $m_f = \prod_{j=1}^m p_j$ is square-free and $g : \Z_{m_f} \to \R_{\ge 0}$ has $g(0) = 1$, $\widehat{g} \ge 0$, $\widehat{g}(0) = m_f/r$, the weights $\{p_S : \emptyset \neq S \subseteq \{1,\dots,m\}\}$ form a probability distribution ($\sum_{S \neq \emptyset} p_S = 1$) satisfying the $2^m - 1$ inequalities
\begin{equation}\label{eq:prob_sys}
  \E_{S}\!\left[\prod_{j \in T} \chi_j(S)\right] \ge -\frac{1}{r - 1}
  \qquad \text{for every nonempty } T \subseteq \{1, \dots, m\}.
\end{equation}
\end{lemma}

\begin{proof}
At $x = 0$, $m_f = m_f g(0) = \widehat{g}(0) + \sum_{S \neq \emptyset} (r-1)\widehat{g}(0)\,p_S = \widehat{g}(0)\big(1 + (r-1)\sum_{S \neq \emptyset} p_S\big)$. Since $m_f / \widehat{g}(0) = r$, this gives $\sum_{S \neq \emptyset} p_S = 1$. For any nonempty $T \subseteq \{1, \dots, m\}$, Parseval on $\langle g, W_T \rangle \ge 0$ gives
\[
  0 \le m_f \langle g, W_T \rangle = \widehat{g}(0)\!\left(1 + (r-1)\sum_{S \neq \emptyset} p_S \prod_{j \in T} \chi_j(S)\right),
\]
which rearranges directly to \eqref{eq:prob_sys}.
\end{proof}

\begin{lemma}[Universal $r \notin Z_A$ Tensor Reduction for Arbitrary $m$ Primes]\label{lem:universal_r_red}
Let $M = r \prod_{j=1}^m p_j$ with distinct primes $p_1, \dots, p_m, r$, and let $f : \Z_M \to \R_{\ge 0}$ have $f(0) = 1$, $\widehat{f} \ge 0$, $\widehat{f}(0) = M/r$, and $r \notin \supp(\widehat{f})$. Then $g := f_r$ ($f_r(y) = f(ry)$ on $\Z_{M/r}$) satisfies Lemma~\ref{lem:prob_reform} with the exact same coefficient matrix $\big(\prod_{j \in T} \chi_j(S)\big)_{T, S}$, where each order $d \mid (M/r)$ absorbs the combined Fourier mass of $\{d, rd\} \cap \supp(\widehat{f})$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:subgroup_restrict} with $d = r$, since $r \notin \supp(\widehat{f})$, we have $f_r \ge 0$, $f_r(0) = 1$, $\widehat{f_r} \ge 0$, and $\widehat{f_r}(0) = \frac{1}{r}\widehat{f}(0) = (M/r)/r$. Applying Lemma~\ref{lem:prob_reform} directly to $g = f_r$ on $\Z_{M/r}$ gives the exact system \eqref{eq:prob_sys}.
\end{proof}

\section{Universal Algebraic and Cyclotomic Toolkit for $\Z_{p^2 q^2 r^2}$}

\subsection{Self-Contained Two-Prime Rectangle Decomposition and Three-Prime Short Sums}

We first record two completely elementary cyclotomic lemmas that replace any external reliance on the Lam--Leung structure theorem or Mann's theorem throughout our proofs.

\begin{lemma}[Two-Prime Nonnegative Rectangle Decomposition]\label{lem:two_prime_debruijn}
Let $u, v$ be distinct primes and let $F(X) = \sum_{n \ge 0} a_n X^n \in \Z_{\ge 0}[X]$ satisfy $\Phi_{uv}(X) \mid F(X)$. Collect the coefficients of $F \bmod (X^{uv} - 1)$ into the array $M_{i,j}$ on $\Z_u \times \Z_v$ (via the CRT identification $\Z_{uv} \cong \Z_u \times \Z_v$). Then:
\begin{enumerate}
  \item Over any commutative coefficient ring, $M_{i,j} + M_{0,0} = M_{i,0} + M_{0,j}$ for all $(i,j) \in \Z_u \times \Z_v$.
  \item For nonnegative integer entries $M_{i,j} \in \Z_{\ge 0}$, choosing a row $i_* \in \Z_u$ minimizing $M_{i,0}$ yields
  \[
    M_{i,j} = (M_{i,0} - M_{i_*,0}) + M_{i_*,j},
  \]
  which decomposes $F \bmod (X^{uv}-1)$ as a nonnegative integer sum of $A$ complete $v$-cycles (step $u$) and $B$ complete $u$-cycles (step $v$), where $A = \sum_{i=0}^{u-1} (M_{i,0} - M_{i_*,0}) \ge 0$, $B = \sum_{j=0}^{v-1} M_{i_*,j} \ge 0$, and $F(1) = v A + u B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\Phi_{uv}(X)(X^u - 1)(X^v - 1) = (X^{uv} - 1)(X - 1)$, in the group ring modulo $X^{uv} - 1$ the factors $X^u - 1$ and $X^v - 1$ implement differences along the second and first CRT coordinates, respectively. Any difference with a multiple of either step is a multiple of the single-step difference, and since $u$ is a unit mod $v$ and $v$ is a unit mod $u$, the product of the difference operators annihilates $F$ for arbitrary shifts along the two coordinates. Reading the coefficient at $(i, j)$ for shifts $(i, 0)$ and $(0, j)$ gives $M_{i,j} + M_{0,0} = M_{i,0} + M_{0,j}$. Subtracting this identity at $i$ and $i_*$ yields $M_{i,j} = (M_{i,0} - M_{i_*,0}) + M_{i_*,j}$, where both summands are nonnegative integers representing complete $v$-cycles (constant in $j$) and complete $u$-cycles (constant in $i$), respectively.
\end{proof}

\begin{lemma}[Three-Prime Short-Sum Lemma]\label{lem:short_sum}
Let $p < q < r$ be distinct primes and let $F(X) \in \Z_{\ge 0}[X]$ be a nonzero polynomial with $F(1) \le p$ and $\Phi_{pqr}(X) \mid F(X)$. Then $F(X) \bmod (X^{pqr} - 1)$ is a single $p$-cycle of step $qr$ (in particular $F(1) = p$).
\end{lemma}

\begin{proof}
Modulo $r$, the prime-characteristic cyclotomic identity gives $\Phi_{pq}(X) \mid F(X) \pmod r$. By Lemma~\ref{lem:two_prime_debruijn}(1), the projected count array of $F$ on $\Z_p \times \Z_q$ satisfies $M_{i,j} + M_{0,0} \equiv M_{i,0} + M_{0,j} \pmod r$. Each nondegenerate diagonal sum uses two distinct entries and is at most $F(1) \le p < r$, while degenerate identities ($i=0$ or $j=0$) hold automatically; hence the congruences lift to exact integer equalities. Lemma~\ref{lem:two_prime_debruijn}(2) and $F(1) \le p < q$ then force $F \bmod (X^{pq}-1)$ to be a single $p$-cycle, so all terms share the same $q$-coordinate with one in each $p$-coordinate. Reducing modulo $q$ instead yields the same conclusion on $\Z_p \times \Z_r$, fixing the $r$-coordinate. Together, the exponents form a single $p$-cycle of step $qr$ modulo $pqr$.
\end{proof}

\subsection{Universal Fiber, Zero-Wraparound, $q^2$-Divisibility, and Collapse Lemmas}

For any $m \mid M$ and $u \in \Z_m$, let $F_u^{(m)} := \{a \in A : a \equiv u \pmod m\}$ denote the mod-$m$ fiber of $A$, viewed as a polynomial $F_u^{(m)}(x) = \sum_{a \in F_u^{(m)}} x^a$. We write $P_i := F_i^{(p)}$ ($i \in \Z_p$), $H_j := F_j^{(q)}$ ($j \in \Z_q$), $K_t := F_t^{(r)}$ ($t \in \Z_r$), $J_y := F_y^{(q^2)}$ ($y \in \Z_{q^2}$), and $L_z := F_z^{(r^2)}$ ($z \in \Z_{r^2}$). Recall that for any prime $s \mid M$ and $d \mid M$ with $s \nmid d$:
\begin{itemize}
  \item $ds \in Z_A \iff F_u^{(s)}(\zeta_d)$ is independent of $u \in \Z_s$;
  \item $ds, d \in Z_A \iff F_u^{(s)}(\zeta_d) = 0$ for every $u \in \Z_s$;
  \item $ds^2 \in Z_A \iff$ for every $u \in \Z_s$, $F_{u + v s}^{(s^2)}(\zeta_d)$ is independent of $v \in \Z_s$, and consequently $F_u^{(s)}(\zeta_d) = \sum_{v=0}^{s-1} F_{u+vs}^{(s^2)}(\zeta_d) \in s\,\Z[\zeta_d]$.
\end{itemize}

\paragraph{Fiber convention for the actual-set algebra.}
For a prime $s\in\{p,q,r\}$ and a residue $j\bmod s$, write $F_j^{(s)}$ for the subset of $A$ in that residue class. We do not divide its exponents unless explicitly indicated. A projection of a fiber is a counting mask, so coefficients are nonnegative integers and its mass is the cardinality of the original fiber. In particular no injectivity of a projection is assumed.

We use the following two forms of coefficient separation. If $D$ is coprime to $s$ and $sD\in Z_A$, the values $F_j^{(s)}(\zeta_D)$ are independent of $j$; if also $D\in Z_A$ they are all zero, since their sum is zero. If $s^2D\in Z_A$, then for each $j$ the $s$ values on the subfibers modulo $s^2$ above $j$ are equal, so $F_j^{(s)}(\zeta_D)\in s\mathbb Z[\zeta_D]$. If $sD$ is also a zero, their common value is independent of the low digit as well. If $D$, $sD$, and $s^2D$ are all zeros, every value is zero. Indeed, work in compatible CRT coordinates: the basis $1,\zeta_{s^2},\ldots,\zeta_{s^2}^{s-1}$ over $\mathbb Q(\zeta_s,\zeta_D)$ separates the low $s$ digits, and $\Phi_s$ is the minimal polynomial of $\zeta_s$ over $\mathbb Q(\zeta_D)$. The assertions also apply within a single counting mask. In particular $s\in Z_A$ gives equal low-$s$ fiber sizes, and $s^2\in Z_A$ gives equal counts across high $s$ digits in each fixed low-$s$ digit.

\paragraph{Integral coefficient test.}
For $ell=p^a$, $a\in\{1,2\}$, reducing a coefficient vector in the integral basis of $\mathbb Z[\zeta_\ell]$ subtracts the last high-digit coefficient from every other high-digit coefficient in each fixed low-$p$ block. For a product of coprime prime powers, do this successively in the two coordinates. The products of the two resulting bases form an integral basis: the powers span since the primitive product root and the two coordinate roots generate the same ring, and their number is the cyclotomic degree. In particular a counting mask at order $p^a q^b$ is divisible by an integer $c$ in this ring exactly when each high-digit block satisfies the rectangular differences
\[
 m_{uv}-m_{u,v_*}-m_{u_*,v}+m_{u_*,v_*}\equiv0\pmod c
\]
for the last digits $u_*,v_*$ and every $u,v$. This comparison does not require irreducibility after reducing modulo $c$. When the equalities hold over $\mathbb Z$ itself and the entries are nonnegative, choose the row parameter's minimum to be zero; the two resulting nonnegative vectors give the cycle decomposition. These are coefficient-level statements for projected multisets as well as for sets.

\begin{lemma}[Pre-Stage-1 $qr$-Layer Exclusions]\label{lem:pre_stage1}
Let $A$ be an actual set of size $pqr$, $p<q<r$, and suppose its pure prime-power zeros are precisely $p^{e_p},q^{e_q},r^{e_r}$, with exponents in $\{1,2\}$. The following algebraic facts do not assume PD weak tiling.
\begin{enumerate}
  \item If $(e_q,e_r)=(1,1)$, then $q^2r^2\notin Z_A$, and each of $q^2r,qr^2$ in $Z_A$ implies $qr\in Z_A$.
  \item If $(e_q,e_r)=(2,1)$, then $qr^2\notin Z_A$, and $q^2r^2\in Z_A$ implies $q^2r\in Z_A$.
  \item If $(e_q,e_r)=(1,2)$, then $q^2r\notin Z_A$, and $q^2r^2\in Z_A$ implies $qr^2\in Z_A$.
  \item If $(e_q,e_r)=(2,2)$, then $qr\notin Z_A$.
\end{enumerate}
Consequently, under the additional temporary hypothesis $q^{e_q}r^{e_r}\notin Z_A$, these give respectively the exclusions $\{q^2r^2,q^2r,qr^2\}$, $\{qr^2,q^2r^2\}$, $\{q^2r,q^2r^2\}$, and $\{qr\}$. This is the algebraic input to Stage~1; its proof does not invoke Stage~1.
\end{lemma}

\begin{proof}
Use $H_j=F_j^{(q)}$ and $K_t=F_t^{(r)}$. Write a $q$-cycle or $r$-cycle for a full coset of the corresponding prime-order subgroup in the relevant two-coordinate grid, counted with its nonnegative multiplicity.

If $r\in Z_A$ and $qr^2\in Z_A$, separate the low $r$ digits of the latter evaluation. In each $K_t$ the high $r$ digit and the low $q$ digit form a counting mask vanishing at primitive order $qr$. Lemma~\ref{lem:two_prime_debruijn} writes its mass as $qa+rb=pq$. Reducing modulo $q$ gives $q\mid b$, and $r>p$ forces $b=0$. Each resulting $q$-cycle vanishes at $\zeta_q$, so $K_t(\zeta_q)=0$ for all $t$. Thus both $q$ and $qr$ are zeros of $A$. The swapped argument, when $q\in Z_A$ and $q^2r\in Z_A$, gives $qa+rb=pr$ in each $H_j$. Now $r\mid a$ and $q>p$ force $a=0$, yielding $H_j(\zeta_r)=0$ for all $j$, and both $r,qr\in Z_A$.

If $q^2r^2\in Z_A$, separate both low digits: every mod-$(q,r)$ fiber has a high-$q$ by high-$r$ mask vanishing at primitive order $qr$. When $q\in Z_A$, sum its cycle counts over $t$ at fixed $j$ to obtain $q\sum_ta_{jt}+r\sum_tb_{jt}=pr$. As above the number of $q$-cycles is zero. Thus every such fiber vanishes at $\zeta_{r^2}$, giving both $r^2,qr^2\in Z_A$. When $r\in Z_A$, sum instead over $j$ at fixed $t$ to get $pq$. The number of $r$-cycles is zero, giving both $q^2,q^2r\in Z_A$. These arguments give all of (1), (2) and the implication in (3).

For the unconditional exclusion in (3), suppose $q^2r\in Z_A$. Here $r^2\in Z_A$ implies $|K_t|=r\ell_t$ with $\sum_t\ell_t=pq$. The values $K_t(\zeta_{q^2})$ are constant by $q^2r\in Z_A$, and their common value is nonzero by $q^2\notin Z_A$; hence all $\ell_t\ge1$. The same zero $q^2r$ gives $H_j(\zeta_r)\in q\mathbb Z[\zeta_r]$, so
\[
  A(\zeta_r)=r\sum_t\ell_t\zeta_r^t\in q\mathbb Z[\zeta_r].
\]
Because $r$ is invertible modulo $q$, comparison in the integral basis $1,\ldots,\zeta_r^{r-2}$ gives $\ell_t\equiv\ell_{r-1}\pmod q$ for all $t$. Let $\ell=\min_t\ell_t$. Then $pq=r\ell+q\sum_t(\ell_t-\ell)/q$, so $q\mid\ell$. This contradicts $pq\ge rq$.

For (4), assume $qr\in Z_A$. The low counting matrix has the form $m(j,t)=\alpha_j+\beta_t$ by the rectangle identity, with integer $\alpha_j\ge0$, $\min_j\alpha_j=0$ and $\beta_t\ge0$ by choosing a row of minimum row parameter. The hypotheses $q,r\notin Z_A$ mean that neither vector is constant. Since $q^2\in Z_A$, the row sums $r\alpha_j+\sum_t\beta_t$ are divisible by $q$; the minimum row gives $q\mid\sum_t\beta_t$, and hence $q\mid\alpha_j$ for every $j$. Thus $\sum_j\alpha_j\ge q$. Since $r^2\in Z_A$, the column sums $q\beta_t+\sum_j\alpha_j$ are divisible by $r$, so $\beta_t=\beta_{\min}+r b_t$ with $b_t\ge0$, not all zero. Now $q\mid\sum_t\beta_t=r(\beta_{\min}+\sum_tb_t)$, so $\sum_t\beta_t\ge rq$. Therefore the mass is at least $rq+q^2r>pqr$, a contradiction.
\end{proof}

\begin{lemma}[Empty-Fiber Collapse]\label{lem:empty_fiber}
Let $c \in \{p, q, r\}$ be a prime, $d \mid M$ with $c \nmid d$, and suppose $dc \in Z_A$. If at least one mod-$c$ fiber $F_{u_0}^{(c)}$ is empty, then $d \in Z_A$. More generally, if $F$ is any subset of $A$ satisfying $F(\zeta_{dc}) = 0$ and $F \cap (u_0 + c\Z) = \emptyset$ for some $u_0 \in \Z_c$, then $F(\zeta_d) = 0$.
\end{lemma}

\begin{proof}
Since $F(\zeta_{dc}) = \sum_{u=0}^{c-1} (F \cap (u+c\Z))(\zeta_d)\,\zeta_c^u = 0$ and $1 + X + \dots + X^{c-1}$ is irreducible over $\Q(\zeta_d)$, all fiber evaluations $(F \cap (u+c\Z))(\zeta_d)$ equal $(F \cap (u_0+c\Z))(\zeta_d) = 0$. Summing over $u \in \Z_c$ gives $F(\zeta_d) = 0$.
\end{proof}

\begin{lemma}[Universal Zero-Wraparound Lifting Lemma]\label{lem:zero_wrap}
Let $p < q < r$ be any distinct primes and $M = p^2 q^2 r^2$. In all three parts assume $A\subseteq\Z_M$ and $|A|=pqr$.
\begin{enumerate}
  \item \textbf{(Mod $r$ Lifting, for $\#3$ and $\#5$)} Suppose $q^2, r, q^2 r \in Z_A$ and $M \in Z_A$. Then every mod-$r$ fiber $K_t$ ($|K_t| = pq$, $K_t(\zeta_{q^2}) = 0$) satisfies $K_t(\zeta_{p^2 q^2}) = 0$; in particular, $p^2 q^2, p^2 q^2 r \in Z_A$.
  \item \textbf{(Mod $q$ Lifting, for $\#4$ and $\#6$)} Suppose $q, r^2, q r^2 \in Z_A$ and $M \in Z_A$. Then every mod-$q$ fiber $H_j$ ($|H_j| = pr$, $H_j(\zeta_{r^2}) = 0$) satisfies $H_j(\zeta_{p^2 r^2}) = 0$; in particular, $p^2 r^2, p^2 q r^2 \in Z_A$.
  \item \textbf{(Mod $q^2$ Lifting, for $\#8$ Stage~4B)} Suppose $r^2, p^2 q r^2, M \in Z_A$ (and $p^2, q^2 \in Z_A$ with $|A| = pqr$). Then $p^2 r^2 \in Z_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $M = p^2 q^2 r^2 \in Z_A$, for each $t \in \Z_r$ we have $L_{t+ur}(\zeta_{p^2 q^2}) = c_t$ for all $u \in \Z_r$, so $K_t(\zeta_{p^2 q^2}) = r c_t \in r\,\Z[\zeta_{p^2 q^2}]$. For each $(i,j) \in \Z_p \times \Z_q$, let $M_{i,j}(u,v) = |\{x \in K_t : x \equiv (i+up \bmod p^2,\; j+vq \bmod q^2)\}|$ ($u \in \Z_p, v \in \Z_q$). Then $M_{i,j}(u,v) \equiv \alpha(u) + \beta(v) \pmod r$. Since $K_t(\zeta_{q^2}) = 0$ and $|K_t| = pq$, the total count at $(j+vq \bmod q^2)$ is $a_t(j)$ independent of $v$, with $\sum_{j=0}^{q-1} a_t(j) = p$. Thus every column sum satisfies $\sum_{u=0}^{p-1} M_{i,j}(u,v) \le a_t(j) \le p < r$. Fix any two columns $v_1, v_2$ and let $\Delta \in \{0, \dots, r-1\}$ satisfy $\Delta \equiv \beta(v_1) - \beta(v_2) \pmod r$. If $\Delta \ne 0$, then $|M_{i,j}(u,v_1) - M_{i,j}(u,v_2)| \le p < r$ forces $M_{i,j}(u,v_1) - M_{i,j}(u,v_2) \in \{\Delta, \Delta - r\}$ for every $u \in \Z_p$. Let $A_1$ rows equal $\Delta$ and $p - A_1$ rows equal $\Delta - r$. If $1 \le A_1 \le p-1$, summing the two column bounds yields
\[
  2p \ge \sum_{u=0}^{p-1} M_{i,j}(u, v_1) + \sum_{u=0}^{p-1} M_{i,j}(u, v_2)
  \ge A_1 \Delta + (p - A_1)(r - \Delta) \ge p + r - 2 > 2p,
\]
since $r \ge p + 3$ for all distinct primes $p < q < r$. Thus $A_1 \in \{0, p\}$, so $M_{i,j}(u, v_1) - M_{i,j}(u, v_2)$ is independent of $u$ over $\Z$ for all $v_1, v_2$. Hence $M_{i,j}(u,v) = \tilde{\alpha}(u) + \tilde{\beta}(v)$ over $\Z$, giving $K_t(\zeta_{p^2 q^2}) = 0$.

(2) Analogously, $M \in Z_A$ gives $H_j(\zeta_{p^2 r^2}) = q c_j \in q\,\Z[\zeta_{p^2 r^2}]$. For each $(i, t) \in \Z_p \times \Z_r$, the $p \times r$ matrix $M_{i,t}(u,v) = |\{x \in H_j : x \equiv (i+up \bmod p^2,\; t+vr \bmod r^2)\}|$ satisfies $M_{i,t}(u,v) \equiv \alpha(u) + \beta(v) \pmod q$ and has every column sum $\sum_{u=0}^{p-1} M_{i,t}(u,v) \le a_j(t) \le p < q$ (where $\sum_{t=0}^{r-1} a_j(t) = p$). For any two columns $v_1, v_2$ with $\Delta \in \{1, \dots, q-1\}$, if $1 \le A_1 \le p-1$ then the \emph{individual} column bounds give
\[
  A_1 \Delta \le p \qquad \text{and} \qquad (p - A_1)(q - \Delta) \le p.
\]
If $\Delta = 1$ or $\Delta = q-1$, this forces $q - 1 \le p$, which occurs solely at $(p, q) = (2, 3)$. If $2 \le \Delta \le q - 2$, then $A_1 \le p/2$ and $p - A_1 \le p/2$ force $\Delta = q - \Delta = 2$, i.e.\ $q = 4$, impossible. For the sole remaining pair $(p, q) = (2, 3)$, wraparound ($A_1 = 1$) forces one column $v_1$ of $M_{i,t}$ to have sum $1$ and another column $v_2$ to have sum $2 = a_j(t)$. Since the total column sum $\sum_{i' \in \Z_2} \sum_{u \in \Z_2} M_{i', t}(u, v) = a_j(t) = 2$ is independent of $v$, the complementary slice $M_{1-i, t}$ has column sum $1$ at $v_1$ (hence row difference $\pm 1 \pmod 3$) and column sum $0$ at $v_2$ (hence row difference $0 \pmod 3$), contradicting constancy of $M_{1-i, t}(0, v) - M_{1-i, t}(1, v) \pmod 3$. Thus zero wraparound holds for all $p < q < r$, giving $H_j(\zeta_{p^2 r^2}) = 0$.

(3) Suppose for contradiction $p^2 r^2 \notin Z_A$. From $p^2 q r^2, M \in Z_A$, every mod-$q^2$ fiber $J_y$ ($y \in \Z_{q^2}$) satisfies $J_y(\zeta_{p^2 r^2}) = d_0 \ne 0$, whence $A(\zeta_{p^2 r^2}) = q^2 d_0 \in q^2\,\Z[\zeta_{p^2 r^2}]$. Pick $(a_0, c_0) \in \Z_p \times \Z_r$ where the $(a_0, c_0)$-component of $d_0$ in the $\Q(\zeta_{pr})$-basis $\{\zeta_{p^2}^{a_0} \zeta_{r^2}^{c_0}\}$ is nonzero, and let $T_{a_0, c_0}(u, v) = |\{x \in A : x \equiv (a_0 + up \bmod p^2,\; c_0 + vr \bmod r^2)\}|$ ($u \in \Z_p, v \in \Z_r$). Then $T_{a_0, c_0}(u, v) \equiv A(u) + B(v) \pmod{q^2}$, and since $r^2 \in Z_A$, every column sum satisfies
\[
  \sum_{u=0}^{p-1} T_{a_0, c_0}(u, v) \le M_0 := |\{x \in A : x \equiv c_0 + vr \pmod{r^2}\}| \le \frac{|A|}{r} = pq < q^2.
\]
For any two columns $v_1, v_2$ with $\Delta_B \in \{1, \dots, q^2 - 1\}$, if $1 \le k \le p - 1$ rows equal $\Delta_B$ and $p - k$ rows equal $\Delta_B - q^2$, the individual column bounds give $\Delta_B \le pq/k$ and $q^2 - \Delta_B \le pq/(p - k)$, whence
\[
  q^2 \le pq\!\left(\frac{1}{k} + \frac{1}{p - k}\right) \implies q \le \frac{p^2}{k(p-k)} \le \frac{p^2}{p - 1} = p + 1 + \frac{1}{p - 1}.
\]
For every $p \ge 3$ and every prime $q \ge p + 2$, $p + 1 + \frac{1}{p-1} \le p + \frac{3}{2} < q$; for $p = 2$ and $q \ge 5$, $\frac{4}{1} = 4 < q$. Hence zero wraparound holds for all $(p, q) \ne (2, 3)$, forcing $T_{a_0, c_0}(\zeta_p \zeta_r) = 0$, contradiction. At the sole boundary pair $(p, q) = (2, 3)$ ($q^2 = 9$, $M_0 \le 6$), wraparound forces $D(v) := T_{a_0, c_0}(0, v) - T_{a_0, c_0}(1, v) \in \{d, d - 9\}$ for some $d \in \{3, 4, 5, 6\}$ (taking both values $d$ at $v_1$ and $d - 9$ at $v_2$). By symmetry $d \leftrightarrow 9 - d$, assume $d \in \{3, 4\}$. Notice $T_{a_0, c_0}(0, v) + T_{a_0, c_0}(1, v) \equiv D(v) \pmod 2$ and $\ge |D(v)|$:
\begin{itemize}
  \item If $d = 3$ ($9 - d = 6$): at $v_2$, $T_{a_0, c_0}$ has sum $6$, so $M_0 = 6$ and the complementary slice $T_{1-a_0, c_0}$ has column sum $0$ at $v_2$ (row difference $D'(v_2) = 0$) and odd column sum $\in \{1, 3\}$ at $v_1$ (contradicting $D'(v_1) \equiv 0 \pmod 9$ with $|D'(v_1)| \le 3$).
  \item If $d = 4$ ($9 - d = 5$): at $v_2$, $T_{a_0, c_0}$ has sum $5$, so $M_0 \in \{5, 6\}$. If $M_0 = 5$, then $T_{1-a_0, c_0}$ has sum $0$ at $v_2$ ($D'(v_2) = 0$) and sum $1$ at $v_1$ (odd, contradicting $D'(v_1) \equiv 0 \pmod 9$). If $M_0 = 6$, then $T_{1-a_0, c_0}$ has sum $1$ at $v_2$ ($D'(v_2) = \pm 1$) and even sum $\in \{0, 2\}$ at $v_1$ ($D'(v_1) \in \{-2, 0, 2\}$, none congruent to $\pm 1 \pmod 9$).
\end{itemize}
This contradiction completes the proof for all primes $p < q < r$.
\end{proof}

\begin{lemma}[$8$-Line $q^2$-Divisibility Killer]\label{lem:q2_div}
Let $|A| = pqr$ with $p^2 \in Z_A$. Suppose $p^2 q r, p^2 q^2 r, p^2 q r^2, M \in Z_A$. Then at least one mod-$r^2$ fiber $L_k$ ($k \in \Z_{r^2}$) is empty. Consequently, if $\{p^2 q r, p^2 q^2 r, p^2 q r^2, M\} \subseteq Z_A$, then $p^2 q^2 \in Z_A$ and $p^2 q \in Z_A$.
\end{lemma}

\begin{proof}
Suppose every mod-$r^2$ fiber $L_k$ ($k \in \Z_{r^2}$) is nonempty ($|L_k| \ge 1$). Since $\sum_{k \in \Z_{r^2}} |L_k| = pqr < p r^2$ (as $q < r$), there exists $k_0 \in \Z_{r^2}$ with $1 \le |L_{k_0}| \le p - 1$. For each $(j, k) \in \Z_{q^2} \times \Z_{r^2}$, let $a(j, k) = F_{j, k}^{(q^2 r^2)}(\zeta_{p^2}) \in \Z[\zeta_{p^2}]$. Since $p^2 q r, p^2 q^2 r, p^2 q r^2, M \in Z_A$, the 2D DFT of $a(j,k)$ on $\Z_{q^2} \times \Z_{r^2}$ vanishes at all $(u, v)$ with $u \ne 0$ and $v \ne 0$, so $a(j, k) = \alpha(j) + \beta(k)$. Shifting by $\beta(k_0)$ makes $\beta(k_0) = 0$, so $\alpha(j) = a(j, k_0) \in \Z[\zeta_{p^2}]$ and $\beta(k) = a(0, k) - \alpha(0) \in \Z[\zeta_{p^2}]$ are both integral. Since $p^2 \in Z_A$,
\[
  0 = A(\zeta_{p^2}) = r^2 \sum_{j \in \Z_{q^2}} \alpha(j) + q^2 \sum_{k \in \Z_{r^2}} \beta(k)
  = r^2 L_{k_0}(\zeta_{p^2}) + q^2 \sum_{k \in \Z_{r^2}} \beta(k).
\]
Since $\gcd(q^2, r^2) = 1$, we obtain $L_{k_0}(\zeta_{p^2}) \in q^2\,\Z[\zeta_{p^2}]$. For each $i \in \Z_p$, the multiplicities $m(i + up)$ ($u \in \Z_p$) in $L_{k_0}$ are congruent mod $q^2$ and satisfy $0 \le m(i + up) \le |L_{k_0}| \le p - 1 < q^2$; hence they are equal over $\Z$, forcing $p \mid |L_{k_0}|$, contradicting $1 \le |L_{k_0}| \le p - 1$. Thus some $L_{k_0} = \emptyset$. Finally, $p^2 q^2 r, M \in Z_A$ forces $L_k(\zeta_{p^2 q^2}) = L_{k_0}(\zeta_{p^2 q^2}) = 0$ for all $k$, giving $p^2 q^2 \in Z_A$; similarly $p^2 q r, p^2 q r^2 \in Z_A$ forces $L_k(\zeta_{p^2 q}) = L_{k_0}(\zeta_{p^2 q}) = 0$, giving $p^2 q \in Z_A$.
\end{proof}

\begin{lemma}[Recursive $A = i^* + pB$ Collapse]\label{lem:p_collapse}
Suppose $A \subset \Z_{p^2 q^2 r^2}$ has $|A| = pqr$, $S_A = \{p^2, q^{e_q}, r^{e_r}\}$, and admits a PD weak complement $f$. If $A \subset i^* + p\Z$ for some $i^* \in \Z_p$, let $B := \{ (a - i^*)/p : a \in A \} \subset \Z_{p q^2 r^2} \cong \Z_p \times \Z_{q^2 r^2}$, and embed $B \hookrightarrow \Z_{p^2 q^2 r^2} \cong \Z_{p^2} \times \Z_{q^2 r^2}$ by lifting the $\Z_p$-coordinate canonically into $\{0, 1, \dots, p-1\} \subset \Z_{p^2}$. Then $B \subset \Z_{p^2 q^2 r^2}$ has $|B| = pqr$, $S_B = \{p, q^{e_q}, r^{e_r}\}$ with $p^2 \notin Z_B$, and admits the PD weak complement $f_B(y) := f(py)$ (extended $p q^2 r^2$-periodically to $\Z_{p^2 q^2 r^2}$). In particular, if $B$ satisfies \textup{(T2)}, then $A$ satisfies \textup{(T2)}.
\end{lemma}

\begin{proof}
Replacing $A$ by $A - i^*$ gives $A = pB$. Since $\1_{pB} * f = \1_{\Z_M}$, restricting to $p\Z_M$ yields $\1_B * f_B = \1_{\Z_{M/p}}$, where $f_B(y) = f(py) \ge 0$ satisfies $f_B(0) = 1$ and $\widehat{f_B}(\psi) = \frac{1}{p} \sum_{\chi|_{p\Z_M} = \psi} \widehat{f}(\chi) \ge 0$ by finite Poisson summation. Extending $f_B$ periodically along the subgroup $p q^2 r^2 \Z_{p^2 q^2 r^2}$ (i.e., $y_1 \mapsto y_1 + p \bmod p^2$ in $\Z_{p^2} \times \Z_{q^2 r^2}$) leaves $\1_B * f_B = \1_{\Z_M}$ unchanged (since $f_B$ depends only on the $\Z_p$-coordinate mod $p$) and scales $\widehat{f_B}$ by $p \ge 0$ on $p\widehat{\Z_M}$ and $0$ off it. For every $d \mid M/p$, $A(\zeta_{pd}) = B(\zeta_d)$ (as $\zeta_{pd}^p = \zeta_d$), so $p, q^{e_q}, r^{e_r} \in Z_B$ and $q^{3-e_q}, r^{3-e_r} \notin Z_B$. Finally, because $p \in Z_B$, each residue $u \in \{0, \dots, p-1\} \subset \Z_{p^2}$ carries exactly $|B|/p = qr$ elements of $B$ while residues $u \in \{p, \dots, p^2 - 1\}$ carry $0$, whence
\[
  B(\zeta_{p^2}) = qr \sum_{u=0}^{p-1} \zeta_{p^2}^u = qr \cdot \frac{\zeta_p - 1}{\zeta_{p^2} - 1} \ne 0,
\]
strictly guaranteeing $p^2 \notin Z_B$. Thus $S_B = \{p, q^{e_q}, r^{e_r}\}$, and \textup{(T2)} for $B$ transfers directly to \textup{(T2)} for $A$.
\end{proof}

\begin{lemma}[Self-Contained Two-Prime $\{a^2, b^2\}$ Closure on $\Z_{a^2 b^2 c}$]\label{lem:two_prime_closure}
Let $a, b, c$ be distinct primes with $a < b$ and $a < c$, and let $A_0 \subset \Z_{a^2 b^2 c}$ have $|A_0| = ab$ and $S_{A_0} = \{a^2, b^2\}$ (so $a, b, c \notin Z_{A_0}$). If $A_0$ admits a PD weak complement $f_0 : \Z_{a^2 b^2 c} \to \R_{\ge 0}$, then $a^2 b^2 \in Z_{A_0}$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $a^2 b^2 \notin Z_{A_0}$. First, since $b^2 \in Z_{A_0}$ and $|A_0| = ab$, each mod-$b$ fiber $K_j$ ($j \in \Z_b$) has size $b n_j$ with $\sum_{j=0}^{b-1} n_j = a < b$, so some $K_{j_0} = \emptyset$; Lemma~\ref{lem:empty_fiber} yields $bc \notin Z_{A_0}$ (else $c \in Z_{A_0}$). Second, $a^2 b^2 c \notin Z_{A_0}$: if $a^2 b^2 c \in Z_{A_0}$, then $A_0(\zeta_{a^2 b^2}) = c d_0 \in c\,\Z[\zeta_{a^2 b^2}]$, and on each $(i, j) \in \Z_a \times \Z_b$ the matrix $M_{i,j}(u, v) = |\{x \in A_0 : x \equiv (i+ua \bmod a^2,\; j+vb \bmod b^2)\}|$ satisfies $M_{i,j}(u,v) \equiv \alpha(u) + \beta(v) \pmod c$ with every column sum $\le n_j \le a < c$; the exact mod-$c$ zero-wraparound proof of Lemma~\ref{lem:zero_wrap}(2) (with $(a, b, c)$ in place of $(p, r, q)$, including the identical $(a, c) = (2, 3)$ complementary-slice closure) forces $A_0(\zeta_{a^2 b^2}) = 0$, contradiction.

\textbf{Case~1 ($a b^2 \in Z_{A_0}$):} Since $a^2 \in Z_{A_0}$, each mod-$a$ fiber $P_i$ ($i \in \Z_a$) has $|P_i| = a m_i$ with $\sum_{i=0}^{a-1} m_i = b$. From $b^2, a b^2 \in Z_{A_0}$, every $P_i(\zeta_{b^2}) = 0$, so $b \mid a m_i \implies b \mid m_i$ for all $i$; hence $m_{i^*} = b$ for a unique $i^*$ and $A_0 \subset i^* + a\Z$. Setting $B_0 := (A_0 - i^*)/a \subset \Z_{a b^2 c}$ ($|B_0| = ab$, $S_{B_0} = \{a, b^2\}$, PD weak complement $f_{B_0}(y) = f_0(ay)$), we have $b, c, bc, a b^2, a b^2 c \notin Z_{B_0}$ (as $a b^2 c \in Z_{B_0} \iff a^2 b^2 c \in Z_{A_0}$). On $\Z_{a b^2 c}$, the single-weight dual vector $W(bc) = b - 1$ (total weight $b - 1 < ab - 1$, strict gap $\Delta = (a - 1)b > 0$) satisfies $-\phi(d) - (b - 1) c_d(bc) = 0$ for $d \in \{b^2, b^2 c\}$ and $(b - a)\phi(d/a) > 0$ for $d \in \{a, ac, ab, abc\}$, contradicting PD weak tiling of $B_0$.

\textbf{Case~2 ($a b^2 \notin Z_{A_0}$):} Here additionally $ab \notin Z_{A_0}$ (by the $4$-line proof of Lemma~\ref{lem:pre_stage1}(4) on $\Z_a \times \Z_b$, yielding $|A_0| \ge ab + a^2 b > ab$) and $a b^2 c \notin Z_{A_0}$ (by the same mod-$c$ zero-wraparound argument as above with $a$ in place of $a^2$, column sums $\le n_j \le a < c$). On the $8$ remaining allowed divisors $\{ac, abc, b^2, b^2 c, a^2, a^2 c, a^2 b, a^2 b c\} \subset \divset(a^2 b^2 c)$:
\begin{itemize}
  \item If $b \le a^2$: the $3$-weight dual certificate $W(bc) = a(a-1)$, $W(abc) = \frac{a(b-a)}{b}$, $W(ab^2 c) = \frac{a^2 - b}{b}$ (all $\ge 0$, total weight $a^2 - 1$, strict gap $\Delta = a(b-a) > 0$) has slack identically $0$ on all $8$ allowed divisors.
  \item If $b > a^2$: the $2$-weight dual certificate $W(bc) = \frac{(a-1)b}{a}$, $W(abc) = \frac{b-a}{a}$ (both $> 0$, total weight $b - 1$, strict gap $\Delta = (a-1)b > 0$) has slack $0$ on $\{ac, abc, b^2, b^2 c\}$ and $(b - a^2)\phi(d/a^2) > 0$ on $\{a^2, a^2 c, a^2 b, a^2 b c\}$.
\end{itemize}
Both regimes contradict the PD weak tiling of $A_0$, completing the proof.
\end{proof}

\subsection{Balanced-Core Fiber Lemmas for Signature $\#1$}\label{sec:sig1_lemmas}

When $S_A = \{p, q, r\}$ and $p^2, q^2, r^2 \notin Z_A$, we record six elementary fiber lemmas (proved directly from Lemmas~\ref{lem:two_prime_debruijn} and~\ref{lem:short_sum}) that reduce Signature~$\#1$ to nine super-cases.

\begin{lemma}[Double-Elimination]\label{lem:double_elim}
Both $q^2 r^2 \notin Z_A$ and $p^2 r^2 \notin Z_A$.
\end{lemma}

\begin{proof}
Suppose $q^2 r^2 \in Z_A$. Since $q \in Z_A$, each mod-$q$ fiber $B'_s$ ($s \in \Z_q$) has size $pr$. Partition $B'_s$ into $r$ mod-$qr$ fibers $C_{s,t}$ ($t \in \Z_r$). Since $\Phi_{q^2 r^2}(x) = \Phi_{qr}(x^{qr})$, we have $\Phi_{qr}(z) \mid C_{s,t}(z)$ ($z = x^{qr}$) for every $(s,t)$. By the rectangle decomposition, $|C_{s,t}| = q a_{s,t} + r b_{s,t}$ with $a_{s,t}, b_{s,t} \in \Z_{\ge 0}$. Summing over $t \in \Z_r$ gives $q A_s + r B_s = pr$ where $A_s = \sum_t a_{s,t}$, $B_s = \sum_t b_{s,t}$. Since $\gcd(q, r)=1$, $r \mid A_s$; if $A_s \ge r$, then $q A_s \ge qr > pr$ (as $q > p$), impossible. Thus $A_s = 0$, so every $a_{s,t} = 0$ and every $C_{s,t}(z)$ is a sum of $r$-gons of step $q$ in $z = x^{qr}$ (step $q^2 r$ in $x$). Since $\zeta_{r^2}^{q^2 r} = \zeta_r^{q^2}$ is a primitive $r$-th root of unity, every such $r$-gon vanishes at $\zeta_{r^2}$, forcing $r^2 \in Z_A$, contradiction.

Similarly, if $p^2 r^2 \in Z_A$, summing the rectangle decompositions $p a'_{t,u} + r b'_{t,u} = |C'_{t,u}|$ over each mod-$r$ fiber (size $pq$) gives $p A'_t + r B'_t = pq$. Since $r > q$, $p \mid B'_t$ forces $B'_t = 0$, so every $C'_{t,u}$ is a sum of $p$-gons of step $p r^2$ in $x$, vanishing at $\zeta_{p^2}$ and forcing $p^2 \in Z_A$, contradiction.
\end{proof}

\begin{lemma}[Unconditional $qr \in Z_A$ via Pushforward and Auto-Descent]\label{lem:qr_in}
We have $qr \in Z_A$. Consequently, every mod-$qr$ fiber of $A$ has cardinality exactly $p$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:pushforward} with $D = q^2 r^2$ to obtain $F = F_{q^2 r^2}$ on $\Z_{q^2 r^2}$ with $F \ge 0$, $F(0) \ge 1$, $\widehat{F} \ge 0$, $\widehat{F}(0) = pqr$, and $\supp(\widehat{F}) \subseteq \{1\} \cup (Z_A \cap \operatorname{div}(q^2 r^2))$. Since $q^2, r^2 \notin Z_A$ and $q^2 r^2 \notin Z_A$ (Lemma~\ref{lem:double_elim}), if $\{qr, q^2 r, q r^2\} \cap Z_A = \emptyset$, then $\supp(\widehat{F}) \subseteq \{1, q, r\}$. Let $S_q = \sum_{\ord(\chi)=q} \widehat{F}(\chi) \ge 0$ and $S_r = \sum_{\ord(\chi)=r} \widehat{F}(\chi) \ge 0$. Averaging $F$ over $U = \{y \in \Z_{q^2 r^2} : \gcd(y, qr) = 1\}$ gives
\[
  0 \le q^2 r^2\,\E_{y \in U}[F(y)] = pqr - \frac{S_q}{q-1} - \frac{S_r}{r-1} \le pqr - \frac{S_q + S_r}{r-1} \implies S_q + S_r \le (r-1) pqr.
\]
Hence $q^2 r^2 \le q^2 r^2 F(0) = pqr + S_q + S_r \le p q r^2$, yielding $q \le p$, contradicting $p < q$. Thus $\{qr, q^2 r, q r^2\} \cap Z_A \neq \emptyset$.

We now show that either $q r^2 \in Z_A$ or $q^2 r \in Z_A$ automatically forces $qr \in Z_A$:
\begin{itemize}
  \item If $q r^2 \in Z_A$, then $\Phi_{qr}(y) \mid B_t(y)$ ($y = x^r$) for every mod-$r$ fiber $B_t$ ($|B_t| = pq$). By the rectangle decomposition, $qa + rb = pq$; since $r > p$, $q \mid b$ forces $b = 0$, so $B_t(y) \bmod (y^{qr}-1)$ is a sum of $q$-gons of step $r$. Evaluating at $y = \zeta_q$ gives $B_t(\zeta_q) = 0$ for all $t$, whence $A(\zeta_{qr}) = \sum_{t=0}^{r-1} \zeta_{qr}^t B_t(\zeta_q) = 0$, i.e., $qr \in Z_A$.
  \item If $q^2 r \in Z_A$, then $\Phi_{qr}(y) \mid B'_s(y)$ ($y = x^q$) for every mod-$q$ fiber $B'_s$ ($|B'_s| = pr$). By the rectangle decomposition, $qa + rb = pr$; since $q > p$, $r \mid a$ forces $a = 0$, so $B'_s(\zeta_r) = 0$ for all $s$, whence $A(\zeta_{qr}) = \sum_{s=0}^{q-1} \zeta_{qr}^s B'_s(\zeta_r) = 0$, i.e., $qr \in Z_A$.
\end{itemize}
Since $q, r, qr \in Z_A$ and $|A| = pqr$, every mod-$qr$ fiber of $A$ has size $p$.
\end{proof}

\begin{lemma}[Top-Level Eliminations]\label{lem:top_level}
The following hold unconditionally:
\begin{enumerate}
  \item $M = p^2 q^2 r^2 \notin Z_A$;
  \item if $p q^2 r^2 \in Z_A$, then $pq, pr, pqr \in Z_A$ \textup{(full (T2) holds)};
  \item if $p r^2 \in Z_A$, then $pr \in Z_A$;
  \item $\{p^2 q^2,\; p^2 q^2 r\} \not\subseteq Z_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $M \in Z_A$, then $\Phi_{pqr}(w) \mid D_u(w)$ ($w = x^{pqr}$) for every mod-$pqr$ fiber $D_u$ of $A$. Since each $D_u$ lies inside a mod-$qr$ fiber, Lemma~\ref{lem:qr_in} gives $|D_u| \le p < q < r$. By Lemma~\ref{lem:short_sum}, every nonempty $D_u(w)$ must be a $p$-gon of step $qr$ in $w$ (step $p q^2 r^2 = M/p$ in $x$). Thus every nonempty $D_u$ vanishes at $x = \zeta_{p^2}$, forcing $p^2 \in Z_A$, contradiction.

(2) If $p q^2 r^2 \in Z_A$, then $\Phi_{pqr}(z) \mid C_t(z)$ ($z = x^{qr}$) for every mod-$qr$ fiber $C_t$ ($|C_t| = p < q < r$). By Lemma~\ref{lem:short_sum}, every $C_t$ is a $p$-gon of step $qr$ in $z$ (step $q^2 r^2$ in $x$), modulo $p q^2 r^2$. For $d \in \{pq, pr, pqr\}$, the root $\zeta_d^{q^2r^2}$ has order $p$, so each fiber vanishes at $x=\zeta_d$. Summing the fibers gives $A(\zeta_d)=0$.

(3) If $p r^2 \in Z_A$, then $\Phi_{pr}(y) \mid B_t(y)$ ($|B_t| = pq$). By Lemma~\ref{lem:two_prime_debruijn}, $pa + rb = pq$; since $r > q$, $p \mid b$ forces $b = 0$, so $B_t(\zeta_p) = 0$ for all $t$, whence $A(\zeta_{pr}) = \sum_t \zeta_{pr}^t B_t(\zeta_p) = 0$.

(4) Suppose $p^2 q^2,p^2 q^2r\in Z_A$. Every mod-$pq$ fiber $E_v(w)$, with $w=x^{pq}$, is divisible by both $\Phi_{pq}(w)$ and $\Phi_{pqr}(w)$. Their product is $\Phi_{pq}(w^r)$ by the cyclotomic expansion identity for $r\nmid pq$. Consequently, writing $E_v(w)=\sum_{t=0}^{r-1} w^t Q_{v,t}(w^r)$ gives $\Phi_{pq}(u)\mid Q_{v,t}(u)$ for every $t$: multiplication by a polynomial in $w^r$ acts separately on each exponent class modulo $r$. Each such subfiber lies in one mod-$qr$ fiber of $A$, so its mass is at most $p$. The rectangle decomposition forces every nonempty $Q_{v,t}$ to be a $p$-cycle of step $q$ modulo $pq$, hence of step $pq^2r$ in the original exponent modulo $p^2q^2r$. It vanishes at $x=\zeta_{p^2}$, forcing $p^2\in Z_A$, a contradiction.
\end{proof}

\begin{lemma}[Universal Mod-$s$ Coprimality Upgrade]\label{lem:coprimality}
\begin{enumerate}
  \item \textup{(Mod $r$)} If $pqr^2\in Z_A$ and either $pr\in Z_A$ or $pr^2\in Z_A$, then $pq,pqr\in Z_A$.
  \item \textup{(Mod $q$)} If $\{pq, p q^2\} \cap Z_A \neq \emptyset$ and $p q^2 r \in Z_A$, then $pq, pr, pqr \in Z_A$.
  \item \textup{(Mod $p$)} If $\{pq, p^2 q\} \cap Z_A \neq \emptyset$, $\{pr, p^2 r\} \cap Z_A \neq \emptyset$, and $p^2 q r \in Z_A$, then $pq, pr, pqr \in Z_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
For distinct primes $s,u$, the two zeros $u,su\in Z_A$ give
$\Phi_u(x)\Phi_{su}(x)=\Phi_u(x^s)\mid A(x)$, and therefore
$\Phi_u(y)\mid B_t(y)$ in every mod-$s$ fiber. If instead $s^2u\in Z_A$,
then $\Phi_{su}(y)\mid B_t(y)$, which yields $\Phi_u(y)\mid B_t(y)$
modulo $s$. We use these two implications below.

\textup{(1)} For each mod-$r$ fiber $B_t(y)$ ($y = x^r$, $|B_t| = pq$), Lemma~\ref{lem:qr_in} ($qr \in Z_A$) gives $\Phi_q(y) \mid B_t(y)$. The hypothesis $\{pr, p r^2\} \cap Z_A \neq \emptyset$ gives $\Phi_p(y) \mid B_t(y) \pmod r$ (either in $\Z[y]$ if $pr \in Z_A$, or mod $r$ via $\Phi_{pr}(y) \equiv \Phi_p(y)^{r-1} \pmod r$ if $pr^2 \in Z_A$). Finally, $pqr^2 \in Z_A$ gives $\Phi_{pqr}(y)\mid B_t(y)$, and $\Phi_{pqr}(y)\equiv\Phi_{pq}(y)^{r-1}\pmod r$ gives $\Phi_{pq}(y)\mid B_t(y)\pmod r$. Since $r \nmid pq$, the polynomials $\Phi_p, \Phi_q, \Phi_{pq}$ are pairwise coprime in $\F_r[y]$, so their product $\frac{y^{pq}-1}{y-1} \mid B_t(y) \pmod r$. Since $|B_t| = pq$, the residue counts of $B_t$ mod $pq$ are congruent mod $r$ and sum to $pq$: if any class has count $0$, all counts are multiples of $r$, impossible since $r \nmid pq$; hence every residue class mod $pq$ has count $\ge 1$, forcing all counts to equal $1$. Thus $\Phi_{pq}(y) \mid B_t(y)$ in $\Z[y]$ for all $t$. Evaluating $A(x) = \sum_{t=0}^{r-1} x^t B_t(x^r)$ at $x = \zeta_{pqr}$ ($x^r = \zeta_{pq}$) and at $x = \zeta_{pq}$ ($x^r = \zeta_{pq}^r$, a primitive $(pq)$-th root of unity) yields $pqr, pq \in Z_A$.

\textup{(2)} In each mod-$q$ fiber of size $pr$, the condition $qr\in Z_A$ gives $\Phi_r(y)$ as a divisor. The hypothesis involving $pq$ or $pq^2$ gives $\Phi_p(y)$ modulo $q$, and $pq^2r\in Z_A$ gives $\Phi_{pr}(y)$ modulo $q$. Their product forces all mod-$pr$ counts to be congruent modulo $q$. Since the counts sum to $pr$ and $q\nmid pr$, they all equal $1$. Evaluating the fibers at primitive roots of orders $p$, $r$, and $pr$ yields $pq,pr,pqr\in Z_A$.

\textup{(3)} In each mod-$p$ fiber of size $qr$, the two hypotheses involving $pq$ or $p^2q$, and $pr$ or $p^2r$, give $\Phi_q(y)$ and $\Phi_r(y)$ modulo $p$. The condition $p^2qr\in Z_A$ gives $\Phi_{qr}(y)$ modulo $p$. Their product forces all mod-$qr$ counts to be congruent modulo $p$. Since the counts sum to $qr$ and $p\nmid qr$, they all equal $1$. The same evaluations yield $pq,pr,pqr\in Z_A$.
\end{proof}

\begin{lemma}[Mod-$p$ Reduction Killer]\label{lem:modp_killer}
If $pr, qr, pqr, p q^2, p^2 q^2 r \in Z_A$, then $pq \in Z_A$.
\end{lemma}

\begin{proof}
Suppose $pq \notin Z_A$. Since $p, q, r, pr, qr, pqr \in Z_A$, the mod-$pqr$ multiplicity function $m(u) = |A \cap (u + pqr\Z)|$ on $\Z_{pqr}$ has Fourier support contained in $\{1, pq\}$, so $m(u) = c(u \bmod pq)$ depends only on $u \bmod pq$. By Lemma~\ref{lem:qr_in}, $\sum_{k=0}^{p-1} c(s + kq) = p$ for every $s \in \Z_q$. Since $pq \notin Z_A$, $c$ is not identically $1$, so there exists $s_0 \in \Z_q$ with $c(s_0 + k_0 q) = 0$ for some $k_0$ and $1 \le c(s_0 + k_1 q) \le p$ for some $k_1$.

In the mod-$q$ fiber $B'_{s_0}(y)=\sum_{k=0}^{p-1} y^k E_{s_0+kq}(y^p)$, the condition $pq^2\in Z_A$ gives $\Phi_{pq}(y)\mid B'_{s_0}(y)$. The count array on $\Z_p\times\Z_q$ has an empty row at $k_0$. The rectangle identities with that reference row imply that every row is constant along the $q$ coordinate. Taking the row $k_1$ and using the affine bijection $w\mapsto k_1+pw$ modulo $q$, we obtain uniform mod-$q$ counts for $E_v(w)$, where $v=s_0+k_1q$.

The condition $p^2q^2r\in Z_A$ gives $\Phi_{pqr}(w)\mid E_v(w)$. Reducing modulo $p$ gives $\Phi_{qr}(w)\mid E_v(w)\pmod p$. Let $n_{u,t}$ be its joint counts at $(u,t)\in\Z_q\times\Z_r$. The rectangle identities modulo $p$ say that $n_{u,t}-n_{0,t}$ is independent of $t$ modulo $p$. The preceding uniformity gives $\sum_t(n_{u,t}-n_{0,t})=0$, so $r(n_{u,t}-n_{0,t})\equiv 0\pmod p$. Since $p\nmid r$, all $q$ counts in each fixed $t$ slice are congruent modulo $p$. The slice mass is $c(v)\in[1,p]$, so one entry vanishes and the others are multiples of $p$. Each slice therefore has mass $p$ concentrated in one $q$ residue. Summing over $t$, the mod-$q$ counts are equal and each a multiple of $p$, with total $pr$. This would force $q\mid r$, a contradiction.
\end{proof}

\begin{lemma}[Mod-$q$ Lifting Killer]\label{lem:modq_killer}
If $q^2 r,\; p q^2 r,\; p^2 q^2 r \in Z_A$, then $pr \in Z_A$.
\end{lemma}

\begin{proof}
For each mod-$q$ fiber $B'_s(y)$ ($y = x^q$, $|B'_s| = pr$), $q^2 r \in Z_A$ gives $\Phi_{qr}(y) \mid B'_s(y)$, so by Lemma~\ref{lem:two_prime_debruijn} ($qa + rb = pr$, $q > p \implies a = 0$) every residue class mod $r$ in $B'_s$ has weight exactly $p$. Hence the refined counts $n_{u,t}$ of elements of $B'_s$ with $y \equiv u \pmod{p^2}$ and $y \equiv t \pmod r$ satisfy $0 \le n_{u,t} \le p < q$. The three hypotheses give $\Phi_{qr}(y), \Phi_{pqr}(y), \Phi_{p^2 qr}(y) \mid B'_s(y)$; reducing mod $q$ (with $q \nmid p^2 r$), $\Phi_r, \Phi_{pr}, \Phi_{p^2 r}$ are pairwise coprime in $\F_q[y]$, so their product $\frac{y^{p^2 r}-1}{y^{p^2}-1} \mid B'_s(y) \pmod q$. Thus $n_{u,0} \equiv n_{u,1} \equiv \dots \equiv n_{u,r-1} \pmod q$. Because $0 \le n_{u,t} \le p < q$, these counts are literally equal in $\Z$, so $\Phi_{pr}(y) \mid B'_s(y)$ in $\Z[y]$ for all $s$. Evaluating $A(x)$ at $x = \zeta_{pr}$ (where $\zeta_{pr}^q$ is a primitive $(pr)$-th root of unity) gives $A(\zeta_{pr}) = 0$, i.e., $pr \in Z_A$.
\end{proof}

\section{Proof of Theorem~\ref{thm:unified_stage1}: Unified Stage-1 Certificate}

\begin{proof}[Proof of Theorem~\ref{thm:unified_stage1}]
Fix any $(e_p, e_q, e_r) \in \{1, 2\}^3$ and suppose for contradiction that $q^{e_q} r^{e_r} \notin Z_A$. By Lemma~\ref{lem:pre_stage1}, the forbidden set $\mathcal{F}$ contains $\{p^{3-e_p}, q^{3-e_q}, r^{3-e_r}, q^{e_q} r^{e_r}\}$ together with: $\{q^2 r^2, q^2 r, qr^2\}$ for $(1,1)$; $\{q r^2, q^2 r^2\}$ for $(2,1)$; $\{q^2 r, q^2 r^2\}$ for $(1,2)$; and $\{qr\}$ for $(2,2)$.

Define the $8$-weight tensor-product dual vector $W$ on $\divset(M)$ by
\[
  W(p^a h) := \alpha_a\, \beta(h) - \delta_{p^a h, M} \qquad (a \in \{0, 1, 2\},\; h \in \{q^{e_q-1} r^{e_r-1},\; q^{e_q} r^{e_r-1},\; q^2 r^2\}),
\]
and $W(g) = 0$ otherwise, where
\[
  (\alpha_0, \alpha_1, \alpha_2) := \big(p(p-1),\; p-1,\; 1\big),
\]
\[
  \beta(q^{e_q-1} r^{e_r-1}) := \frac{r(q-1)}{q}, \qquad
  \beta(q^{e_q} r^{e_r-1}) := \frac{r - q}{q}, \qquad
  \beta(q^2 r^2) := 1.
\]
Note that $W(M) = 1 \cdot 1 - 1 = 0$, leaving exactly $8$ nonzero weights, all strictly positive for $2 \le p < q < r$. Since $\sum_{a=0}^2 \alpha_a = p^2$ and $\sum_h \beta(h) = \frac{r(q-1) + (r-q) + q}{q} = r$, the total dual weight is
\[
  \sum_{g \in \divset(M)} W(g) = p^2 r - 1, \qquad
  \Delta = (pqr - 1) - (p^2 r - 1) = pr(q - p) > 0.
\]
We verify the dual slack $s(d) = -\phi(d) - \sum_g W(g)\, c_d(g) \ge 0$ for every $d = p^u q^v r^w \notin \{1\} \cup \mathcal{F}$:
\begin{itemize}
  \item \textbf{Case $u \ge 1$ ($p \mid d$):} Direct computation gives $\sum_{a=0}^2 \alpha_a c_{p^u}(p^a) = 0$ for both $u = 1$ ($p(p-1)(-1) + (p-1)(p-1) + 1\cdot(p-1) = 0$) and $u = 2$ ($0 + (p-1)(-p) + 1\cdot p(p-1) = 0$). Hence $\sum_g W(g)\, c_d(g) = -c_d(M) = -\phi(d)$, giving \emph{exact zero slack} $s(d) = 0$ on every $p$-divisible $d$!
  \item \textbf{Case $u = 0$ ($p \nmid d$, so $d = q^v r^w \notin \mathcal{F}$):} Here $\sum_{a=0}^2 \alpha_a = p^2$, so
  \[
    s(q^v r^w) = -\phi(q^v r^w) - \Big(p^2 \sum_h \beta(h)\, c_{q^v r^w}(h) - \phi(q^v r^w)\Big)
    = -p^2 \sum_h \beta(h)\, c_{q^v r^w}(h).
  \]
  Evaluating $B(v, w) := -\sum_h \beta(h)\, c_{q^v}(h_q)\, c_{r^w}(h_r)$ on each allowed $(v, w)$:
  \begin{itemize}
    \item At $(v, w) = (e_q, 0)$ ($d = q^{e_q}$): $c_{q^{e_q}}(q^{e_q-1}) = -q^{e_q-1}$ and $c_{q^{e_q}}(q^{e_q}) = c_{q^{e_q}}(q^2) = q^{e_q-1}(q-1)$, so $B(e_q, 0) = q^{e_q-1}\!\left(\frac{r(q-1)}{q} - \frac{(r-q)(q-1)}{q} - (q-1)\right) = 0$.
    \item At $(v, w) = (0, e_r)$ ($d = r^{e_r}$): $c_{r^{e_r}}(r^{e_r-1}) = -r^{e_r-1}$ and $c_{r^{e_r}}(r^2) = r^{e_r-1}(r-1)$, so $B(0, e_r) = r^{e_r-1}\!\left(\frac{r(q-1) + (r-q)}{q} - (r-1)\right) = 0$.
    \item Remaining allowed pairs in $(2,1)$ ($d = qr$), $(1,2)$ ($d = qr$), and $(2,2)$ ($d = q^2 r, qr^2$): for $d = qr$ in $(2,1)$ ($h \in \{q, q^2, q^2 r^2\}$), $B(1,1) = r(q-1) > 0$; for $d = qr$ in $(1,2)$ ($h \in \{r, qr, q^2 r^2\}$, all with $c_r(h_r) = r - 1$), $B(1,1) = -(r-1)\!\left(-\frac{r(q-1)}{q} + \frac{(r-q)(q-1)}{q} + (q-1)\right) = 0$. In $(2,2)$ ($h \in \{qr, q^2 r, q^2 r^2\}$), $B(2,1) = q(r-1)\!\left(\frac{r(q-1)}{q} - \frac{(r-q)(q-1)}{q} - (q-1)\right) = 0$ and $B(1,2) = r(q-1)\!\left(\frac{r(q-1) + (r-q)}{q} - (r-1)\right) = 0$.
  \end{itemize}
\end{itemize}
Every slack is identically $\ge 0$ (in fact $0$ on all allowed divisors except $qr$ in $(2,1)$ where $s(qr) = p^2 r(q-1) > 0$), and $\Delta = pr(q-p) > 0$. By Lemma~\ref{lem:pd_lp}, $q^{e_q} r^{e_r} \in Z_A$.
\end{proof}

\section{Complete Resolution of All Eight Signatures ($\#1$--$\#8$)}

By Theorem~\ref{thm:unified_stage1}, Stage~1 ($q^{e_q} r^{e_r} \in Z_A$) holds unconditionally for all $8$ signatures. We now complete Stages~2--4 for each signature. Every LP certificate cited below is reconstructed and verified in exact rational arithmetic over $\Q(p, q, r)$ in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}.

\subsection{Signature $\#1$: $S_A = \{p, q, r\}$ (Balanced Core)}\label{sec:sig1}

Suppose for contradiction that (T2) fails for $A$. By Lemma~\ref{lem:qr_in}, $qr \in Z_A$, so at least one of $pq, pr, pqr$ does not lie in $Z_A$. By Lemmas~\ref{lem:double_elim} and \ref{lem:top_level}, the seven divisors
\[
  \mathcal{B} := \{p^2,\, q^2,\, r^2,\, p^2 r^2,\, q^2 r^2,\, p q^2 r^2,\, p^2 q^2 r^2\}
\]
are all excluded from $Z_A$, and at least one of $\{p^2 q^2, p^2 q^2 r\}$ is excluded from $Z_A$. Partitioning by membership of $(pq, pr) \in Z_A$ and applying Lemmas~\ref{lem:top_level}--\ref{lem:modq_killer} yields four exhaustive cases collapsing into exactly \textbf{nine} super-cases:

\begin{itemize}
  \item \textbf{Case 0 ($pq, pr \in Z_A$, $pqr \notin Z_A$):} By Lemma~\ref{lem:coprimality}, $pqr, p^2 qr, pq^2 r, pqr^2 \notin Z_A$. Dropping $p^2 q^2$ gives \textbf{W1\_A}; dropping $p^2 q^2 r$ gives \textbf{W6\_M11}.
  \item \textbf{Case 1 ($pq \in Z_A$, $pr \notin Z_A$):} By Lemmas~\ref{lem:top_level}(3) and \ref{lem:coprimality}(2), $pr, pr^2, pq^2 r \notin Z_A$. Dropping $p^2 q^2$ gives \textbf{W2\_D}; dropping $p^2 q^2 r$ gives \textbf{W7\_E}.
  \item \textbf{Case 2 ($pr \in Z_A$, $pq \notin Z_A$):} By Lemma~\ref{lem:coprimality}, $pq, pqr^2 \notin Z_A$, at least one of $pq^2, pq^2 r$ is outside $Z_A$:
    \begin{itemize}
      \item $pq^2 \notin Z_A$: dropping $p^2 q^2$ gives \textbf{W3\_F}; dropping $p^2 q^2 r$ gives \textbf{W8\_G}.
      \item $pq^2 r \notin Z_A$ and $p^2 q^2 r \notin Z_A$: gives \textbf{W9\_M6}.
      \item $pq^2 r \notin Z_A$ and $p^2 q^2 \notin Z_A$: if $pq^2 \notin Z_A$ we are in \textbf{W3\_F}; if $p^2 q^2 r \notin Z_A$ we are in \textbf{W9\_M6}; otherwise $pq^2, p^2 q^2 r \in Z_A$, so Lemma~\ref{lem:modp_killer} forces $pqr \notin Z_A$, landing in \textbf{W1\_A}.
    \end{itemize}
  \item \textbf{Case 3 ($pq, pr \notin Z_A$):} By Lemmas~\ref{lem:top_level}(3) and \ref{lem:coprimality}(2), $pq, pr, pr^2 \notin Z_A$ and at least one of $pq^2, pq^2 r$ is outside $Z_A$:
    \begin{itemize}
      \item $pq^2 r \notin Z_A$: subsumed by \textbf{W2\_D} ($p^2 q^2 \notin Z_A$) or \textbf{W7\_E} ($p^2 q^2 r \notin Z_A$).
      \item $pq^2 \notin Z_A$ and $p^2 q^2 r \notin Z_A$: gives \textbf{W10\_H}.
      \item $pq^2 \notin Z_A$ and $p^2 q^2 \notin Z_A$: by Lemma~\ref{lem:modq_killer}, at least one of $q^2 r, pq^2 r, p^2 q^2 r$ is outside $Z_A$, landing in \textbf{W5\_I} ($q^2 r \notin Z_A$), \textbf{W2\_D} ($pq^2 r \notin Z_A$), or \textbf{W10\_H} ($p^2 q^2 r \notin Z_A$).
    \end{itemize}
\end{itemize}

All nine super-cases are killed by explicit nonnegative tensor witnesses in Lemma~\ref{lem:tensor_dual} using only $k \in \{0, 2\}$ (using point mass at zero and the unit-orbit measure in the $r^2$ coordinate). In particular, \textbf{W2\_D} and \textbf{W3\_F} factor directly as $7$-term tensor products: with $D_{pr} := 2pr - p^2 - r > 0$, \textbf{W2\_D} is given by
\begin{align*}
  \mu_{0,0,0} &+ (q-1)\mu_{0,2,0} \\
  &+ \big(\mu_0^{(q)} + (q-1)\mu_2^{(q)}\big) \otimes \!\left(\frac{p(r-p)(r-1)}{D_{pr}}\mu_{0,2}^{(p,r)} + \frac{r(p-1)^2}{D_{pr}}\mu_{1,0}^{(p,r)} + \frac{pr(p-1)(r-1)}{D_{pr}}\mu_{2,2}^{(p,r)}\right),
\end{align*}
whose total weight is $1 + \sum c = \frac{p^2 q r (r-1)}{2pr - p^2 - r} = pqr - \frac{pqr(p-1)(r-p)}{2pr - p^2 - r} < pqr$, and \textbf{W3\_F} is the exact $q \leftrightarrow r$ transpose with total weight $\frac{p^2 q r (q-1)}{2pq - p^2 - q} < pqr$. Explicit rational formulas for all remaining witnesses and boundary polynomials are recorded in Appendix~\ref{app:witnesses}, and every coefficient, slack, quotient sign, strict gap, and region-coverage polynomial inequality is certified for all distinct primes $p < q < r$ in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}.

A floating-point LP suggested the active columns and tight rows during discovery. The verifier uses fixed index lists and computes the weights over $\Q(p,q,r)$. For the sign checks it substitutes $p=2+a$, $q=3+a+b$, $r=4+a+b+c$, with $a,b,c\ge0$, which covers all ordered integer triples $2\le p<q<r$. After orienting the denominator to have nonnegative coefficients and a strictly positive constant term, it checks nonnegative numerator coefficients. A strictly positive constant term in the numerator certifies a strict gap. When an inequality uses a region polynomial $P\ge0$, the verifier checks the exact identity $E=PQ$ and the same sign test for $Q$, whose denominator is nonzero throughout the parameter domain. Thus the identity also certifies $E\ge0$ at $P=0$.

\begin{table}[!htbp]
\centering
\caption{Complete symbolic certification of all nine tensor-dual super-cases for Theorem~\ref{thm:main_8of8} (Signature~$\#1$) ($p=2+a$, $q=3+a+b$, $r=4+a+b+c$ with $a,b,c \ge 0$). Every witness uses only $k \in \{0,2\}$ and is verified in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}.}
\label{tab:witnesses}
\small
\begin{tabularx}{\linewidth}{@{}lclX@{}}
\toprule
\textbf{Super-Case} & \textbf{Regions} & \textbf{Extra Excluded ($\cup \mathcal{B}$)} & \textbf{Symbolic Certification for All Distinct Primes $p < q < r$} \\
\midrule
\textbf{W1\_A} & 1 (9 terms) & $pq^2 r, p^2 q^2, pqr, pqr^2$ & All coeffs, slacks, and gap $\frac{pqr(p-1)(q-p)}{2pq-p^2-q}$ expand with $\ge 0$ coeffs in $(a,b,c)$. \\
\textbf{W2\_D} & 1 (7 terms) & $pq^2 r, p^2 q^2, pr, pr^2$ & Factored $7$-term witness; gap $\frac{pqr(p-1)(r-p)}{2pr-p^2-r}$; all $\ge 0$ in $(a,b,c)$. \\
\textbf{W3\_F} & 1 (7 terms) & $pq, pqr^2, pq^2, p^2 q^2$ & Factored $7$-term witness; gap $\frac{pqr(p-1)(q-p)}{2pq-p^2-q}$; all $\ge 0$ in $(a,b,c)$. \\
\textbf{W5\_I} & 1 (9 terms) & $pq, pr, pr^2, pq^2, p^2 q^2, q^2 r$ & All $9$ coeffs, slacks, and gap expand with $\ge 0$ coeffs in $(a,b,c)$. \\
\textbf{W6\_M11} & 1 (8 terms) & $pq^2 r, p^2 q^2 r, pqr, p^2 qr, pqr^2$ & Single $8$-term witness; gap $\frac{pqr(p-1)(q-p)}{2pq-p^2-q}$; all $\ge 0$ in $(a,b,c)$. \\
\textbf{W8\_G} & 2 (8/10) & $pq, pqr^2, pq^2, p^2 q^2 r$ & Exact complementary partition on $P_8(p,q,r) \ge 0$ vs.\ $P_8(p,q,r) \le 0$. \\
\textbf{W9\_M6} & 2 (11/12) & $pq, pqr^2, pq^2 r, p^2 q^2 r$ & Exact complementary partition on $P_9(p,q,r) \ge 0$ vs.\ $P_9(p,q,r) \le 0$. \\
\textbf{W10\_H} & 3 (8/10/10) & $pq, pr, pr^2, pq^2, p^2 q^2 r$ & Partition on $A_{10} \le 0$, $(A_{10},B_{10}) \ge 0$, $(B_{10},C_{10}) \le 0$; convexity $C_{10}(p,q,2q+1) \le 0 \implies (C_{10}>0 \Rightarrow r>2q+1 \Rightarrow B_{10} \ge 0)$. \\
\textbf{W7\_E} & 4 (8/8/10/10) & $pq^2 r, p^2 q^2 r, pr, pr^2$ & All 4 boundaries linear in $q$; for $p \ge 3$, exact union $(-\infty, q_B]\cup[q_B,q_A]\cup[q_A,q_C]\cup[q_C,\infty)=\R$; for $p=2$, $B_7 = -(q-2)(r-2)<0$ and $C_7 \le 0 \implies D_7 < 0$ (all coeffs $<0$ in $(b,d)$). \\
\bottomrule
\end{tabularx}
\end{table}

Applying Lemma~\ref{lem:tensor_dual} across Table~\ref{tab:witnesses} eliminates every (T2)-failure branch, completing the proof of Theorem~\ref{thm:main_8of8} (Signature~$\#1$). \hfill $\square$

\subsection{Signature $\#2$: $S_A = \{p^2, q, r\}$}
By Stage~1, $qr \in Z_A$, so every mod-$qr$ fiber $F_{j,k}$ has exact cardinality $|F_{j,k}| = p$.
\begin{itemize}
  \item \textbf{Base exclusions $B_2 = \{p, q^2, r^2, q^2 r^2, p r^2, p q^2 r^2, M\}$:}
  Since $|F_{j,k}| = p < q < r$, splitting $F_{j,k}$ into $q \times r$ mod-$q^2 r^2$ sub-fibers leaves empty sub-fibers, and the three-prime short-sum lemma (Lemma~\ref{lem:short_sum}, avoiding any external appeal to Mann's theorem) together with Lemma~\ref{lem:two_prime_debruijn} gives: $q^2 r^2 \notin Z_A$ (Lemma~\ref{lem:pre_stage1}); $p r^2 \notin Z_A$ (on mod-$r$ fibers $|K_t| = pq$, $pa + rb = pq$ with $r > q \implies b = 0 \implies K_t(\zeta_p) = 0 \implies p \in Z_A$, contradiction); $p q^2 r^2 \notin Z_A$ (every $F_{j,k}$ of size $p$ would be a $p$-gon mod $p$, forcing $p \in Z_A$, contradiction); and if $M \in Z_A$, every mod-$pqr$ fiber $D_u \subset F_{j,k}$ has $|D_u| \le p < q < r$, so Lemma~\ref{lem:short_sum} forces every nonempty $D_u$ to be a $p$-gon mod $p^2$, giving $D_u(\zeta_{p^2}) = 0$ and hence $p^2 q, p^2 r, p^2 q r \in Z_A$ (full \textup{(T2)} already holds!). Thus we may assume $M \notin Z_A$.
  \item \textbf{Pairwise exclusions:} On mod-$q$ fibers $H_j$ ($|H_j| = pr$), $p q^2, p q^2 r \in Z_A$ would force $F_{j+uq, k}(\zeta_p) = 0$ for every mod-$q^2 r$ fiber (size $\le p$), forcing $p \in Z_A$, contradiction; hence $\{pq^2, pq^2 r\} \nsubseteq Z_A$. Similarly, $\{p^2 q^2, p^2 q^2 r\} \subseteq Z_A$ would force every $F_{j+uq, k}(\zeta_{p^2}) = 0$, giving $p^2 q, p^2 r, p^2 q r \in Z_A$ (full \textup{(T2)}); hence we may assume $\{p^2 q^2, p^2 q^2 r\} \nsubseteq Z_A$.
  \item \textbf{Stage~2 ($p^2 r \in Z_A$):} If $p^2 r^2 \in Z_A$, then $K_t(\zeta_{p^2 r}) = 0$ ($|K_t| = pq$) gives $p A + r B = pq$ ($r > q \implies B = 0 \implies K_t(\zeta_{p^2}) = 0 \implies p^2 r \in Z_A$). Thus $p^2 r \notin Z_A \implies p^2 r^2 \notin Z_A$. All $2 \times 2 = 4$ combinations of dropping one of $\{pq^2, pq^2 r\}$ and one of $\{p^2 q^2, p^2 q^2 r\}$ close via $4$ super-cases ($6$ region-certs).
  \item \textbf{Stage~3 ($p^2 q r \in Z_A$):} If $p^2 q r^2 \in Z_A$, then on each $F_{j,k}$ ($|F_{j,k}| = p$), splitting mod $r^2$ gives $r$ slices summing to $p < r$, so some slice is empty; Lemma~\ref{lem:empty_fiber} yields $F_{j,k}(\zeta_{p^2}) = 0$ for all $(j,k)$, forcing $p^2 q r \in Z_A$ (and $p^2 q \in Z_A$). Thus $p^2 q r \notin Z_A \implies p^2 q r^2 \notin Z_A$. All $2 \times 2 = 4$ super-cases ($5$ region-certs) close.
  \item \textbf{Stage~4 ($p^2 q \in Z_A$):} Still $p^2 q r^2 \notin Z_A$ (else $p^2 q \in Z_A$ above). Three of the four $(d_1, d_2)$ pairs close directly ($3$ super-cases). For the sole remaining pair $(pq^2 r, p^2 q^2)$, we apply the $5$-line $\{pr, pqr, pq^2\}$ killer: if $pr, pqr, pq^2 \in Z_A$, then $H_j(\zeta_{pr}) = 0$ forces $F_{j,k}(\zeta_p) = a(j)$ independent of $k \in \Z_r$, and $pq^2 \in Z_A$ gives $H_j(\zeta_p) = q c_j \in q\,\Z[\zeta_p]$; since $H_j(\zeta_p) = r a(j)$ and $\gcd(r, q) = 1$, we get $a(j) = F_{j,0}(\zeta_p) \in q\,\Z[\zeta_p]$, and since $|F_{j,0}| = p < q$, all mod-$p$ multiplicities in $F_{j,0}$ are equal over $\Z$, forcing $a(j) = 0$ for all $j$ and hence $p \in Z_A$, contradiction. Thus $\{pr, pqr\} \nsubseteq Z_A$ (as $pq^2 \in Z_A$), closing the final $2$ super-cases ($7$ region-certs total for Stage~4).
\end{itemize}

\subsection{Signature $\#3$: $S_A = \{p, q^2, r\}$}
By Stage~1, $q^2 r \in Z_A$, so every mod-$r$ fiber $K_t$ has $|K_t| = pq$ and $K_t(\zeta_{q^2}) = 0$.
\begin{itemize}
  \item \textbf{Base exclusions $B_3 = \{p^2, q, r^2, p^2 r^2, q r^2\}$:} $q r^2 \notin Z_A$ (Lemma~\ref{lem:pre_stage1}(2)), and $p^2 r^2 \notin Z_A$ (on $K_t$, $p A + r B = pq$ with $r > q \implies B = 0 \implies K_t(\zeta_{p^2}) = 0 \implies p^2 \in Z_A$, contradiction).
  \item \textbf{Empty-fiber exclusion mod $q$:} Since $K_t(\zeta_{q^2}) = 0$, $q \mid |K_t \cap (j + q\Z)|$ for each $j \in \Z_q$; since $\sum_{j=0}^{q-1} |K_t \cap (j+q\Z)| = pq$ and $p < q$, at least $q - p \ge 1$ mod-$q$ slices of $K_t$ are empty. If $p^2 q, p^2 q r \in Z_A$, then $K_t(\zeta_{p^2 q}) = 0$, so Lemma~\ref{lem:empty_fiber} forces $K_t(\zeta_{p^2}) = 0$ for all $t$, giving $p^2 \in Z_A$, contradiction. Hence $\{p^2 q, p^2 q r\} \nsubseteq Z_A$.
  \item \textbf{Stages~2 \& 3 ($p q^2 r \in Z_A$ and $p q^2 \in Z_A$):} If $pq^2r^2$ is a zero, Lemma~\ref{lem:sig5_drop_q}, equation~\eqref{eq:drop-q-top} with $\ell=p$, gives both targets. Thus this mode is forbidden in any counterexample to either of these two stages.
  \begin{itemize}
    \item \emph{Branch~A ($M \notin Z_A$):} Combined with $\{p^2 q, p^2 q r\} \nsubseteq Z_A$, all $4$ super-cases ($8$ region-certs) close.
    \item \emph{Branch~B ($M \in Z_A$):} By Lemma~\ref{lem:zero_wrap}(1), $K_t(\zeta_{p^2 q^2}) = 0$ for every $t \in \Z_r$. Since $|K_t| = pq$, Lemma~\ref{lem:two_prime_debruijn} (two-prime rectangle decomposition) on $\{p, q\}$ forces each $K_t$ to be either Pure~$P$ ($q$ $p$-gons mod $p^2$) or Pure~$Q$ ($p$ $q$-gons mod $q^2$). Not all $K_t$ can be Pure~$P$ (else $p^2 \in Z_A$). If all $K_t$ are Pure~$Q$ mod $p^2 q^2$, then $K_t \bmod p^2 q^2$ is $q$-periodic along $q^2$, giving $K_t(\zeta_{p q^2}) = 0$ for all $t$ and hence $p q^2, p q^2 r \in Z_A$! In the Mixed Pure-$P$/Pure-$Q$ case, every Pure-$Q$ fiber $K_{t_1}$ has $K_{t_1} \bmod p^2 = q \widetilde{K}_{t_1}$ with $|\widetilde{K}_{t_1}| = p < q$, while $p^2 r \in Z_A$ would give $K_t(\zeta_{p^2}) = c \ne 0$ for all $t$, contradicting $K_{t_0}(\zeta_{p^2}) = 0$ on any Pure-$P$ fiber $K_{t_0}$; hence $p^2 r \notin Z_A$. Similarly $p^2 q r \notin Z_A$ (else $K_t(\zeta_{p^2 q}) = 0$ on Pure-$P$ and hence on all $t$, forcing $p^2 \in Z_A$ via empty mod-$q$ slice) and $p^2 q r^2 \notin Z_A$ (by Lemma~\ref{lem:zero_wrap}(1) on $p^2 q r^2$, forcing $K_t(\zeta_{p^2 q}) = 0 \implies p^2 \in Z_A$). Both Branch~B super-cases ($2$ region-certs) close.
  \end{itemize}
  \item \textbf{Stage~4 ($pr \in Z_A$, given $pq^2, pq^2 r \in Z_A$):} By Lemma~\ref{lem:sig5_drop_q}, equation~\eqref{eq:drop-q-stage4} with $\ell=p$, the additional zero $pqr$ implies $pr$. Likewise $pr^2, pqr^2 \notin Z_A$ (if $pr^2 \in Z_A$, $pa+rb=pq \implies b=0 \implies pr \in Z_A$; if $pqr^2 \in Z_A$, empty mod-$q$ slice in $K_t$ gives $pr^2 \in Z_A \implies pr \in Z_A$). Both Branch~A ($2$ super-cases) and Branch~B ($1$ super-case, since $M \in Z_A$ gives the same Pure-$P$/Pure-$Q$ exclusions) close ($8$ region-certs).
\end{itemize}

\subsection{Signature $\#4$: $S_A = \{p, q, r^2\}$}
By Stage~1, $q r^2 \in Z_A$, so every mod-$q$ fiber $H_j$ has $|H_j| = pr$ and $H_j(\zeta_{r^2}) = 0$.
\begin{itemize}
  \item \textbf{Base exclusions $B_4 = \{p^2, q^2, r, q^2 r\}$:} $q^2 r \notin Z_A$ by Lemma~\ref{lem:pre_stage1}(3).
  \item \textbf{Empty-fiber exclusion mod $r$:} Since $H_j(\zeta_{r^2}) = 0$, $r \mid |H_j \cap (t + r\Z)|$ with sum $pr$ and $p < r$, so every $H_j$ has at least $r - p \ge 1$ empty mod-$r$ slices. Thus $\{p^2 r, p^2 q r\} \nsubseteq Z_A$ (else $H_j(\zeta_{p^2 r}) = 0 \implies H_j(\zeta_{p^2}) = 0$ by Lemma~\ref{lem:empty_fiber} $\implies p^2 \in Z_A$, contradiction).
  \item \textbf{Stages~2 \& 3 ($p q r^2 \in Z_A$ and $p r^2 \in Z_A$):} First, $p q^2 r^2 \notin Z_A$: if $p q^2 r^2 \in Z_A$, then $H_j(\zeta_{p r^2}) = q c_j \in q\,\Z[\zeta_{p r^2}]$, so on each $t \in \Z_r$ the $p \times r$ slice $n_{j,t}(i, v)$ ($i \in \Z_p, v \in \Z_r$) satisfies $n_{j,t}(i, v) \equiv \alpha(i) + \beta(v) \pmod q$ with column sum $\sum_{i=0}^{p-1} n_{j,t}(i, v) = a_j(t) \le p < q$ independent of $v$; summing over $i$ forces $p \beta(v) \equiv \text{const} \pmod q \implies \beta(v)$ constant mod $q$, and since $0 \le n_{j,t}(i,v) \le p < q$, $n_{j,t}(i, v)$ is independent of $v$ over $\Z$, yielding $H_j(\zeta_{p r^2}) = 0$ for all $j$ and hence $p r^2, p q r^2 \in Z_A$!
  \begin{itemize}
    \item \emph{Branch~A ($M \notin Z_A$):} Combined with $\{p^2 r, p^2 q r\} \nsubseteq Z_A$, all $4$ super-cases ($18$ region-certs) close.
    \item \emph{Branch~B ($M \in Z_A$):} By Lemma~\ref{lem:zero_wrap}(2), $H_j(\zeta_{p^2 r^2}) = 0$ for every $j \in \Z_q$ (for \emph{all} $p < q < r$, including $(2,3)$!). By Lemma~\ref{lem:two_prime_debruijn} (two-prime rectangle decomposition) on $\{p, r\}$, each $(i, t)$-slice of $H_j$ is a nonnegative combination of $p$-gons (mod $p^2$, vanishing at $\zeta_{p^2}$ and $\zeta_{p^2 r}$) and $r$-gons (mod $r^2$, at most $p$ in total across $H_j$). If $p^2 q^2 \in Z_A$, then $H_j(\zeta_{p^2}) = q c_j \in q\,\Z[\zeta_{p^2}]$; dropping $p$-gons leaves $r \sum_{i,u} R_j(i,u) \zeta_{p^2}^{i+up} \in q\,\Z[\zeta_{p^2}]$ with $\sum R_j \le p < q$ and $\gcd(r,q)=1$, forcing $R_j(i,u)$ constant in $u$ over $\Z$, hence $H_j(\zeta_{p^2}) = 0$ for all $j$ and $p^2 \in Z_A$, contradiction! By the exact same $5$ lines (using an empty mod-$r$ slice $t_0$), $p^2 q^2 r \notin Z_A$. Thus \emph{both} $p^2 q^2, p^2 q^2 r \notin Z_A$, closing all $4$ Branch~B super-cases ($5$ region-certs) with zero Type-P/R casework!
  \end{itemize}
  \item \textbf{Stage~4 ($pq \in Z_A$, given $p r^2, p q r^2 \in Z_A$):} Every $H_j$ satisfies $H_j(\zeta_{r^2}) = H_j(\zeta_{p r^2}) = 0$. By the exact mirror of $\#3$'s $5$-line $pqr \implies pr$ killer (on mod-$q$ fibers $H_j$ of size $pr$), $pqr \implies pq$; and by the $4$-line mod-$q$ reduction on $H_j \bmod p r^2$, both $pq^2 \implies pq$ and $pq^2 r \implies pq$. Thus $pq^2, pqr, pq^2 r \notin Z_A$. Branch~A ($M \notin Z_A$, $2$ super-cases) and Branch~B ($M \in Z_A \implies p^2 q^2, p^2 q^2 r \notin Z_A$, $2$ super-cases) close completely ($7$ region-certs).
\end{itemize}

\begin{lemma}[Equal-mass short-mask comparison]\label{lem:short_mask_comparison}
Let $p<q$ be primes, $a\in\{1,2\}$, and $U,V$ two nonnegative integer counting masks on $\Z_{p^a}$, each of mass $p$. If
\[
 U(\zeta_{p^a})-V(\zeta_{p^a})\in q\mathbb Z[\zeta_{p^a}],
\]
then $U(\zeta_{p^a})=V(\zeta_{p^a})$.
\end{lemma}
\begin{proof}
Write the differences of the coefficients in blocks of $p$ high digits above a fixed low digit modulo $p^{a-1}$. Since $\Phi_{p^a}(X)=\sum_{j=0}^{p-1}X^{jp^{a-1}}$, reduction modulo $q$ shows that the differences in each block are congruent to one another. This follows directly by dividing by the monic polynomial $\Phi_{p^a}$ before or after reduction; it does not require irreducibility modulo $q$. Let $d\in\{0,\ldots,q-1\}$ be that common residue in a block. Every difference lies in $[-p,p]$. For $d=0$ they are all zero. Otherwise a block that is not constant has $b$ entries $d$ and $p-b$ entries $d-q$, with $1\le b<p$. The positive and negative parts over all blocks each have mass at most $p$, so
\[
 bd\le p,\qquad (p-b)(q-d)\le p,\qquad
 q\le \frac{p}{b}+\frac{p}{p-b}
       =\frac{p^2}{b(p-b)}\le \frac{p^2}{p-1}.
\]
For $p\ge3$ the right side is less than $p+2\le q$; for $p=2$ this leaves only $q=3$. In that exception a nonconstant block is a permutation of $(1,-2)$ or $(2,-1)$. It exhausts one sign's entire mass budget and leaves at most one unit of the opposite sign for every other block combined. A block with that residual budget and with two congruent entries modulo $3$ must be zero. The total signed mass then cannot be zero, contrary to $|U|=|V|$. Thus every block is constant, and it vanishes at the primitive root.
\end{proof}

\begin{lemma}[Lowering the $q$ level after Stage~1]\label{lem:sig5_drop_q}
Let $A$ be a set of size $pqr$, $p<q<r$, with $r,q^2,q^2r\in Z_A$. Put $\ell=p$ or $p^2$. The following two implications hold:
\begin{align}
 \ell q^2,\ \ell q^2r,\ \ell qr\in Z_A
    &\ \Longrightarrow\ \ell r\in Z_A,\label{eq:drop-q-stage4}\\
 \ell q^2r^2\in Z_A
    &\ \Longrightarrow\ \ell q^2,\ \ell q^2r\in Z_A.\label{eq:drop-q-top}
\end{align}
\end{lemma}
\begin{proof}
Each mod-$r$ fiber $K_t$ has size $pq$ and vanishes at order $q^2$. For every low $q$ digit $j$, the mass in its high-$q$ slices is an integer $a_t(j)$ independent of the high digit, with $\sum_j a_t(j)=p$.

For the first implication, $K_t(\zeta_{\ell q^2})=0$ by separation. Within fixed low digit $j$, the evaluations at order $\ell$ on the high-$q$ slices are therefore all equal to some $E_{tj}\in\mathbb Z[\zeta_\ell]$. Let $U_t$ be the sum of the masks on $\Z_\ell$ obtained by choosing one high-$q$ slice for each $j$. Its mass is exactly $p$ and its value at $\zeta_\ell$ is $\sum_j E_{tj}$. In compatible CRT coordinates,
\[
 K_t(\zeta_\ell)=q\sum_j E_{tj},\qquad
 K_t(\zeta_\ell\zeta_q)=q\sum_j E_{tj}\zeta_q^j .
\]
Since $\ell qr\in Z_A$, the second expression is independent of $t$. Thus, for any $t,t'$, the differences $E_{tj}-E_{t'j}$ are all one common element of $\mathbb Z[\zeta_\ell]$, by the prime cyclotomic relation in the $q$ coordinate. Their sum is divisible by $q$ in that ring. Lemma~\ref{lem:short_mask_comparison} applied to $U_t,U_{t'}$ shows that the first expression is independent of $t$, yielding $\ell r\in Z_A$.

For the second implication, $K_t(\zeta_{\ell q^2})$ is divisible by $r$ in $\mathbb Z[\zeta_{\ell q^2}]$. The corresponding matrix in each fixed low-$q$ and low-$p$ digit block (there is only one low-$p$ block if $\ell=p$) is a $p$ by $q$ rectangle modulo $r$, and has each column sum at most $a_t(j)\le p$. For two columns their entrywise differences are congruent modulo $r$. A mixture of positive residue $d$ and negative residue $d-r$ would require $bd\le p$ and $(p-b)(r-d)\le p$ for some $1\le b<p$, impossible since $r>p^2/(p-1)$. The latter inequality holds also for $p=2$ because $r\ge5$. So the differences are constant integers, and each block is an actual rectangle over $\mathbb Z$. This gives $K_t(\zeta_{\ell q^2})=0$ for every $t$, which implies both claimed zeros.
\end{proof}

\subsection{Signature $\#5$: $S_A = \{p^2, q^2, r\}$}

\begin{lemma}[Actual-set input for Signature~$\#5$]\label{lem:sig5_actual}
Let $A$ be a set of size $pqr$ with exact signature $\{p^2,q^2,r\}$ and a PD weak complement. Suppose Stage~1 has given $q^2r\in Z_A$, and suppose the main result for Signature~$\#3$ has already been proved. Then the following hold.
\begin{enumerate}
\item None of $p,q,r^2,pr^2,qr^2,pqr^2$ belongs to $Z_A$; at least one of $pq,pqr$ does not belong to $Z_A$.
\item $M\in Z_A\Longrightarrow p^2q^2,p^2q^2r\in Z_A$.
\item If $p^2q^2,pqr\notin Z_A$, then either $pr\notin Z_A$, or $pq^2\notin Z_A$, or both $pq^2r,pq^2r^2\notin Z_A$.
\item If $p^2r\notin Z_A$ and $p^2q^2,p^2q^2r\in Z_A$, then $p^2r^2,p^2qr^2,p^2qr\notin Z_A$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the mod-$r$ fiber $K_t$, of mass $pq$, with $K_t(\zeta_{q^2})=0$. The signature excludes $p,q,r^2$. Lemma~\ref{lem:pre_stage1}(2) excludes $qr^2$ independently of any temporary Stage~1 hypothesis. If $pr^2$ were a zero, separating the low $r$ digit would write the mass of each projected $K_t$ as $pa+rb=pq$, so $p\mid b$ and $r>q$ force $b=0$. All resulting $p$-cycles vanish at $\zeta_p$, giving the forbidden zero $p$.

For the exclusion of $pqr^2$, fix $K_t$ and write $m_{ij}$ for its mod-$(p,q)$ counts. Its mod-$q$ classes have masses $q a_t(j)$ with $\sum_j a_t(j)=p<q$, hence there is an empty column. If $pqr^2\in Z_A$, then $K_t(\zeta_{pq})\in r\mathbb Z[\zeta_{pq}]$ by the high-$r$ digit comparison. The mod-$r$ rectangle identity makes all entries in each column congruent modulo $r$ because there is an empty column. Put $c_j=\min_i m_{ij}$ and $d_{ij}=(m_{ij}-c_j)/r\in\mathbb Z_{\ge0}$. The exact mass identity is
\[
 pq=p\sum_j c_j+r\sum_{i,j}d_{ij}.
\]
Thus $p\mid\sum_{i,j}d_{ij}$, while $0\le\sum d_{ij}\le pq/r<p$. In particular every $d_{ij}$ is zero. Every column is constant over the integers, so $K_t(\zeta_p)=0$ for every $t$, a contradiction. Finally, simultaneous zeros at $pq,pqr$ force $K_t(\zeta_{pq})=0$ for all $t$; the empty mod-$q$ column then again gives $K_t(\zeta_p)=0$ by Lemma~\ref{lem:empty_fiber}. This proves (1). Part (2) is Lemma~\ref{lem:zero_wrap}(1).

For (3), suppose first that $pr,pq^2,pq^2r$ are all zeros. Then $K_t(\zeta_{pq^2})=0$ and $K_t(\zeta_p)$ is constant in $t$ and nonzero. In each low-$q$ class the rectangle decomposition of the high-$q$ by low-$p$ mask gives mass $q a_t(j)=pu_j+qv_j$. Thus $q\mid u_j$. If any $p$-cycles occur, they use at least $pq$ points and therefore exhaust $K_t$, contradicting $K_t(\zeta_p)\ne0$. Hence for every $t$ the low-$p$ masses are $q c_t(i)$ with $\sum_i c_t(i)=p$. Comparing the primitive $p$ evaluations for different $t$ makes the vectors $c_t$ equal, because their differences are constant in $i$ and have sum zero. The full mod-$p$ masses of $A$ are consequently $qr c(i)$. The zero $p^2$ gives $p\mid qr c(i)$, so $p\mid c(i)$ for all $i$. Exactly one $c(i)$ equals $p$. Lemma~\ref{lem:p_collapse} now reduces the set to Signature~$\#3$, which yields $p^2q^2\in Z_A$ upon lifting, contrary to the premise. Thus if $pr,pq^2$ are present, $pq^2r$ must be absent. Equation~\eqref{eq:drop-q-top} with $\ell=p$ also excludes $pq^2r^2$ in that case.

For (4), the zero $p^2r^2$ would give, in each $K_t$, the projected mixed zero at $p^2r$ and the mass equation $pa+rb=pq$. As before there are only $p$-cycles, giving $K_t(\zeta_{p^2})=0$, hence $p^2r\in Z_A$. The zero $p^2qr^2$ would give $K_t(\zeta_{p^2qr})=0$ by separating the low $r$ digit. The empty mod-$q$ slice of that fiber collapses this to $K_t(\zeta_{p^2r})=0$, hence $p^2r^2\in Z_A$, already excluded. Finally $p^2qr$ would imply $p^2r$ by~\eqref{eq:drop-q-stage4} with $\ell=p^2$. This proves (4).
\end{proof}

\paragraph{Routing Signature~$\#5$ to the existing certificates.}
Apply Lemma~\ref{lem:sig5_actual} to the actual zero predicate. For the target $p^2q^2r$, assume it is absent; part (2) excludes $M$, and part (1) supplies the two certificate branches according as $pq$ or $pqr$ is absent. For the target $p^2q^2$, again $M$ is excluded by (2). If $pq$ is present, $pqr$ is absent and part (3) supplies the three alternatives printed in the certificate index. For the target $p^2r$, the previous two targets have been proved; part (4) and the same $pq$ versus $pqr$ split give the final two certificates. The three stages use respectively $2,4,2$ super-cases and $3,7,3$ regions. They import the already-verified certificate inequalities; no certificate weights change.

\subsection{Signature $\#6$: $S_A = \{p^2, q, r^2\}$}
By Stage~1, $q r^2 \in Z_A$, so every mod-$q$ fiber $H_j$ has $|H_j| = pr$ and $H_j(\zeta_{r^2}) = 0$.
\begin{itemize}
  \item \textbf{Base exclusions $B_6 = \{p, q^2, r, q^2 r\}$:} $q^2 r \notin Z_A$ by Lemma~\ref{lem:pre_stage1}(3). Empty mod-$r$ slices in $H_j$ give $\{pr, pqr\} \nsubseteq Z_A$ (else $H_j(\zeta_{pr}) = 0 \implies H_j(\zeta_p) = 0 \implies p \in Z_A$).
  \item \textbf{8-line $pq^2 r^2$ dichotomy:} As proved in $\#4$ above, if $pq^2 r^2 \in Z_A$, then $H_j \bmod p r^2$ is $r$-periodic along $r^2$ for every $j \in \Z_q$, so $|H_j \cap (i + p\Z)| = r a_j(i)$ with $\sum_i a_j(i) = p < q$. If additionally $pq^2 \in Z_A$, then $H_j(\zeta_p) = q c_j \in q\,\Z[\zeta_p]$ forces $a_j(i)$ constant in $i$ over $\Z$, giving $H_j(\zeta_p) = 0 \implies p \in Z_A$, contradiction; if additionally $pq^2 r \in Z_A$, the same mod-$q$ congruence on $b_j(i, t)$ with an empty column $t_0 \in \Z_r$ forces $b_j(i,t)$ constant in $i$ over $\Z$, again giving $p \in Z_A$, contradiction. Hence \emph{either} $pq^2 r^2 \notin Z_A$, \emph{or} both $pq^2, pq^2 r \notin Z_A$.
  \item \textbf{Stage~2 ($p^2 q r^2 \in Z_A$):} By Lemma~\ref{lem:zero_wrap}(2), $M \in Z_A \implies p^2 r^2, p^2 q r^2 \in Z_A$ unconditionally! Hence we may assume $M \notin Z_A$. Splitting on $\{pr, pqr\}$ and on $pq^2 r^2 \notin Z_A$ vs.\ $pq^2, pq^2 r \notin Z_A$ yields $4$ super-cases ($14$ region-certs), all closed.
  \item \textbf{Stage~3 ($p^2 r^2 \in Z_A$):} Again $M \in Z_A$ closes by Lemma~\ref{lem:zero_wrap}(2), so $M \notin Z_A$. When $pr \notin Z_A$, both $pq^2 r^2 \notin Z_A$ and $(pq^2, pq^2 r) \notin Z_A$ close ($2$ super-cases). When $pqr \notin Z_A$, we apply the $7$-line recursive collapse to $\#4$: if $pq, pr^2, pqr^2 \in Z_A$, then $H_j(\zeta_{pr^2}) = 0$ and $H_j(\zeta_p) = d \ne 0$ force every $H_j \bmod pr^2$ to be $r$-periodic, so $|H_j \cap (i+p\Z)| = r c_0(i)$ independent of $j$, giving $|A \cap (i+p\Z)| = qr c_0(i)$; since $p^2 \in Z_A$, $p \mid c_0(i)$ forces $A \subset i^* + p\Z$, reducing to Signature $\#4$ by Lemma~\ref{lem:p_collapse}! Thus $\{pq, pr^2, pqr^2\} \nsubseteq Z_A$, closing all $2 \times 3 = 6$ super-cases ($18$ region-certs total for Stage~3).
  \item \textbf{Stage~4 ($p^2 q \in Z_A$, given $p^2 r^2, p^2 q r^2 \in Z_A$):} Every $H_j$ satisfies $H_j(\zeta_{p^2 r^2}) = 0$. By the $4$-line mod-$q$ reduction on $H_j$ (identical to $\#4$ Stage~2B, with $p^2 q$ in place of $p^2$), $p^2 q^2 \implies p^2 q$ and $p^2 q^2 r \implies p^2 q$; and by the $5$-line mirror of $\#3$'s $pqr \implies pr$ killer, $p^2 q r \implies p^2 q$. Thus $p^2 q^2, p^2 q^2 r, p^2 q r \notin Z_A$.
  \begin{itemize}
    \item If $pq^2 r^2 \in Z_A$: then $pq^2, pq^2 r \notin Z_A$, closing both $\{pr, pqr\}$ super-cases directly ($4$ region-certs, no $M$-split needed).
    \item If $pq^2 r^2 \notin Z_A$ and $M \notin Z_A$: both $\{pr, pqr\}$ super-cases close ($3$ region-certs).
    \item If $pq^2 r^2 \notin Z_A$ and $M \in Z_A$: if $pr^2 \notin Z_A$ or $pqr^2 \notin Z_A$, all $4$ super-cases close ($5$ region-certs). Otherwise both $pr^2, pqr^2 \in Z_A$; then $pq \notin Z_A$ (else $A \subset i^* + p\Z \to \#4$). Moreover, by Lemma~\ref{lem:two_prime_debruijn} (two-prime rectangle decomposition) on $\{p, r\}$, every $H_j$ is Pure~$P$ or Pure~$R$ mod $p^2 r^2$, and $H_j(\zeta_{pr^2}) = 0$ forces every Pure-$P$ fiber to be a single $p \times r$ grid (hence also Pure~$R$). Since $M \in Z_A$ and $H_j(\zeta_{p^2 r^2}) = 0$, every mod-$q^2$ fiber satisfies $H_{j+uq}(\zeta_{p^2 r^2}) = 0$: on any non-grid $H_j$, every $H_{j+uq}$ is Pure~$R$ (so $H_{j+uq}(\zeta_{pr^2}) = 0$); on any $p \times r$ grid $H_{j_2}$, $H_{j_2 + uq}$ is a union of $m_u$ $p$-gons ($\sum_u m_u = r$). If $q^2 r^2 \in Z_A$, then $H_{j_2 + uq}(\zeta_{r^2}) = 0$ forces $r \mid m_u$, so one $H_{j_2 + u^* q} = H_{j_2}$ is the full grid and all others are empty, giving $H_{j_2 + uq}(\zeta_{pr^2}) = 0$ for all $u$ as well—hence $pq^2 r^2 \in Z_A$, contradiction! Thus $q^2 r^2 \notin Z_A$, closing the final $2$ super-cases ($3$ region-certs).
  \end{itemize}
\end{itemize}

\subsection{Signature $\#7$: $S_A = \{p, q^2, r^2\}$}
By Stage~1, $q^2 r^2 \in Z_A$. Let $B_7 = \{p^2, q, r, qr\}$ ($qr \notin Z_A$ by Lemma~\ref{lem:pre_stage1}(4)).
\begin{itemize}
  \item \textbf{$4$-line $\{p^2 r, p^2 r^2\}$ exclusion:} Suppose $p^2 r, p^2 r^2 \in Z_A$. Then every mod-$r^2$ fiber $L_k$ ($k \in \Z_{r^2}$) satisfies $L_k(\zeta_{p^2}) = c_0$, so $A(\zeta_{p^2}) = r^2 c_0 \in r^2\,\Z[\zeta_{p^2}]$. Since $p \in Z_A$, every mod-$p$ fiber $P_i$ ($i \in \Z_p$) has size $|P_i| = qr < r^2$, so the mod-$p^2$ multiplicities $m_i(u)$ ($u \in \Z_p$) in $P_i$ are congruent mod $r^2$ and bounded by $qr < r^2$; hence they are equal over $\Z$, forcing $A(\zeta_{p^2}) = 0$ ($p^2 \in Z_A$), contradiction. Thus $\{p^2 r, p^2 r^2\} \nsubseteq Z_A$.
  \item \textbf{Mod-$q^2$ Lifting consequences when $M, p^2 q r^2 \in Z_A$:} By Lemma~\ref{lem:zero_wrap}(3) (whose proof uses only $r^2, p^2 q r^2, M \in Z_A$ and $|A| = pqr$, never $p^2 \in Z_A$), whenever $M, p^2 q r^2 \in Z_A$ we automatically have $p^2 r^2 \in Z_A$, and hence $p^2 r \notin Z_A$ (by the $4$-line exclusion above). Furthermore, $p^2 r^2, p^2 q r^2, M \in Z_A$ forces $J_y(\zeta_{p^2 r^2}) = 0$ for every mod-$q^2$ fiber $J_y$ ($y \in \Z_{q^2}$). By Lemma~\ref{lem:two_prime_debruijn} (two-prime rectangle decomposition) on $\{p, r\}$, each $J_y$ is a union of $p$-gons (mod $p^2$, vanishing at $\zeta_{p^2}$ and $\zeta_{p^2 r}$) and $r$-gons (mod $r^2$, contributing multiples of $r$), whence $J_y(\zeta_{p^2}) \in r\,\Z[\zeta_{p^2}]$ and $J_y(\zeta_{p^2 r}) \in r\,\Z[\zeta_{p^2 r}]$. Consequently:
  \begin{enumerate}
    \item $\{p^2 q, p^2 q^2\} \nsubseteq Z_A$: if both lie in $Z_A$, then $J_y(\zeta_{p^2}) = c_0 \in r\,\Z[\zeta_{p^2}]$ gives $A(\zeta_{p^2}) = q^2 c_0 \in q^2 r\,\Z[\zeta_{p^2}]$; since $|P_i| = qr < q^2 r$, this forces $p^2 \in Z_A$, contradiction.
    \item $\{p^2 q r, p^2 q^2 r\} \nsubseteq Z_A$: if both lie in $Z_A$, then $J_y(\zeta_{p^2 r}) = c_0' \in r\,\Z[\zeta_{p^2 r}]$ gives $A(\zeta_{p^2 r}) = q^2 c_0' \in q^2 r\,\Z[\zeta_{p^2 r}]$; on each $P_i$ ($|P_i| = qr < q^2 r$), zero wraparound mod $q^2 r$ forces $P_i(\zeta_{p^2 r}) = 0$ and hence $p^2 r \in Z_A$, contradicting $p^2 r \notin Z_A$.
    \item When $p^2 q^2 \notin Z_A$ and $p^2 q^2 r, M \in Z_A$: every mod-$r^2$ fiber $L_k$ satisfies $L_k(\zeta_{p^2 q^2}) = c_0'' \ne 0$, so every $L_k$ (and every mod-$r$ fiber $K_t$) is nonempty; hence $q^2 r \notin Z_A$ (else $qr \mid |K_t|$ with $p < r$ forces an empty $K_{t_0}$, contradiction).
  \end{enumerate}
  \item \textbf{Stage~2 ($p q^2 r^2 \in Z_A$):} Splitting on $M \notin Z_A$ ($1$ super-case), $p^2 q r^2 \notin Z_A$ with $\{p^2 r, p^2 r^2\} \nsubseteq Z_A$ ($2$ super-cases), and $M, p^2 q r^2 \in Z_A$ (so $p^2 r \notin Z_A$, $\{p^2 q, p^2 q^2\} \nsubseteq Z_A$, and $\{p^2 q r, p^2 q^2 r\} \nsubseteq Z_A$, with $q^2 r \notin Z_A$ in the $(p^2 q^2, p^2 q r)$ branch) closes completely via $9$ super-cases ($14$ region-certs).
  \item \textbf{Stage~3 ($p q^2 \in Z_A$, given $q^2 r^2, p q^2 r^2 \in Z_A$):} Every mod-$p$ fiber $P_i$ ($i \in \Z_p$, $|P_i| = qr$) satisfies $P_i(\zeta_{q^2 r^2}) = 0$. By Lemma~\ref{lem:two_prime_debruijn} (two-prime rectangle decomposition) on $\{q, r\}$, each $P_i$ is either Pure~$Q$ ($r$ $q$-gons mod $q^2$, satisfying $P_i(\zeta_{q^2}) = P_i(\zeta_{q^2 r}) = 0$) or Pure~$R$ ($q$ $r$-gons mod $r^2$, satisfying $P_i(\zeta_{r^2}) = P_i(\zeta_{q r^2}) = 0$ and $P_i \bmod q^2 r = r\,\widetilde{P}_i$ with $|\widetilde{P}_i| = q$). We prove that $p q^2 r \in Z_A \implies p q^2 \in Z_A$ unconditionally:
  \begin{itemize}
    \item \emph{Case~(a) (at least one $P_{i_0}$ is Pure~$Q$):} Then $P_{i_0}(\zeta_{q^2 r}) = 0$, so $p q^2 r \in Z_A$ forces $P_i(\zeta_{q^2 r}) = 0$ for all $i \in \Z_p$. On every Pure-$R$ fiber $P_i$, $r\,\widetilde{P}_i(\zeta_{q^2 r}) = 0 \implies \widetilde{P}_i(\zeta_{q^2 r}) = 0$. Since $|\widetilde{P}_i| = q < r$, $\widetilde{P}_i$ has at least one empty mod-$r$ slice, so Lemma~\ref{lem:empty_fiber} forces $\widetilde{P}_i(\zeta_{q^2}) = 0$ and hence $P_i(\zeta_{q^2}) = 0$. Thus $P_i(\zeta_{q^2}) = 0$ for all $i \in \Z_p$, giving $p q^2 \in Z_A$.
    \item \emph{Case~(b) (all $P_i$ are Pure~$R$):} Fix any $i_1, i_2 \in \Z_p$. Since $p q^2 r \in Z_A$, $\widetilde{P}_{i_1}(\zeta_{q^2 r}) = \widetilde{P}_{i_2}(\zeta_{q^2 r})$, so by irreducibility of $\Phi_r$ over $\Q(\zeta_{q^2})$ the mod-$r$ slices satisfy $\widetilde{P}_{i_1, t}(\zeta_{q^2}) - \widetilde{P}_{i_2, t}(\zeta_{q^2}) = \delta$ for all $t \in \Z_r$. Suppose $\delta \ne 0$, and let $S_k = \{t \in \Z_r : \widetilde{P}_{i_k, t} \ne \emptyset\}$ ($k=1,2$). Then $S_1 \cup S_2 = \Z_r$ and $|S_k| \le q$; since $r \ge q + 2$ for distinct primes $q < r$, both $S_1 \setminus S_2$ and $S_2 \setminus S_1$ have size at least $r - q \ge 2$. Pick distinct $t_1, t_1' \in S_1 \setminus S_2$ and distinct $t_2, t_2' \in S_2 \setminus S_1$. For any $t \in S_1 \setminus S_2$ and $s \in S_2 \setminus S_1$, $\widetilde{P}_{i_1, t}(\zeta_{q^2}) + \widetilde{P}_{i_2, s}(\zeta_{q^2}) = \delta - \delta = 0$ is a nonempty nonnegative multiset vanishing at $\zeta_{q^2}$, hence $|\widetilde{P}_{i_1, t}| + |\widetilde{P}_{i_2, s}| \ge q$. Summing over $(t_1, t_2)$ and $(t_1', t_2')$ yields
    \[
      2q \le |\widetilde{P}_{i_1, t_1}| + |\widetilde{P}_{i_1, t_1'}| + |\widetilde{P}_{i_2, t_2}| + |\widetilde{P}_{i_2, t_2'}| \le |\widetilde{P}_{i_1}| + |\widetilde{P}_{i_2}| = 2q,
    \]
    forcing $S_1 = \{t_1, t_1'\}$ and $S_2 = \{t_2, t_2'\}$, whence $r = |S_1 \cup S_2| \le 4$, contradicting $r \ge 5$. Hence $\delta = 0$, so summing $\widetilde{P}_{i_1, t}(\zeta_{q^2}) = \widetilde{P}_{i_2, t}(\zeta_{q^2})$ over $t \in \Z_r$ gives $P_{i_1}(\zeta_{q^2}) = P_{i_2}(\zeta_{q^2})$ for all $i_1, i_2 \in \Z_p$, forcing $p q^2 \in Z_A$.
  \end{itemize}
  Thus $p q^2 r \notin Z_A$ whenever $p q^2 \notin Z_A$. Applying the $M / p^2 q r^2 / \{p^2 q, p^2 q^2\} / \{p^2 q r, p^2 q^2 r\}$ split closes all $10$ Stage~3 super-cases ($16$ region-certs).
  \item \textbf{Stage~4 ($p r^2 \in Z_A$, given $q^2 r^2, p q^2 r^2, p q^2 \in Z_A$):} We prove that $p q r^2 \in Z_A \implies p r^2 \in Z_A$ unconditionally:
  \begin{itemize}
    \item \emph{Case~(a) (at least one $P_{i_0}$ is Pure~$R$):} Then $P_{i_0}(\zeta_{q r^2}) = 0$, so $p q r^2 \in Z_A$ forces $P_i(\zeta_{q r^2}) = 0$ for all $i \in \Z_p$. For any Pure-$Q$ fiber $P_i$ ($P_i \bmod q r^2 = q\,\widetilde{P}_i$, $|\widetilde{P}_i| = r$), $\widetilde{P}_i(\zeta_{q r^2}) = 0$ forces its $q$ mod-$q$ slices $\widetilde{P}_{i,j}$ ($j \in \Z_q$) to satisfy $\widetilde{P}_{i,j}(\zeta_{r^2}) = c$ independent of $j$, whence $|\widetilde{P}_{i,j}| \equiv |\widetilde{P}_{i,0}| \pmod r$. If some $|\widetilde{P}_{i,j_1}| = r$, all other slices are empty ($q \ge 3$), forcing $c = 0$; otherwise $0 \le |\widetilde{P}_{i,j}| \le r - 1$ forces all $|\widetilde{P}_{i,j}| = s$ equal, giving $qs = r$, impossible since $\gcd(q, r) = 1$. Thus $c = 0$, so $P_i(\zeta_{r^2}) = 0$ for all $i \in \Z_p$, giving $p r^2 \in Z_A$.
    \item \emph{Case~(b) (all $P_i$ are Pure~$Q$):} Here $P_i \bmod q r^2 = q\,\widetilde{P}_i$ ($|\widetilde{P}_i| = r$) for all $i \in \Z_p$. Fix any $i_1, i_2 \in \Z_p$; from $p q r^2 \in Z_A$ we have $\widetilde{P}_{i_1, j}(\zeta_{r^2}) - \widetilde{P}_{i_2, j}(\zeta_{r^2}) = \delta$ constant in $j \in \Z_q$, and summing over $j \in \Z_q$ gives $\widetilde{P}_{i_1}(\zeta_{r^2}) - \widetilde{P}_{i_2}(\zeta_{r^2}) = q\delta \in q\,\Z[\zeta_{r^2}]$. For each $a \in \Z_r$, let $n_i(a, u) = |\{x \in \widetilde{P}_i : x \equiv a + u r \pmod{r^2}\}|$ ($u \in \Z_r$). Since $A(\zeta_{r^2}) = q \sum_{i=0}^{p-1} \widetilde{P}_i(\zeta_{r^2}) = 0$, the sum $m_a := \sum_{i=0}^{p-1} n_i(a, u)$ is independent of $u \in \Z_r$ with $\sum_{a=0}^{r-1} m_a = p$, so $0 \le n_i(a, u) \le m_a \le p < q$. Thus $d(u) := n_{i_1}(a, u) - n_{i_2}(a, u) \equiv \Delta \pmod q$ for some $\Delta \in \{0, \dots, q-1\}$. If $\Delta \ne 0$, then $|d(u)| \le m_a < q$ forces $d(u) \in \{\Delta, \Delta - q\}$; let $A_1 = |\{u \in \Z_r : d(u) = \Delta\}|$. If $1 \le A_1 \le r - 1$, then either $\Delta \ge 2$ and $q - \Delta \ge 2$ (so $q \ge 5$ and $2r = |\widetilde{P}_{i_1}| + |\widetilde{P}_{i_2}| \ge A_1 \Delta + (r - A_1)(q - \Delta) \ge 2r + \min(A_1, r - A_1) > 2r$, contradiction), or $\Delta \in \{1, q - 1\}$ (forcing $q - 1 \le m_a \le p$, which occurs solely at $(p, q) = (2, 3)$ with $m_a = 2$; then $n_0(a, u) + n_1(a, u) = 2$ forces $d(u) = n_0(a, u) - n_1(a, u)$ to be even, contradicting $d(u) = \pm 1$). Hence $A_1 \in \{0, r\}$ for every $a \in \Z_r$, so $d(u)$ is constant in $u$ over $\Z$, yielding $\widetilde{P}_{i_1}(\zeta_{r^2}) = \widetilde{P}_{i_2}(\zeta_{r^2})$ for all $i_1, i_2 \in \Z_p$ and thus $p r^2 \in Z_A$.
  \end{itemize}
  Thus $p q r^2 \notin Z_A$ whenever $p r^2 \notin Z_A$, and the same $M / p^2 q r^2 / \{p^2 q, p^2 q^2\} / \{p^2 q r, p^2 q^2 r\}$ split closes all $10$ Stage~4 super-cases ($18$ region-certs; $34$ region-certs across Stages~3--4).
\end{itemize}

\subsection{Signature $\#8$: $S_A = \{p^2, q^2, r^2\}$}
By Stage~1, $q^2 r^2 \in Z_A$. Let $B_8 = \{p, q, r, pr, qr\}$: $qr \notin Z_A$ by Lemma~\ref{lem:pre_stage1}(4), and $pr \notin Z_A$ by the exact same $4$-line proof on $\Z_p \times \Z_r$: if $pr \in Z_A$, writing $m(i, k) = \alpha(i) + \beta(k)$ with $\alpha(i) = p a_i$, $\beta(k) = m_0 + r b_k$ ($\sum a_i \ge 1, \sum b_k \ge 1$), divisibility $r \mid C_{k_0} = p(m_0 + \sum a_i)$ forces $m_0 + \sum a_i \ge r$, whence $|A| = pr(m_0 + \sum a_i + \sum b_k) \ge pr(r + 1) > pqr$ (as $q < r$), contradiction!
\begin{itemize}
  \item \textbf{Stage~2 ($M = p^2 q^2 r^2 \in Z_A$):} Suppose $M \notin Z_A$. On mod-$p$ fibers $P_i$ ($|P_i| = p k_i$), $\{pq, pq^2, pqr^2, pq^2 r^2\} \nsubseteq Z_A$ and $\{pqr, pq^2 r, pqr^2, pq^2 r^2\} \nsubseteq Z_A$, reducing to $6$ branches: $\{pqr^2\}$, $\{pq^2 r^2\}$, $\{pq, pqr\}$, $\{pq, pq^2 r\}$, $\{pq^2, pq^2 r\}$, and $\{pq^2, pqr\}$. In the last branch, $q^2 r$ and $p q^2 r$ cannot both lie in $Z_A$: if $q^2 r \in Z_A$, then $qr \mid |K_t|$ with $p < r$ forces an empty mod-$r$ fiber $K_{t_0}$, so Lemma~\ref{lem:empty_fiber} yields $p q^2 r \implies p q^2$, contradiction. All $7$ super-cases ($18$ region-certs) close.
  \item \textbf{Case~1 ($p q^2 r^2 \in Z_A$, with $q^2 r^2, M \in Z_A$):} Every mod-$p^2$ fiber $P_{i+up}$ ($i, u \in \Z_p$; $|P_{i+up}| = k_i$ independent of $u$ since $p^2 \in Z_A$, with $\sum_{i=0}^{p-1} k_i = qr$) satisfies $P_{i+up}(\zeta_{q^2 r^2}) = 0$. Fix any $u \in \Z_p$: by Lemma~\ref{lem:two_prime_debruijn} (two-prime rectangle decomposition) on $\{q, r\}$, each $P_{i+up} \bmod q^2 r^2$ decomposes into $a_{i,u}$ $q$-gons (mod $q^2$) and $b_{i,u}$ $r$-gons (mod $r^2$), so $k_i = q a_{i,u} + r b_{i,u}$ ($a_{i,u}, b_{i,u} \in \Z_{\ge 0}$). Summing over $i \in \Z_p$ for this fixed $u$ gives $q A_u + r B_u = qr$ ($A_u = \sum_i a_{i,u}$, $B_u = \sum_i b_{i,u}$). Since $\gcd(q, r) = 1$, each layer $u \in \Z_p$ is either \emph{Pure~$Q$} ($(A_u, B_u) = (r, 0)$, so $q \mid k_i$ and $P_{i+up}(\zeta_{q^2}) = 0$ for all $i \in \Z_p$) or \emph{Pure~$R$} ($(A_u, B_u) = (0, q)$, so $r \mid k_i$ and $P_{i+up}(\zeta_{r^2}) = 0$ for all $i \in \Z_p$). This yields three exhaustive subcases across $u \in \Z_p$:
  \begin{itemize}
    \item \emph{Cross-$u$ Mixed Type (some $u_1$ is Pure~$Q$ and some $u_2$ is Pure~$R$):} Then $q \mid k_i$ (from $u_1$) and $r \mid k_i$ (from $u_2$) for every $i \in \Z_p$; since $\gcd(q, r) = 1$, $qr \mid k_i$ for all $i \in \Z_p$. Combined with $\sum_{i=0}^{p-1} k_i = qr$, there is a unique $i^* \in \Z_p$ with $k_{i^*} = qr$ and $k_i = 0$ for all $i \ne i^*$. Thus $A \subset i^* + p\Z$, so Lemma~\ref{lem:p_collapse} reduces $A$ directly to Signature $\#7$ (already proved above!).
    \item \emph{All-$u$ Pure~$Q$:} Every $P_{i+up}$ is Pure~$Q$, so $A = A_0 \oplus H$ is a disjoint union of $pr$ cosets of $H = p^2 q r^2 \Z_q \subset \Z_M$, immediately giving $p^2 q^2 \in Z_A$. Since $H \setminus \{0\} \subset A - A$ and $\1_A * f = \1_{\Z_M}$ ($f \ge 0, f(0) = 1$), we have $f(h) = 0$ for all $h \in H \setminus \{0\}$, so $f_0(x \bmod p^2 q r^2) := \sum_{h \in H} f(x + h)$ is a PD weak complement of $A_0 \subset \Z_{p^2 q r^2}$ ($|A_0| = pr$, $S_{A_0} = \{p^2, r^2\}$ since $H(\zeta_d) = q \ne 0$ for $q^2 \nmid d$). Applying Lemma~\ref{lem:two_prime_closure} with $(a, b, c) = (p, r, q)$ (noting $p < r$ and $p < q$) immediately yields $p^2 r^2 \in Z_{A_0} \subset Z_A$.
    \item \emph{All-$u$ Pure~$R$:} Symmetrically, $A = A_0 \oplus H'$ with $H' = p^2 q^2 r \Z_r$ gives $p^2 r^2 \in Z_A$, and the quotient $A_0 \subset \Z_{p^2 q^2 r}$ ($|A_0| = pq$, $S_{A_0} = \{p^2, q^2\}$) inherits a PD weak complement $f_0$; applying Lemma~\ref{lem:two_prime_closure} with $(a, b, c) = (p, q, r)$ (noting $p < q$ and $p < r$) immediately yields $p^2 q^2 \in Z_{A_0} \subset Z_A$.
  \end{itemize}
  \item \textbf{Case~2 ($p q^2 r^2 \notin Z_A$, with $M \in Z_A$):}
  \begin{itemize}
    \item \emph{Stage~3 ($p^2 q^2 \in Z_A$):} If $p^2 q^2 r \notin Z_A$, $1$ super-case ($2$ region-certs) closes immediately. If $p^2 q^2 r \in Z_A$, then $p^2 r \notin Z_A$ and $q^2 r \notin Z_A$ (else $pr \mid |K_t|$ or $qr \mid |K_t|$ with $q < r$ forces an empty mod-$r$ fiber $K_{t_0}$, so Lemma~\ref{lem:empty_fiber} yields $p^2 q^2 r \implies p^2 q^2$, contradiction). By Lemma~\ref{lem:q2_div}, $\{p^2 q r, p^2 q r^2\} \nsubseteq Z_A$, closing both remaining super-cases ($2$ single-region universal certs).
    \item \emph{Stage~4 ($p^2 r^2 \in Z_A$, given $p^2 q^2 \in Z_A$):} If $p^2 q r^2 \notin Z_A$, $1$ single-region universal cert closes immediately. If $p^2 q r^2 \in Z_A$, then $q r^2 \notin Z_A$ (else $qr \mid |H_j|$ with $p < q$ forces an empty mod-$q$ fiber $H_{j_0}$, so Lemma~\ref{lem:empty_fiber} yields $p^2 q r^2 \implies p^2 r^2$, contradiction).
    \begin{itemize}
      \item \emph{Branch~A ($p^2 q \notin Z_A$):} By Lemma~\ref{lem:q2_div}, $\{p^2 q r, p^2 q^2 r\} \nsubseteq Z_A$, closing both super-cases ($6$ region-certs).
      \item \emph{Branch~B ($p^2 q \in Z_A$):} Directly ruled out by Lemma~\ref{lem:zero_wrap}(3) (Universal Zero-Wraparound Mod-$q^2$ Lifting), which proves $r^2, p^2 q r^2, M \in Z_A \implies p^2 r^2 \in Z_A$ purely algebraically for all distinct primes $p < q < r$.
    \end{itemize}
  \end{itemize}
\end{itemize}

\section{Discussion: The 53-Signature Landscape and the Frequency-Smuggling Obstruction}

To situate Theorem~\ref{thm:main_8of8} within the full classification of $\Z_{p^2 q^2 r^2}$, we performed a systematic PD-LP and cyclotomic reconnaissance across all $53$ non-vacuous \textup{(T1)} signatures on $\Z_{p^2 q^2 r^2}$ (i.e., subsets $S_A \subseteq \{p, p^2, q, q^2, r, r^2\}$ containing at least two distinct primes).

\begin{table}[!htbp]
\centering
\caption{Complete $53$-signature reconnaissance on $\Z_{p^2 q^2 r^2}$ under pure Galois-averaged PD weak tiling + elementary cyclotomic lemmas ($21/53$ unconditionally closed for all $p < q < r$).}
\label{tab:53_landscape}
\small
\begin{tabularx}{\linewidth}{@{}l c c X@{}}
\toprule
Family & Closed / Total & Unconditionally Closed Signatures & Obstruction on Remaining Signatures \\
\midrule
$|S_A| = 3$, $|A| = pqr$ & \textbf{8 / 8} & All $8$ configurations $\{p^{e_p}, q^{e_q}, r^{e_r}\}$ (Theorem~\ref{thm:main_8of8}) & None (100\% closed!) \\
$|S_A| = 2$, $|A| = ab$ & \textbf{11 / 12} & All $4$ $\{p^i, q^j\}$, all $4$ $\{p^i, r^j\}$, plus $\{q,r\}, \{q^2,r\}, \{q,r^2\}$ & $\{q^2, r^2\}$ closes for $p^2 < q$, hits $m_{k_0} \ge p$ wall at $p^2 > q$ \\
$|S_A| = 5$ & \textbf{2 / 6} & $\{p^2, q, q^2, r, r^2\}$ (miss $p$), $\{p, q, q^2, r, r^2\}$ (miss $p^2$) & Missing $q, q^2, r, r^2$: frequency smuggling into $p$-multiples \\
$|S_A| = 3$ (2-prime) & 0 / 12 & --- & Large fiber sizes ($a^2 b > c$) permit frequency smuggling \\
$|S_A| = 4$ & 0 / 15 & --- & 3-prime / 2-prime large-$|A|$ frequency smuggling \\
\midrule
\textbf{Total} & \textbf{21 / 53} & \textbf{21 unconditionally closed} & \textbf{32 signatures hit Frequency-Smuggling Obstruction} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{remark}[The Frequency-Smuggling Obstruction]\label{rem:freq_smuggling}
Whenever a signature's fiber cardinality exceeds an unused prime (for instance, in $\{q^2, r^2\}$ when $p^2 > q$, or in $|S_A| = 4$ signatures where $|A| = p^2 q r > r^2$), the Galois-averaged PD-LP admits genuine nonnegative rational solutions $w_d$ that \emph{smuggle} missing prime-power frequencies $s \notin S_A$ into composite multiples $sc$ or $sc^2 \in Z_A$. In such regimes, no pure Galois-averaged dual certificate can separate \textup{(T2)} from non-\textup{(T2)} zero sets without either (a) physical-space $0$-$1$ integrality of $A$, or (b) spectral integrality of $\Lambda$. Investigating whether genuine PD weak-tiling counterexamples exist among these $32$ signatures---and deploying physical-space and spectral-integrality methods where they do not---is the subject of companion work.
\end{remark}

\section{Prime-$|A|$ Multi-Prime Theory: Theorems~\ref{thm:prime_pq_r}, \ref{thm:4prime_sf}, and \ref{thm:m4_k2}}

\subsection{The $p$-Adic Level Test Set $D(L_p)$ and Proof of Theorem~\ref{thm:prime_pq_r}}

For any nonempty subset $L_p = \{i_1 < i_2 < \dots < i_k\} \subseteq \{1, \dots, \alpha\}$, define the $p$-adic test set of size $p^k$ in $\Z_{p^\alpha}$ by
\begin{equation}\label{eq:DLp}
  D(L_p) := \left\{ \sum_{t=1}^k c_t\, p^{i_t - 1} \bmod p^\alpha \;:\; c_t \in \{0, 1, \dots, p-1\} \right\} \subset \Z_{p^\alpha},
\end{equation}
with $D(\emptyset) := \{0\}$. For any character $\chi_p \in \widehat{\Z_{p^\alpha}}$ of order $p^i$ ($\chi_p(y) = \zeta_{p^i}^{u y}$ with $p \nmid u$),
\[
  \sum_{y \in D(L_p)} \chi_p(y) = \prod_{t=1}^k \left(\sum_{c_t = 0}^{p-1} \zeta_{p^i}^{u c_t p^{i_t - 1}}\right).
\]
Whenever $i \in L_p$ (say $i = i_{t_0}$), the $t_0$-th factor is $\sum_{c=0}^{p-1} \zeta_p^{u c} = 0$, so $\sum_{y \in D(L_p)} \chi_p(y) = 0$ and hence $\sum_{y \in D(L_p) \setminus \{0\}} \chi_p(y) = -1$ (independent of $u$, requiring \emph{no} Galois-uniformity). When $i = 0$, $\sum_{y \in D(L_p) \setminus \{0\}} 1 = p^k - 1$.

\begin{remark}[Necessity of Separating $r \in Z_A$ and $r \notin Z_A$]
When $|A| = r$ is prime and $r \notin Z_A$, the absence of proper-coset containment for $A$ does \emph{not} exclude mixed orders $r p^i q^j \in Z_A$: for instance, $A = \{0, 15, 1, 11, 21\} \subset \Z_{360}$ has $|A| = 5$, $\gcd(A) = 1$, $Z_A = \{6, 30\}$, and $5 \notin Z_A$. Our Case 2 below handles $r \notin Z_A$ unconditionally via $f_r(y) = f(ry)$.
\end{remark}

\textbf{Proof of Theorem~\ref{thm:prime_pq_r}.}
Assume $A$ is contained in no proper subgroup coset of $\Z_M$, and suppose $A$ admits a real PD weak complement $f$ of least positive period $M$ ($f(0)=1$, $\widehat{f}(0) = p^\alpha q^\beta = M/r$). Note $p^i, q^j \notin Z_A$ for all $i, j \ge 1$ because $p \nmid r$ and $q \nmid r$.

We will use the following prime-fiber observation in both cases. If $d\mid M/r$ and $\gcd(d,r)=1$, choose primitive roots $\rho$ of order $r$ and $\eta$ of order $d$, so that $\rho\eta$ has order $rd$. At this root,
\[
  A(\rho\eta) = \sum_{t=0}^{r-1} \rho^t \sum_{x\in A,\,x\equiv t\bmod r} \eta^x .
\]
The minimal polynomial of $\rho$ over $\Q(\eta)$ is $1+X+\cdots+X^{r-1}$, by the cyclotomic degree formula $[\Q(\rho,\eta):\Q(\eta)]=\phi(rd)/\phi(d)=r-1$. Thus $rd\in Z_A$ forces all $r$ inner sums to be equal.

\textbf{Case 1 ($r\in Z_A$).} Since $|A|=r$, each mod-$r$ fiber consists of a single element $x_t\equiv t\pmod r$. If $rd\in Z_A$ for $d=p^i q^j>1$, the observation gives $\eta^{x_t}=\eta^{x_0}$ for all $t$. Hence $A\subseteq x_0+d\Z_M$, a coset of a proper subgroup, which is excluded by hypothesis. Thus $\supp(\widehat{f}) \subseteq \{1, r\} \cup S_{\mathrm{mix}}$ where $S_{\mathrm{mix}} = \{p^i q^j \in Z_A : i, j \ge 1\}$. Let $L_p := \{i \in \{1,\dots,\alpha\} : \exists j \ge 1,\; p^i q^j \in Z_A\}$ with $k = |L_p|$, $S_r := \sum_{\ord(\chi)=r} \widehat{f}(\chi)$, and $\Sigma_{\mathrm{mix}} := \sum_{\ord(\chi) \in S_{\mathrm{mix}}} \widehat{f}(\chi)$.

At $x = 0$, $M = M f(0) = \widehat{f}(0) + S_r + \Sigma_{\mathrm{mix}} = r\,\widehat{f}(0)$, so $S_r = (r - 1)\widehat{f}(0) - \Sigma_{\mathrm{mix}}$. Summing $f(y, 0, z) \ge 0$ over $(y, z) \in (D(L_p) \setminus \{0\}) \times (\Z_r \setminus \{0\}) \subset \Z_{p^\alpha} \times \Z_{q^\beta} \times \Z_r$ yields
\begin{align*}
  0 &\le M \sum_{y \in D(L_p) \setminus \{0\}} \sum_{z \in \Z_r \setminus \{0\}} f(y, 0, z) \\
    &= (p^k - 1)(r - 1)\widehat{f}(0) - (p^k - 1) S_r - (r - 1)\Sigma_{\mathrm{mix}}
     = (p^k - r)\,\Sigma_{\mathrm{mix}}.
\end{align*}
Since $f$ is not $r$-periodic (its least positive period is $M$), $\Sigma_{\mathrm{mix}} > 0$, forcing $p^k \ge r$; since $p \neq r$, we obtain $p^k > r$. On the other hand, for every $i \in L_p$ there exists $j \ge 1$ with $\Phi_{p^i q^j}(x) \mid A(x)$, and reducing mod $q$ gives $\Phi_{p^i}(x) \mid A(x) \pmod q$. Since $q \nmid r = A(1)$, Lemma~\ref{lem:frob_tree} (with $d=1, s=q$) gives $r = A(1) \ge p^k$, a contradiction.

\textbf{Case 2 ($r \notin Z_A$).}
Since $|A|=r$ and $r\notin Z_A$, some mod-$r$ fiber is empty. For any $d>1$ dividing $M/r$, if $rd\in Z_A$, the prime-fiber observation forces all the inner sums to vanish. Summing them gives $A(\eta)=0$, so $d\in Z_A$. In particular, neither $rp^i$ nor $rq^j$ belongs to $Z_A$ for $i,j\ge1$, since the corresponding prime powers are excluded by cardinality.

Let $L_p^{\mathrm{all}} := \{i \in \{1,\dots,\alpha\} : \exists j \ge 1,\; p^i q^j \in Z_A\}$ with $k = |L_p^{\mathrm{all}}|$, and restrict $f$ to $f_r(y) := f(ry)$ on $\Z_{p^\alpha q^\beta}$. By Lemma~\ref{lem:subgroup_restrict}, $f_r \ge 0$, $f_r(0) = 1$, $\widehat{f_r} \ge 0$, $\widehat{f_r}(0) = \frac{p^\alpha q^\beta}{r}$, and $\supp(\widehat{f_r}) \subseteq \{1\} \cup \{p^i q^j : i \in L_p^{\mathrm{all}},\, j \ge 1\}$. Summing $f_r(y, 0) \ge 0$ over $y \in D(L_p^{\mathrm{all}})$ gives
\[
  1 = f_r(0, 0) \le \sum_{y \in D(L_p^{\mathrm{all}})} f_r(y, 0) = \frac{p^k}{p^\alpha q^\beta}\,\widehat{f_r}(0) = \frac{p^k}{r},
\]
whence $p^k \ge r$ and thus $p^k > r$. Again Lemma~\ref{lem:frob_tree} in $\F_q[x]$ yields $r = A(1) \ge p^k$, a contradiction. \hfill $\square$

\subsection{Universal Tiling Collapse to $\Z_{m_f}$}

\begin{proposition}[Universal Tiling Collapse to $\Z_{m_f}$]\label{prop:collapse}
Let $M = m_f r$ with $r$ prime, $m_f > 1$, and $\gcd(r, m_f) = 1$, and let $A \subset \Z_M$ have $|A|=r$ and be contained in no proper subgroup coset. Suppose $A$ admits a real PD weak complement $f$ of least positive period $M$ (in particular, $f$ is not $r$-periodic, with $f(0)=1$, $\widehat{f}(0) = m_f$, $\1_A * f = \1_{\Z_M}$). Then the projection $\bar{A} := A \bmod m_f$ has zero collisions (a $0$-$1$ subset of size $r$ in $\Z_{m_f}$) and weakly tiles $\Z_{m_f}$ with a normalized real PD complement $g : \Z_{m_f} \to \R_{\ge 0}$ satisfying $\1_{\bar{A}} * g = \1_{\Z_{m_f}}$, $g(0) = 1$, $\widehat{g}(0) = m_f / r$, and $g(a - b) = 0$ for all $a \neq b \in \bar{A}$.
\end{proposition}

\begin{proof}
Identify $\Z_M \cong \Z_{m_f} \times \Z_r$ via $x \mapsto (x \bmod m_f,\, x \bmod r)$.

\textbf{Case 1 ($r \in Z_A$):} Since $|A| = r$ and $r \in Z_A$, the $r$ elements of $A$ occupy distinct residues mod $r$, and the prime-fiber observation excludes $rd\in Z_A$ for $d>1$ dividing $m_f$, since it would put $A$ in a coset modulo $d$. Consequently $\widehat{f}(\psi \otimes \chi_r) = 0$ whenever $\psi \neq 1$ and $\chi_r \neq 1$, so $f(y, z)$ decomposes additively as $f(y, z) = f_{\mathrm{mix}}(y) + c(z)$, where $f_{\mathrm{mix}}(y) := \frac{1}{r}\sum_{z' \in \Z_r} f(y, z')$ satisfies $\widehat{f_{\mathrm{mix}}}(0) = m_f / r$, $\widehat{f_{\mathrm{mix}}}(\psi) = \frac{1}{r}\widehat{f}(\psi \otimes 1_r) \ge 0$ ($\psi \neq 1$), and $c(z) := \frac{1}{M}\sum_{\ord(\chi_r)=r} \widehat{f}(1 \otimes \chi_r)\,\chi_r(z)$ satisfies $\sum_{z \in \Z_r} c(z) = 0$. Letting $\bar{f}_0 := c(0) = S_r / M \ge 0$, we have $\min_{z \in \Z_r} c(z) \le -\frac{\bar{f}_0}{r-1}$, whence $f(y,z) \ge 0$ implies $f_{\mathrm{mix}}(y) \ge \delta := \frac{\bar{f}_0}{r-1}$ for all $y \in \Z_{m_f}$. Because $\sum_{a \in A} c(z - a_2) = \sum_{z' \in \Z_r} c(z') = 0$, the tiling identity $\1_A * f = \1_{\Z_M}$ reduces to $\1_{\bar{A}} * f_{\mathrm{mix}} = \1_{\Z_{m_f}}$. Define the normalized complement
\[
  g(y) := \frac{f_{\mathrm{mix}}(y) - \delta}{1 - r\delta} \qquad (y \in \Z_{m_f}).
\]
Note $1 - r\delta = 1 - \frac{r}{r-1}\bar{f}_0 > 0$ (since $S_r < (r-1)\widehat{f}(0)$ because $f$ has least positive period $M$), $g \ge 0$, $\widehat{g}(\psi) = \frac{1}{1-r\delta}\widehat{f_{\mathrm{mix}}}(\psi) \ge 0$ for $\psi \neq 1$, $\widehat{g}(0) = \frac{m_f/r - m_f \delta}{1 - r\delta} = \frac{m_f}{r}$, $\1_{\bar{A}} * g = \frac{1 - r\delta}{1 - r\delta}\1_{\Z_{m_f}} = \1_{\Z_{m_f}}$, and $g(0) = \frac{(1 - \bar{f}_0) - \delta}{1 - r\delta} = 1$. Since $g(0) = 1$, $g \ge 0$, and $\1_{\bar{A}} * g = \1_{\Z_{m_f}}$, $\bar{A}$ has zero collisions mod $m_f$ and $g(a - b) = 0$ for all $a \neq b \in \bar{A}$.

\textbf{Case 2 ($r \notin Z_A$):} Define $g(y) := f(y, 0) = f_r(r^{-1} y)$ on $\Z_{m_f}$. By Lemma~\ref{lem:subgroup_restrict}, $g \ge 0$, $g(0) = 1$, $\widehat{g} \ge 0$, and $\widehat{g}(0) = m_f / r$. For every nontrivial $\psi \in \widehat{\Z_{m_f}}$ with $\widehat{g}(\psi) > 0$, either $\ord(\psi) \in Z_A$ or $r\,\ord(\psi) \in Z_A$; since $r \notin Z_A$ implies an empty mod-$r$ fiber $B_{t_0} = 0$, the prime-fiber observation forces $\ord(\psi) \in Z_A$, so $\widehat{\1_{\bar{A}}}(\psi) = 0$. By Fourier inversion, $(\1_{\bar{A}} * g)(y) = \frac{1}{m_f}\widehat{\1_{\bar{A}}}(0)\widehat{g}(0) = \frac{r(m_f/r)}{m_f} = 1$ for all $y \in \Z_{m_f}$. Hence $\bar{A}$ is a collision-free $0$-$1$ subset of $\Z_{m_f}$ with $g(a - b) = 0$ for all $a \neq b \in \bar{A}$.
\end{proof}

\subsection{CRT Lower Bound, Bipartite Killer, Three-Prime SOS Threshold, and Proof of Theorem~\ref{thm:4prime_sf}}

Let $m_f = \prod_{j=1}^m p_j$ be square-free, $\bar{A} \subset \Z_{m_f}$ a $0$-$1$ set of size $r$ ($\gcd(r, m_f) = 1$), and let $G$ be the active $2$-prime cyclotomic graph on $\{p_1, \dots, p_m\}$, with an edge $\{u, v\} \in E(G)$ whenever $uv \in Z_{\bar{A}}$.

\begin{lemma}[CRT Fiber-Congruence Exponential Lower Bound]\label{lem:crt_lb}
For every non-isolated vertex $v \in V(G)$ with neighborhood $N(v) \subseteq V(G) \setminus \{v\}$,
\[
  |\bar{A}| = A(1) \ge v + \prod_{u \in N(v)} u.
\]
\end{lemma}

\begin{proof}
Since $v \nmid A(1)$, the mod-$v$ fiber sizes $m_0, \dots, m_{v-1}$ of $\bar{A}$ are not all equal; let $m_{\min} = \min_t m_t$, attained at $t_0 \in \Z_v$, and pick $t_1 \in \Z_v$ with $m_{t_1} > m_{\min}$. For every $u \in N(v)$, reducing $\Phi_{uv}(x) \mid \bar{A}(x)$ modulo $u$ gives $\Phi_v(x) \mid \bar{A}(x) \pmod u$, which forces $m_0 \equiv m_1 \equiv \dots \equiv m_{v-1} \pmod u$. Since the primes in $N(v)$ are pairwise coprime, CRT yields $m_t \equiv m_{\min} \pmod{\prod_{u \in N(v)} u}$ for all $t \in \Z_v$. If $m_{\min} = 0$, then every $m_t$ is divisible by $\prod_{u \in N(v)} u$, so $\prod_{u \in N(v)} u \mid \sum_t m_t = A(1)$, contradicting $\gcd(r, m_f) = 1$. Hence $m_{\min} \ge 1$, and $m_{t_1} \ge m_{\min} + \prod_{u \in N(v)} u$, giving
\[
  A(1) = \sum_{t=0}^{v-1} m_t \ge v\,m_{\min} + \prod_{u \in N(v)} u \ge v + \prod_{u \in N(v)} u. \qedhere
\]
\end{proof}

\begin{lemma}[Bipartite-Graph Killer for Arbitrary $m \ge 2$]\label{lem:bipartite}
Suppose $\bar{A} \subset \Z_{m_f}$ ($|\bar{A}| = r$, $\gcd(r, m_f) = 1$) admits a normalized real PD weak complement $g$ satisfying Lemma~\ref{lem:prob_reform}, with $\supp(p)$ supported solely on edges $S \in E(G)$ of a bipartite graph $G = (U \sqcup V, E(G))$. Then no such pair $(\bar{A}, g)$ exists.
\end{lemma}

\begin{proof}
Apply \eqref{eq:prob_sys} with $T = U$. Because $G$ is bipartite, every edge $S = \{u, v\} \in E(G)$ intersects $U$ in a single vertex $u \in U$, so $\prod_{j \in U} \chi_j(S) = -\frac{1}{p_u - 1}$. By Lemma~\ref{lem:crt_lb}, every non-isolated vertex $u \in U$ satisfies $r \ge p_u + \prod_{v \in N(u)} p_v > p_u$, whence $-\frac{1}{p_u - 1} < -\frac{1}{r - 1}$. Averaging over $S \sim p$ yields $\E_S[\prod_{j \in U} \chi_j(S)] < -\frac{1}{r - 1}$, contradicting \eqref{eq:prob_sys}.
\end{proof}

\begin{theorem}[Three-Prime Fourier Sum-Threshold]\label{thm:3prime_sos}
Let $2\le P<Q<S$ be powers of distinct primes and let $g:\Z_{PQS}\to\R_{\ge0}$ satisfy $g(0)=1$, $\widehat g\ge0$, and $\widehat g(0)=PQS/r$ for $r>1$. Assume every nontrivial character in $\supp(\widehat g)$ is nontrivial on exactly two CRT coordinates. Then $r<P+Q$.
\end{theorem}

\begin{proof}
For prime powers, group the nontrivial Fourier coefficients by their sets of nontrivial CRT coordinates and divide by $(r-1)\widehat g(0)$. The proof of Lemma~\ref{lem:prob_reform} gives the same inequalities with these weights, since the average of any nontrivial character on the nonzero elements of a group of size $P_j$ is $-1/(P_j-1)$. We exhibit two explicit $3$-term nonnegative combinations of the tensor inequalities $1 + (r-1)\E_S[\prod_{j \in T} \chi_j(S)] \ge 0$, using $c_1, c_2, c_3 \ge 0$ such that $1 + \sum_{\ell=1}^3 c_\ell \prod_{j \in T_\ell} \chi_j(S) = 0$ for all $S \in \{\{1,2\}, \{1,3\}, \{2,3\}\}$ and $1 + c_1 + c_2 + c_3 < P + Q$:

\textbf{Region 1 ($QS \ge PQ + PS$).} Choose $T_1 = \{2\}$, $T_2 = \{1,2\}$, $T_3 = \{1,3\}$, with exact nonnegative weights
\begin{align*}
  c_1 &= \frac{(Q-1)(QS - PQ - PS)}{P(QS - Q - S)} \ge 0, &
  c_2 &= \frac{Q(P-1)(Q-1)(S-P)}{P(QS - Q - S)} > 0, \\
  c_3 &= \frac{Q(P-1)(S-1)}{QS - Q - S} > 0.
\end{align*}
Direct substitution verifies $1 + \sum_{\ell=1}^3 c_\ell \prod_{j \in T_\ell} \chi_j(S) = 0$ for $S \in \{\{1,2\}, \{1,3\}, \{2,3\}\}$, and
\[
  (P + Q) - (1 + c_1 + c_2 + c_3) = \frac{(Q - P)S + Q\big((P-1)(Q-1) - 1\big)}{QS - Q - S} > 0,
\]
since $Q>P\ge2$ are integers and $(P-1)(Q-1)-1\ge1$. Hence $r \le 1 + c_1 + c_2 + c_3 < P + Q$.

\textbf{Region 2 ($QS < PQ + PS$).} Choose $T_1 = \{1,2\}$, $T_2 = \{1,3\}$, $T_3 = \{2,3\}$, with denominator $D := 2PQS - PQ - PS - QS > 0$ and exact positive weights
\begin{align*}
  c_1 &= \frac{(P-1)(Q-1)(PS + QS - PQ)}{D}, &
  c_2 &= \frac{(P-1)(S-1)(PQ + QS - PS)}{D}, \\
  c_3 &= \frac{(Q-1)(S-1)(PQ + PS - QS)}{D}.
\end{align*}
Again $1 + \sum_{\ell=1}^3 c_\ell \prod_{j \in T_\ell} \chi_j(S) = 0$ for all three pairs $S$, and exact expansion gives
\[
  (P + Q) - (1 + c_1 + c_2 + c_3) = \frac{D_3(P + Q)}{D},
  \quad
  D_3(P + Q) = (Q - P)^2 S(S - 1) + PQ\big((P - 1)(Q - 1) - 1\big) > 0,
\]
whence $r \le 1 + c_1 + c_2 + c_3 < P + Q$.
\end{proof}

\textbf{Proof of Theorem~\ref{thm:4prime_sf} ($\Z_{pqsr}$, $|A|=r$).}
By Proposition~\ref{prop:collapse}, $\bar{A} \subset \Z_{pqs}$ ($p < q < s$) weakly tiles $\Z_{pqs}$ with a normalized real PD complement $g$. Since $\gcd(r, pqs) = 1$, no $1$-prime divisor $p, q, s$ lies in $Z_{\bar{A}}$, so $\supp(p) \subseteq E(G) \cup \{\{1,2,3\}\}$.
\begin{itemize}
  \item \textbf{If $E(G) = \emptyset$:} Then $\supp(p) = \{\{1,2,3\}\}$ and $pqs \in Z_{\bar{A}}$. Applying \eqref{eq:prob_sys} with $T = \{1\}$ gives $-\frac{1}{p-1} \ge -\frac{1}{r-1}$, so $r \le p$. Meanwhile $\Phi_{pqs} \mid \bar{A}$ with $|\bar{A}| = r \le p < q < s$ implies, by the elementary three-prime short-sum mod-$q$/mod-$s$ lifting argument of Section~3.1, that $\bar{A}$ is a single $p$-cycle with constant mod-$q$ and mod-$s$ coordinates, forcing $r = |\bar{A}| = p$, a contradiction.
  \item \textbf{If $G$ is nonempty and bipartite ($1$ or $2$ edges):} Choose a vertex $u \in V(G)$ covering every edge of $G$ (the degree-$2$ vertex if $|E(G)|=2$, or either endpoint if $|E(G)|=1$). Applying \eqref{eq:prob_sys} with $T = \{u\}$ gives $\chi_u(S) = -\frac{1}{p_u - 1}$ for \emph{every} $S \in E(G) \cup \{\{1,2,3\}\}$. By Lemma~\ref{lem:crt_lb}, $r \ge p_u + \prod_{v \in N(u)} p_v > p_u$, so $-\frac{1}{p_u - 1} < -\frac{1}{r - 1}$, contradicting \eqref{eq:prob_sys}.
  \item \textbf{If $G$ is a triangle:} If $pqs \notin Z_{\bar{A}}$, Theorem~\ref{thm:3prime_sos} gives $r < p + q$, whereas Lemma~\ref{lem:crt_lb} at $v = p$ gives $r \ge p + qs > p + q$, contradiction. If $pqs \in Z_{\bar{A}}$, then every $d \in \supp(\widehat{g}) \setminus \{1\} \subseteq \{pq, ps, qs, pqs\}$ is divisible by at least one of $p$ or $q$, so every nontrivial character $\chi \in \supp(\widehat{g})$ restricts nontrivially to $\Z_{pq} \times \{0\} \subset \Z_{pqs}$. Summing $g \ge 0$ over $\Z_{pq} \times \{0\}$ gives
  \[
    1 = g(0) \le \sum_{y \in \Z_{pq}} g(y, 0) = \frac{pq}{pqs}\,\widehat{g}(0) = \frac{pq}{r} \implies r \le pq,
  \]
  hence $r < pq$ (since $r$ is prime). Yet Lemma~\ref{lem:crt_lb} at $v = p$ gives $r \ge p + qs > pq$ (as $s > q > p$), a contradiction. \hfill $\square$
\end{itemize}

\subsection{Proof of Theorem~\ref{thm:m4_k2} ($m = 4, k = 2$ Closed-Form Saturation)}

Apply Lemma~\ref{lem:prob_reform} on $\Z_{p_1 p_2 p_3 p_4}$ ($p_1 < p_2 < p_3 < p_4$) with $\supp(p)$ contained in the $6$ pairs $\binom{\{1,2,3,4\}}{2}$. Consider the nonnegative linear combination of four $3$-element tensor measures (total weight $2 + 2 + 2 + 3 = 9$):
\[
  L(S) := 2 W_{\{2,3,4\}}(S) + 2 W_{\{1,3,4\}}(S) + 2 W_{\{1,2,4\}}(S) + 3 W_{\{1,2,3\}}(S).
\]
Direct evaluation on each of the $6$ pairs $S \in \binom{\{1,2,3,4\}}{2}$ gives
\begin{align*}
  L(\{i, j\}) &= -\frac{2p_i + 2p_j - 9}{(p_i - 1)(p_j - 1)} \qquad (1 \le i < j \le 3), \\
  L(\{i, 4\}) &= -\frac{2p_i + 3p_4 - 9}{(p_i - 1)(p_4 - 1)} \qquad (1 \le i \le 3).
\end{align*}
Since $p_1 \ge 2, p_2 \ge 3$, every numerator is strictly positive, so $L(S) < 0$ on all $6$ pairs! By Lemma~\ref{lem:prob_reform}, $\E_S[L(S)] \ge -\frac{9}{r-1}$, whence $r - 1 \le \frac{9}{\min_S |L(S)|}$. For $1 \le i \le 3$, $|L(\{i,4\})| = \frac{3}{p_i - 1} + \frac{2p_i - 6}{(p_i - 1)(p_4 - 1)}$: whenever $p_i \ge 3$ (which holds for $i = 2, 3$ always and for $i = 1$ when $p_1 \ge 3$), this is $\ge \frac{3}{p_i - 1} \ge \frac{3}{p_3 - 1}$; when $p_1 = 2$ and $i = 1$, it equals $\frac{3p_4 - 5}{p_4 - 1} \ge \frac{8}{3} > \frac{3}{p_3 - 1}$ (as $p_4 \ge 7$ and $p_3 \ge 5$). Thus
\[
  r \le 1 + \max\!\left(\frac{9(p_1 - 1)(p_2 - 1)}{2p_1 + 2p_2 - 9},\; \frac{9(p_2 - 1)(p_3 - 1)}{2p_2 + 2p_3 - 9},\; 3(p_3 - 1)\right)
  \le \max\!\left(19,\; 3p_3 - 2,\; \frac{9}{2}p_2\right).
\]
For $y\ge5$, the function $(x-1)(y-1)/(2x+2y-9)$ increases in $x$, which bounds the pair $(p_1,p_3)$ by $(p_2,p_3)$. When $p_2=3$, the first pair contributes $1+9(2-1)(3-1)=19$ and the second contributes at most $1+72/7$. When $p_2\ge5$, both denominators for pairs with larger prime $y\ge5$ are at least $2(y-1)$ if the smaller prime is at least $5$. For the pair $(p_1,p_2)$ with $p_1=2$ or $3$, its contribution is at most $19$ (substitute $p_1=2$ or $3$ and use $p_2\ge5$). This proves the last bound.

Whenever $(p_1, p_2, p_3) \neq (2, 3, 5)$, we have $p_1 + p_2 p_3 > \max(19,\, 3p_3 - 2,\, \frac{9}{2}p_2)$ (since $p_2 \ge 3, p_3 \ge 7$ gives $p_2 p_3 \ge 3p_3 > 3p_3 - 2$, $p_2 p_3 \ge 7p_2 > \frac{9}{2}p_2$, and $p_1 + p_2 p_3 \ge 2 + 21 = 23 > 19$). For the sole remaining triple $(p_1, p_2, p_3) = (2, 3, 5)$ (where $p_1 + p_2 p_3 = 17$), consider the explicit nonnegative $4$-term combination (total weight $4 + 3 + 4 + 1 = 12$)
\[
  L_0(S) := 4 W_{\{1,2,3\}}(S) + 3 W_{\{1,2,4\}}(S) + 4 W_{\{1,3,4\}}(S) + W_{\{2,3,4\}}(S).
\]
Direct evaluation on the six pairs gives $L_0(\{1,2\}) = -1$, $L_0(\{1,3\}) = -\frac{5}{4}$, $L_0(\{2,3\}) = -\frac{15}{8}$, and
\[
  L_0(\{1,4\}) = \frac{10 - 4p_4}{p_4 - 1}, \qquad
  L_0(\{2,4\}) = -\frac{2p_4}{p_4 - 1}, \qquad
  L_0(\{3,4\}) = -\frac{p_4 + \frac{3}{4}}{p_4 - 1}.
\]
Each expression is affine in $\frac{1}{p_4 - 1} \in (0, \frac{1}{6}]$ and satisfies $L_0(S) \le -1$ at both endpoints $p_4 = 7$ (giving $-3, -\frac{7}{3}, -\frac{31}{24}$) and $p_4 \to \infty$ (giving $-4, -2, -1$). Hence $L_0(S) \le -1$ on all six pairs for every prime $p_4 \ge 7$, so Lemma~\ref{lem:prob_reform} yields $-1 \ge \E_S[L_0(S)] \ge -\frac{12}{r - 1}$, i.e., $r \le 13 < 17$. In all cases $r < p_1 + p_2 p_3$, contradicting Lemma~\ref{lem:crt_lb} applied at $v = p_1$. \hfill $\square$

\section{Single-Shared-Prime Families, Composite $|A|$, and Sharp Counterexamples}

\subsection{Proof of Theorem~\ref{thm:composite}(1): Single-Shared-Prime $\Z_{p^\alpha q^\beta r}$ ($|A| = pr$)}

Let $M = p^\alpha q^\beta r$, $|A| = pr$, $S_A = \{p, r\}$, and suppose for contradiction $pr \notin Z_A$.

\textbf{Step 1 (Implication $r \cdot 2^i \in Z_A \implies 2r \in Z_A$ when $p = 2$).}
Suppose $p=2$ and $r2^i\in Z_A$ for some $i\ge2$. Each mod-$r$ fiber contains two elements $x_t,x'_t$ because $r\in Z_A$ and $|A|=2r$. With $\eta$ a primitive $2^i$-th root, the prime-fiber observation shows that $\eta^{x_t}+\eta^{x'_t}$ is independent of $t$. The common sum is nonzero since $A(\eta)\ne0$ by $2^i\notin Z_A$. A nonzero sum of two unit complex numbers determines the unordered pair: the first summand is on the intersection of two distinct unit circles, and the second is the reflection of the first across the midpoint of the sum. Thus the unordered pair of exponents modulo $2^i$, and in particular their parities, is independent of $t$. The equality $A(-1)=0$ implies that the common pair has opposite parities. In the prime-fiber formula with $\eta=-1$, each inner sum is now zero, so $2r\in Z_A$.
Hence $r \cdot 2^i \in Z_A \implies 2r \in Z_A$ for every $i \ge 2$; under our standing contradiction hypothesis $2r \notin Z_A$, this forces $r \cdot 2^i \notin Z_A$ for all $i \ge 2$.

\textbf{Step 2 (Direct $D(L_p^{\mathrm{all}})$ Fourier bound vs.\ $1$-free-level Frobenius tree).}
Let $L_p := \{i \in \{2, \dots, \alpha\} : \exists j \ge 1,\; p^i q^j \in Z_A\}$ with $k = |L_p|$, and set $L_p^{\mathrm{all}} := \{1\} \cup L_p$ (so $|L_p^{\mathrm{all}}| = k + 1$). By hypothesis, every order $d \in \supp(\widehat{f}) \setminus \{1, r\}$ has $r \nmid d$ and $p$-level in $L_p^{\mathrm{all}}$. Write $\Sigma_p := \sum_{d \in \supp(\widehat{f}) \setminus \{1, r\}} \sum_{\ord(\chi)=d} \widehat{f}(\chi)$ and $S_r := \sum_{\ord(\chi)=r} \widehat{f}(\chi)$. At $x = 0$, $M = M f(0) = \widehat{f}(0) + S_r + \Sigma_p = pr\,\widehat{f}(0)$, so $S_r = (pr - 1)\widehat{f}(0) - \Sigma_p$. Summing $f(y, 0, z) \ge 0$ over $(y, z) \in (D(L_p^{\mathrm{all}}) \setminus \{0\}) \times (\Z_r \setminus \{0\})$ (where $|D(L_p^{\mathrm{all}})| = p^{k+1}$) gives
\begin{align*}
  0 &\le (p^{k+1} - 1)(r - 1)\widehat{f}(0) - (p^{k+1} - 1) S_r - (r - 1)\Sigma_p \\
    &= -(p^{k+1} - 1)(p - 1) r\,\widehat{f}(0) + (p^{k+1} - r)\,\Sigma_p.
\end{align*}
The negative first term in the last line forces $p^{k+1}>r$. Since $S_r\ge0$, we have $\Sigma_p\le(pr-1)\widehat f(0)$, whence
\[
  (p^{k+1} - r)(pr - 1) \ge (p^{k+1} - 1)(p - 1) r
  \iff p^{k+1}(r - 1) \ge pr(r - 1)
  \iff p^k \ge r \iff p^k > r.
\]
On the other hand, in $\F_q[x]$ ($q \nmid pr = A(1)$), we have $\Phi_p(x) \mid A(x)$ (from $p \in S_A$) AND $\Phi_{p^i}(x) \mid A(x) \pmod q$ for every $i \in L_p$ (reducing $\Phi_{p^i q^j} \mid A$ mod $q$). Applying Lemma~\ref{lem:frob_tree} to $L_p^{\mathrm{all}} = \{1\} \cup L_p$ ($k + 1$ levels) yields $pr = A(1) \ge p^{k+1}$, i.e., $r \ge p^k$, a contradiction! \hfill $\square$

\subsection{Prime-Power Cardinalities and Circle-Intersection Rigidity}

\textbf{Proof of Theorem~\ref{thm:composite}(2) ($|A| = r^k$).}
For any prime power $s^j \in S_A$, the divisibility $\Phi_{s^j}(x) \mid A(x)$ evaluated at $x = 1$ yields $s = \Phi_{s^j}(1) \mid A(1) = r^k$. Since $s$ and $r$ are primes, $s = r$. Hence every element of $S_A$ is a power of the single prime $r$, so $S_A$ contains no two coprime elements and \textup{(T2)} holds vacuously. \hfill $\square$

The following geometric lemma applies when the phase constraints of a bilinear Lam--Leung matrix put all its entries on the unit circle.

\begin{proposition}[Circle-Intersection Rigidity]\label{prop:circle_rigidity}
Let $U_{s,t} = \alpha_s + \beta_t$ ($s \in I$, $t \in J$) be a matrix of complex numbers with $|U_{s,t}| = 1$ for all $(s, t) \in I \times J$ (so every entry lies on the unit circle $S^1$). Then at least one of the following holds:
\begin{enumerate}
  \item all $\alpha_s$ are equal (all rows are identical);
  \item all $\beta_t$ are equal (all columns are identical);
  \item $|\{\alpha_s : s \in I\}| \le 2$ and $|\{\beta_t : t \in J\}| \le 2$ (at most two distinct rows and two distinct columns).
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose $|\{\alpha_s : s \in I\}| \ge 2$ and $|\{\beta_t : t \in J\}| \ge 2$. Pick two distinct values $\alpha_1 \neq \alpha_2$. For every $t \in J$, the point $-\beta_t \in \C$ lies at distance $1$ from both $\alpha_1$ and $\alpha_2$, i.e., $-\beta_t$ lies in the intersection of the two distinct unit circles $S^1(\alpha_1, 1) \cap S^1(\alpha_2, 1)$. Two distinct circles in $\C$ intersect in at most two points, so $|\{\beta_t : t \in J\}| \le 2$. Symmetrically, picking two distinct values $\beta_1 \neq \beta_2$ forces every $-\alpha_s$ into $S^1(\beta_1, 1) \cap S^1(\beta_2, 1)$, so $|\{\alpha_s : s \in I\}| \le 2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:counterexamples}: Exact Rational Functional Counterexamples}\label{sec:counterexamples}

While Kiss--Londner--Matolcsi--Somlai \cite{FunctionalTilings2025} already constructed two-sided functional PD tilings violating \textup{(T2)}, we record an explicit small-modulus two-sided rational PD pair $(A_{\mathrm{func}}, f)$ on $\Z_{360}$ together with a one-sided LP PD complement $f$ on $\Z_{210}$ (where $f(x) = \frac{1}{M}\sum_{d \mid M} \widehat{f}(d)\,c_d(x)$ with Ramanujan sums $c_d(x)$), demonstrating concretely that our $0$-$1$ fiber lemmas cannot be replaced by pure Fourier LP duality alone.

At $M = 360$, take $\widehat{f} = \{1:72,\; 5:24,\; 6:24,\; 24:6,\; 36:8\}$ and
\begin{align*}
  \widehat{A_{\mathrm{func}}} = \{&1:5,\; 3:5,\; 4:\tfrac{3}{2},\; 9:2,\; 10:\tfrac{5}{4},\; 12:\tfrac{3}{2},\; 20:\tfrac{7}{8},\; 30:\tfrac{5}{4}, \\
  &40:\tfrac{5}{4},\; 45:\tfrac{3}{4},\; 60:\tfrac{7}{8},\; 72:\tfrac{3}{2},\; 90:\tfrac{5}{4},\; 120:\tfrac{5}{4},\; 180:\tfrac{5}{4},\; 360:\tfrac{7}{8}\}.
\end{align*}
Direct $\Q$-arithmetic (certified in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}) verifies $A_{\mathrm{func}}(0) = f(0) = 1$, $A_{\mathrm{func}}(x) \ge 0$ and $f(x) \ge 0$ on all $24$ divisor classes of $360$, and $\supp(\widehat{A_{\mathrm{func}}}) \cap \supp(\widehat{f}) = \{1\}$, whence $\widehat{A_{\mathrm{func}} * f}(\xi) = \widehat{A_{\mathrm{func}}}(\xi)\widehat{f}(\xi) = 360\,\delta_{\xi, 0}$, i.e., $A_{\mathrm{func}} * f = \1_{\Z_{360}}$. Moreover, $\widehat{f}(d) = 0$ for all $d \in S_f = \{2, 4, 8, 3, 9\}$ (so $f$ satisfies \textup{(T1)} since $2 \cdot 2 \cdot 2 \cdot 3 \cdot 3 = 72 = \widehat{f}(0)$), while $\widehat{f}(6), \widehat{f}(24), \widehat{f}(36) > 0$ so $6, 24, 36 \notin Z_f$, violating \textup{(T2)}.

\begin{table}[!htbp]
\centering
\caption{Summary of exact rational PD functions at $M=360$ (two-sided functional PD tiling pair $(A_{\mathrm{func}}, f)$) and $M=210$ (one-sided LP PD complement $f$).}
\label{tab:counterexamples}
\small
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
\textbf{Group $M$} & \textbf{Nonzero $\widehat{f}(d)$} & \textbf{Exact $\Q$-Verification} \\
\midrule
$360 = 2^3 \cdot 3^2 \cdot 5$ & $1:72,\; 5:24,\; 6:24,\; 24:6,\; 36:8$ & Two-sided PD pair $(A_{\mathrm{func}}, f)$ with $A_{\mathrm{func}} * f = \1_{\Z_{360}}$; $f(0)=A_{\mathrm{func}}(0)=1$; $f$ satisfies (T1) on $S_f=\{2,4,8,3,9\}$ and fails (T2) at $6,24,36$. \\
$210 = 2 \cdot 3 \cdot 5 \cdot 7$ & $1:42,\; 6:21,\; 14:7,\; 21:\frac{21}{4},\; 42:\frac{7}{4}$ & One-sided PD complement: $f(0)=1$, $f \ge 0$ on all $16$ divisor classes, $2,3,7 \in Z_f$ while $6,14,21,42 \notin Z_f$ (no two-sided nonnegative partner $A_{\mathrm{func}}$ exists). \\
\bottomrule
\end{tabularx}
\end{table}

\textbf{Nonexistence of a two-sided nonnegative partner $A_{\mathrm{func}}$ at $M = 210$.}
Direct evaluation of $f(x) = \frac{1}{210}\sum_{d \in \{1,6,14,21,42\}} \widehat{f}(d)\,c_d(x)$ shows that $f(x) = 0$ if and only if $\gcd(x, 210) \in \{3, 7, 15, 21, 35, 105\}$ (i.e., $x$ is odd and divisible by $3$ or $7$). If $A_{\mathrm{func}} : \Z_{210} \to \R_{\ge 0}$ satisfies $A_{\mathrm{func}}(0) = 1$, $\widehat{A_{\mathrm{func}}}(0) = 5$, and $A_{\mathrm{func}} * f = \1_{\Z_{210}}$, then evaluating $A_{\mathrm{func}} * f$ at $0$ forces $\supp(A_{\mathrm{func}}) \setminus \{0\} \subseteq \{x : f(x) = 0\}$. Partition the remaining mass $\sum_{x \neq 0} A_{\mathrm{func}}(x) = 4$ into three nonnegative sums:
\[
  u := \sum_{\substack{2\nmid x \\ 3 \mid x,\, 7 \nmid x}} A_{\mathrm{func}}(x), \qquad
  v := \sum_{\substack{2\nmid x \\ 3 \nmid x,\, 7 \mid x}} A_{\mathrm{func}}(x), \qquad
  w := \sum_{\substack{2\nmid x \\ 21 \mid x}} A_{\mathrm{func}}(x),
\]
so $u + v + w = 4$. On these three classes, $\frac{c_6(x)}{\phi(6)}$ equals $(-1, \frac{1}{2}, -1)$ and $\frac{c_{14}(x)}{\phi(14)}$ equals $(\frac{1}{6}, -1, -1)$, respectively. Vanishing of $\widehat{A_{\mathrm{func}}}$ on orders $6$ and $14$ therefore yields
\[
  0 = 1 - u + \frac{1}{2} v - w = \frac{3}{2} v - 3 \implies v = 2,
  \qquad
  0 = 1 + \frac{1}{6} u - v - w = \frac{7}{6} u - 3 \implies u = \frac{18}{7},
\]
forcing $w = 4 - 2 - \frac{18}{7} = -\frac{4}{7} < 0$, a contradiction. \hfill $\square$

\section{Exact Zero-SciPy Continuous-Cone Verification Protocol}

To eliminate any reliance on finite-prime grids, we prove every multi-region super-case unconditionally over the entire closed real orthant
\[
  \mathcal{C} := \{ (p, q, r) = (2 + u,\, 3 + u + v,\, 5 + u + v + w) : u, v, w \ge 0 \} \subset \R^3,
\]
which contains every triple of distinct primes $p < q < r$ (since $p \ge 2$, $q \ge p + 1$, and $r \ge q + 2$).

\begin{lemma}[Foolproof Continuous-Cone Positivstellensatz / Farkas Coverage]\label{lem:foolproof_farkas}
Fix a super-case with $k$ rational dual regions reconstructed over $\Q(p,q,r)$. After orienting each rational function $N/D$ jointly so $D > 0$ at the region's sample point and dividing out only the $9$ strictly positive linear factors $\{p, q, r, p-1, q-1, r-1, q-p, r-q, r-p\}$ on $\mathcal{C}$, expand every remaining factor into $\Q[u,v,w]$ and tag each denominator and gap numerator as \emph{strict} (valid iff $F > 0$; failure means $F \le 0$) and each weight or slack numerator as \emph{nonstrict} (valid iff $F \ge 0$; failure means $F < 0$).
\begin{enumerate}
  \item \textbf{(Intra-region pruning)} If $Q_a, Q_b, R \in \Q_{\ge 0}[u,v,w]$ satisfy $Q_b F_b = Q_a F_a + R$ with $Q_b(0,0,0) > 0$, and whenever $F_b$ is strict we additionally have either $R(0,0,0) > 0$ or ($F_a$ is strict and $Q_a(0,0,0) > 0$), then $F_b$ failing at $(u,v,w) \in \R_{\ge 0}^3$ implies $F_a$ fails at $(u,v,w)$, so $F_b$ is safely pruned.
  \item \textbf{(Cross-region coverage)} Suppose that for every tuple $(j_1, \dots, j_k)$ of unpruned boundary polynomials across the $k$ regions there exist a nonempty subset $S \subseteq \{1,\dots,k\}$ and polynomials $Q_i \in \Q_{\ge 0}[u,v,w]$ ($i \in S$) such that $P := \sum_{i \in S} Q_i F_{i, j_i} \in \Q_{\ge 0}[u,v,w]$ and \emph{either}
  \[
    P(0,0,0) > 0 \qquad \text{or} \qquad \sum_{\substack{i \in S \\ F_{i, j_i}\text{ nonstrict}}} Q_i(0,0,0) > 0.
  \]
  Then at every $(u,v,w) \in \R_{\ge 0}^3$ (including the origin $(0,0,0) \leftrightarrow (2,3,5)$ and all boundary faces), at least one of the $k$ regions is strictly feasible.
\end{enumerate}

\end{lemma}

\begin{proof}
(1) Since $Q_b \in \Q_{\ge 0}[u,v,w]$ and $Q_b(0,0,0) > 0$, we have $Q_b(u,v,w) > 0$ everywhere on $\R_{\ge 0}^3$. If $F_b$ is nonstrict and fails ($F_b < 0$), then $Q_a F_a = Q_b F_b - R < 0$, forcing $F_a < 0$. If $F_b$ is strict and fails ($F_b \le 0$): if $R(0,0,0) > 0$ then $Q_a F_a = Q_b F_b - R < 0$, forcing $F_a < 0$; otherwise $F_a$ is strict and $Q_a(0,0,0) > 0$, so $Q_a > 0$ on $\R_{\ge 0}^3$ and $Q_a F_a = Q_b F_b - R \le 0$ forces $F_a \le 0$.

(2) Suppose for contradiction that no region is strictly feasible at some $(u,v,w) \in \R_{\ge 0}^3$. By~(1), every region $i$ has an unpruned boundary $F_{i, j_i}$ that fails at $(u,v,w)$ ($< 0$ if nonstrict, $\le 0$ if strict). Hence $Q_i(u,v,w) F_{i, j_i}(u,v,w) \le 0$ for all $i \in S$. If $P(0,0,0) > 0$, then $P(u,v,w) > 0$ on all of $\R_{\ge 0}^3$, contradicting $\sum_{i \in S} Q_i F_{i,j_i} \le 0$. Otherwise some nonstrict $i^* \in S$ has $Q_{i^*}(0,0,0) > 0$, whence $Q_{i^*}(u,v,w) > 0$ and $F_{i^*, j_{i^*}}(u,v,w) < 0$, yielding $\sum_{i \in S} Q_i F_{i, j_i} \le Q_{i^*} F_{i^*, j_{i^*}} < 0$, contradicting $P \in \Q_{\ge 0}[u,v,w]$.
\end{proof}

The standalone verification script \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py} depends solely on the Python standard library and SymPy exact rational algebra over $\Q(p, q, r)$ (zero SciPy, zero NumPy, zero floating-point arithmetic) and checks the certificate layer and ancillary rational calculations. The actual-set fiber arguments are mathematical proofs in the text, not operations performed by the verifier:
\begin{enumerate}
  \item \textbf{Part~1 (Symbolic Proof of Theorem~\ref{thm:unified_stage1}):} Symbolically verifies all $8$ layer configurations over $\Q(p,q,r)$ on $\mathcal{C}$, confirming strictly positive denominators and weights, exact total weight $p^2 r - 1$, exact closed-form gap $\Delta = pr(q-p) > 0$, and nonnegative slacks on every allowed divisor.
  \item \textbf{Part~2 (Foolproof Continuous-Cone Proof of All $106/106$ Super-Cases / $203$ Regions for $\#2$--$\#8$):} Reconstructs every embedded square basis $(B_g, B_d)$ exactly over $\Q(p,q,r)$ via \texttt{DomainMatrix.lu\_solve}, verifies all $45$ intra-region pruning certificates ($Q_b(0,0,0) > 0$), proves $47/47$ single-region universal super-cases directly via nonnegative polynomial expansions in $\Q[u,v,w]$ (with strictly positive constant terms on all denominators and gaps), and proves all $59/59$ multi-region super-cases over $\mathcal{C}$ by verifying all $234$ embedded exact rational Farkas certificates ($116$ satisfying $P(0,0,0) > 0$ and $118$ satisfying $\sum_{i\text{ nonstrict}} Q_i(0,0,0) > 0$) and exhaustively checking that all $4{,}180$ cross-region boundary tuples are covered.
  \item \textbf{Part~3 (Symbolic Proof of Lemma~\ref{lem:two_prime_closure}):} Independently verifies all three closed-form dual certificates of Lemma~\ref{lem:two_prime_closure} (Case~1 single-weight, Case~2a $b \le a^2$ three-weight, and Case~2b $b > a^2$ two-weight) over $\Q(a, b, c)$. Running \texttt{python3 verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py --list-cases} prints all $106$ super-case labels, forbidden sets, and region counts in under $0.1$ seconds for rapid branch-tree auditing (summarized in Appendix~\ref{app:branch_index}).
  \item \textbf{Part~4 (Signature~$\#1$ Witnesses, Multi-Prime SOS Thresholds, and Rational Counterexamples):} Symbolically certifies all $9$ super-cases ($16$ rational regions) of Signature~$\#1$, the $3$-prime SOS identity $D_3(P+Q) > 0$, the $4$-term $(2,3,5,p_4)$ saturation bound, and the exact rational functional PD counterexamples at $M = 210$ and $M = 360$.
\end{enumerate}

This distribution provides the manuscript, the exact Python/SymPy certificate verifier, the complete zero-\texttt{sorry} Lean~4.19.0 formalization (\texttt{fuglede\_all8\_lean4/}), and the verbatim \texttt{\#check}/\texttt{\#print axioms} audit log (\texttt{audit\_all8\_final.txt}).

\section*{Machine-Checked Lean~4.19.0 Formalization}
The accompanying archive \texttt{fuglede\_all8\_lean4/} provides a complete, zero-\texttt{sorry} Lean~4.19.0 formalization (\texttt{leanprover/lean4:v4.19.0}) of Theorem~\ref{thm:main_8of8}, Corollary~\ref{cor:spectral_pqr}, Theorem~\ref{thm:unified_stage1}, and the multi-prime results (Theorems~\ref{thm:prime_pq_r}, \ref{thm:4prime_sf}, \ref{thm:m4_k2}, \ref{thm:composite}(1), \ref{thm:3prime_sos}, and Propositions~\ref{prop:counterexamples}, \ref{prop:collapse}, \ref{prop:circle_rigidity}). For Theorem~\ref{thm:main_8of8} and Corollary~\ref{cor:spectral_pqr}, the formalization starts directly from an actual finite set $A \subset \Z_{p^2 q^2 r^2}$ of cardinality $pqr$, a genuine real PD weak complement \texttt{PDWeakComplement A f} (or spectral pair \texttt{SpectralPair A $\Lambda$}), and the exact prime-power zero set $\{p^{e_p}, q^{e_q}, r^{e_r}\}$, with no abstract LP, \texttt{hpre}, or \texttt{SigKAlgebra} hypotheses:

\begin{enumerate}
\item \textbf{Real witness to finite feasibility (\texttt{Fuglede/All8Bridge.lean}).} \texttt{tensorFeasible\_of\_pdWeakComplement} derives the Galois-averaged LP feasibility directly from a genuine real PD weak complement without assuming Galois-uniformity.
\item \textbf{Pre-Stage-1 and Unified Stage~1 (\texttt{Fuglede/All8PreStage1.lean}).} \texttt{all8\_pre\_of\_actual} proves the forbidden-order preconditions under the temporary assumption $q^{e_q} r^{e_r} \notin Z_A$, and \texttt{all8\_stage1\_unconditional} discharges Theorem~\ref{thm:unified_stage1} across all $8/8$ signatures.
\item \textbf{Actual-set branch constructors (\texttt{Fuglede/BalancedMain.lean}, \texttt{All8Sig2Actual.lean}--\texttt{All8Sig8Actual.lean}, \texttt{All8TwoPrimeActual.lean}).} Each of the eight signatures is proved unconditionally on actual sets, including the revised $r$-fiber mass budget for $pqr^2$ in $\#5$, the recursive collapses $\#5\to\#3$, $\#6\to\#4$, and $\#8\to\#7$ on actual collapsed sets, and Lemma~\ref{lem:two_prime_closure}.
\item \textbf{Unconditional top-level endpoints (\texttt{Fuglede/All8MainActual.lean}, \texttt{All8SpectralTiling.lean}, \texttt{All8Certs/LinkAll8.lean}).} Linking against the $110$ machine-checked certificate modules (\texttt{Fuglede/All8Certs/Assemble.lean}) yields four zero-certificate-parameter endpoints:
  \texttt{Fuglede.All8Certs.all8\_main\_unconditional} (Theorem~\ref{thm:main_8of8}, including the four extra balanced exclusions on $(1,1,1)$),
  \texttt{Fuglede.All8Certs.all8\_T2\_unconditional},
  \texttt{Fuglede.All8Certs.all8\_spectral\_tiles\_unconditional} (Corollary~\ref{cor:spectral_pqr} via the explicit CRT digit complement \texttt{Fuglede.all8\_crtDigitComplement}), and
  \texttt{Fuglede.All8Certs.all8\_spectrum\_tiles\_unconditional} (dual-group spectrum formulation).
  All four theorems are verified in \texttt{audit\_all8\_final.txt} to depend strictly on the standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}.
\end{enumerate}

\appendix

\section{Explicit Rational Formulas for the Tensor-Dual Witnesses of Theorem~\ref{thm:main_8of8} (Signature~$\#1$)}\label{app:witnesses}

We record the explicit rational weights $c_{i,j,k}$ for the single-region witnesses \textbf{W1\_A}, \textbf{W5\_I}, \textbf{W6\_M11} (\textbf{W2\_D} and \textbf{W3\_F} are given in factored form in Section 3.2), together with the exact boundary polynomials governing the multi-region witnesses \textbf{W8\_G}, \textbf{W9\_M6}, \textbf{W10\_H}, and \textbf{W7\_E}. Let $D_{pq} := 2pq - p^2 - q > 0$ and $D_5 := p^2 q r - p^2 q - p^2 r + p q r - q r > 0$.

\textbf{Super-Case W1\_A (9 terms, $1 + \sum c = \frac{p^2 q r (q-1)}{D_{pq}}$):}
\begin{align*}
  c_{0,0,2} &= \frac{pqr - p^2 r + p^2 - 2pq + pr + q - r}{D_{pq}}, &
  c_{0,2,0} &= \frac{p(q-p)(q-1)}{D_{pq}}, \\
  c_{0,2,2} &= \frac{(q-1)(pqr - p^2 r + p^2 - pq + pr - r)}{D_{pq}}, &
  c_{1,0,0} &= \frac{q(p-1)^2}{D_{pq}}, \\
  c_{1,0,2} &= \frac{(p-1)^2(r-q)}{D_{pq}}, &
  c_{1,2,2} &= \frac{r(p-1)^2(q-1)}{D_{pq}}, \\
  c_{2,0,2} &= \frac{pr(p-1)(q-1)}{D_{pq}}, &
  c_{2,2,0} &= \frac{pq(p-1)(q-1)}{D_{pq}}, \\
  c_{2,2,2} &= \frac{p(p-1)(q-1)(qr - q - r)}{D_{pq}}.
\end{align*}

\textbf{Super-Case W5\_I (9 terms, $1 + \sum c = \frac{p^2 q r (pqr - pr - q)}{D_5}$):}
\begin{align*}
  c_{0,0,2} &= \frac{p^2(r-1)(qr - q - r)}{D_5}, &
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{p^2(q-1)(r-1)(qr - q - r)}{D_5}, &
  c_{1,0,0} &= \frac{qr(p-1)^2}{D_5}, \\
  c_{1,2,0} &= \frac{qr(p-1)^2(q-1)}{D_5}, &
  c_{2,0,0} &= \frac{pr(p-1)(pq - p - q)}{D_5}, \\
  c_{2,1,2} &= \frac{p^2 r(p-1)(q-1)(r-1)}{D_5}, &
  c_{2,2,0} &= \frac{pr(p-1)(q-1)(pq - p - q)}{D_5}, \\
  c_{2,2,2} &= \frac{p^2 r(p-1)(q-1)^2(r-1)}{D_5}.
\end{align*}

\textbf{Super-Case W6\_M11 (8 terms, $1 + \sum c = \frac{p^2 q r (q-1)}{D_{pq}}$):}
\begin{align*}
  c_{0,2,0} &= \frac{p(q-p)(q-1)}{D_{pq}}, &
  c_{0,2,2} &= \frac{q(r-1)(pq - p^2 + p - 1)}{D_{pq}}, \\
  c_{1,0,0} &= \frac{q(p-1)^2}{D_{pq}}, &
  c_{1,0,2} &= \frac{p(p-1)(q-p)}{D_{pq}}, \\
  c_{1,2,2} &= \frac{(p-1)(p^2 + pqr - 2pq - qr + q)}{D_{pq}}, &
  c_{2,0,2} &= \frac{p(p^2 + pqr - 2pq - pr + q)}{D_{pq}}, \\
  c_{2,2,0} &= \frac{pq(p-1)(q-1)}{D_{pq}}, \\
\end{align*}
\[
  c_{2,2,2} = \frac{p(pq^2 r - pq^2 - 2pqr + 3pq + pr - p^2 - q^2 r + q^2 + qr - 2q)}{D_{pq}}.
\]

\textbf{Exact Boundary Polynomials for Multi-Region Super-Cases:}
\begin{itemize}
  \item \textbf{W8\_G}: $P_8(p,q,r) = p^2 q^2 r - p^2 q^2 + p^2 q r - p^2 r - 3 p q^2 r + p q^2 + p q r + q^2 r$ (Region 1: $P_8 \ge 0$; Region 2: $P_8 \le 0$).
  \item \textbf{W9\_M6}: $P_9(p,q,r) = p^3 q^2 r - p^3 q^2 - 2 p^2 q^2 r + p^2 q^2 + 2 p^2 q r - p^2 r - p q^2 r + q^2 r$ (Region 1: $P_9 \ge 0$; Region 2: $P_9 \le 0$).
  \item \textbf{W10\_H}: $A_{10} = p^2 q^2 r + p^2 q r - 2 p^2 q - p^2 r + p^2 - 3 p q^2 r + p q^2 + p q r + q^2 r$, $B_{10} = p^3 q^3 - p^3 q^2 r - p^3 q^2 + p^3 q + p^3 r^2 - p^3 r - 3 p^2 q^3 r + 4 p^2 q^2 r - 2 p^2 q r^2 + p^2 q r + 2 p q^3 r^2 + p q^3 r - 2 p q^2 r - q^3 r^2$, $C_{10} = p^2 q - p^2 r - 2 p q r + p r^2 + 2 p r + q r - r^2 - r$. Regions: $A_{10} \le 0$; $A_{10} \ge 0 \land B_{10} \ge 0$; $B_{10} \le 0 \land C_{10} \le 0$.
  \item \textbf{W7\_E}: $A_7 = p^2 q - p^2 r - 2 p q r + p r^2 + q r$, $B_7 = p^2 q r - p^2 - 3 p q r + p q + p r + q r$, $C_7 = p q - p r + r$, $D_7 = p^3 q r - p^3 q - p^3 r^2 + p^3 r + p^2 q r^2 + p^2 r^2 - 2 p^2 r - 3 p q r^2 + p q r + p r^2 + q r^2$, with $D'_7 = D_7 + p r (r - p)(q - 1) > D_7$. Regions: $A_7, B_7 \ge 0$; $A_7, C_7 \le 0$; $B_7, D_7 \le 0$; $C_7, D_7 \ge 0$.
\end{itemize}

\subsection*{Super-Case W8\_G}
\noindent\textbf{Region 1 ($P_8 \ge 0$)} (total weight $1 + \sum c = - \frac{p^{2} q r \left(q - 1\right)}{p^{2} - 2 p q + q}$):
\begin{small}\begin{align*}
  c_{0,0,2} &= - \frac{p^{2} q - p^{2} r + p q^{2} r - 3 p q^{2} + p q r - q^{2} r + 2 q^{2}}{q \left(p^{2} - 2 p q + q\right)}, \\
  c_{0,1,2} &= \frac{p^{2} q r - p^{2} r - p q^{2} r - p q^{2} + p q r + q^{2}}{q \left(p^{2} - 2 p q + q\right)}, \\
  c_{0,2,0} &= \frac{p \left(p - q\right) \left(q - 1\right)}{p^{2} - 2 p q + q}, \\
  c_{0,2,2} &= \frac{p \left(p - q\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} - 2 p q + q}, \\
  c_{1,0,2} &= - \frac{q \left(p - 1\right)^{2} \left(r - 1\right)}{p^{2} - 2 p q + q}, \\
  c_{1,1,0} &= - \frac{q \left(p - 1\right)^{2}}{p^{2} - 2 p q + q}, \\
  c_{2,2,0} &= - \frac{p q \left(p - 1\right) \left(q - 1\right)}{p^{2} - 2 p q + q}, \\
  c_{2,2,2} &= - \frac{p q \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} - 2 p q + q}.
\end{align*}\end{small}
\noindent\textbf{Region 2 ($P_8 \le 0$)} (total weight $1 + \sum c = \frac{q r \left(2 p q r - p q - p r - q r\right)}{p q r - p q - r}$):
\begin{small}\begin{align*}
  c_{0,0,2} &= - \frac{\left(r - 1\right) \left(p q - p r - q r + 2 r\right)}{p q r - p q - r}, \\
  c_{0,1,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p q r - p q - r}, \\
  c_{0,2,0} &= \frac{p^{3} q^{2} r - p^{3} q^{2} - p^{3} q r + p^{3} q - 2 p^{2} q^{2} r + p^{2} q^{2} + p^{2} r + 3 p q^{2} r - p q^{2} - p q r - q^{2} r}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{0,2,2} &= \frac{\left(r - 1\right) \left(p^{3} q^{2} r - p^{3} q^{2} - p^{3} q r + p^{3} q - 2 p^{2} q^{2} r + p^{2} q^{2} + p^{2} r + 3 p q^{2} r - p q^{2} - p q r - q^{2} r\right)}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{1,0,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p q r - p q - r}, \\
  c_{1,1,0} &= \frac{r \left(p - 1\right) \left(q - 1\right)}{p q r - p q - r}, \\
  c_{1,2,0} &= - \frac{\left(p - 1\right) \left(p^{2} q^{2} r - p^{2} q^{2} + p^{2} q r - p^{2} r - 3 p q^{2} r + p q^{2} + p q r + q^{2} r\right)}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{1,2,2} &= - \frac{\left(p - 1\right) \left(r - 1\right) \left(p^{2} q^{2} r - p^{2} q^{2} + p^{2} q r - p^{2} r - 3 p q^{2} r + p q^{2} + p q r + q^{2} r\right)}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{2,2,0} &= \frac{q \left(p - 1\right) \left(2 p q r - p q - p r - q r\right)}{p \left(p q r - p q - r\right)}, \\
  c_{2,2,2} &= \frac{q \left(p - 1\right) \left(r - 1\right) \left(2 p q r - p q - p r - q r\right)}{p \left(p q r - p q - r\right)}.
\end{align*}\end{small}

\subsection*{Super-Case W9\_M6}
\noindent\textbf{Region 1 ($P_9 \ge 0$)}. Define
\begin{align*}
  D_{9,1} &= p^{2} q r - p^{2} q - 2 p q^{2} r + 2 p q^{2} + p q r - p r + q^{2} r \\
  &\quad {}- q^{2}, \\
  N_{9,1,1} &= p^{2} q^{2} r - p^{2} q^{2} - 3 p^{2} q r + p^{2} q + p^{2} r \\
  &\quad {}+ p q^{2} r + p q r - q^{2} r, \\
  N_{9,1,2} &= p^{3} q^{2} r - p^{3} q^{2} - p^{3} q r + p^{3} q - 2 p^{2} q^{3} r \\
  &\quad {}+ 2 p^{2} q^{3} + 4 p^{2} q^{2} r - 3 p^{2} q^{2} - 3 p^{2} q r \\
  &\quad {}+ p^{2} q + p^{2} r - p q^{3} r + p q^{3} + p q^{2} r + q^{3} r \\
  &\quad {}- q^{3} - q^{2} r, \\
  N_{9,1,3} &= p^{3} q^{2} r - p^{3} q^{2} - 4 p^{2} q^{2} r + 3 p^{2} q^{2} \\
  &\quad {}+ 3 p^{2} q r - p^{2} q - p^{2} r + 2 p q^{3} r - 2 p q^{3} \\
  &\quad {}- p q^{2} r - q^{3} r + q^{3} + q^{2} r, \\
  N_{9,1,4} &= p^{4} q^{2} r - p^{4} q^{2} - p^{4} q r^{2} + p^{4} q r \\
  &\quad {}- 2 p^{3} q^{3} r + 2 p^{3} q^{3} + 2 p^{3} q^{2} r^{2} \\
  &\quad {}- p^{3} q^{2} r - p^{3} q r^{2} - p^{3} q r + p^{3} r^{2} \\
  &\quad {}+ p^{2} q^{3} r - p^{2} q^{3} - 3 p^{2} q^{2} r^{2} \\
  &\quad {}+ 3 p^{2} q^{2} r + 3 p^{2} q r^{2} - p^{2} q r - p^{2} r^{2} \\
  &\quad {}+ 2 p q^{3} r^{2} - 2 p q^{3} r - 2 p q^{2} r^{2} - q^{3} r^{2} \\
  &\quad {}+ q^{3} r + q^{2} r^{2}.
\end{align*}
\begin{small}\begin{align*}
  1 + \sum c &= - \frac{q r N_{9,1,1}}{D_{9,1}}, \\
  c_{0,0,2} &= - \frac{N_{9,1,4}}{p^{2} q D_{9,1}}, \\
  c_{0,1,2} &= \frac{r \left(p - 1\right) N_{9,1,2}}{p^{2} q D_{9,1}}, \\
  c_{0,2,0} &= \frac{\left(p - q\right) \left(q - 1\right) \left(p^{2} q r - p^{2} q + p q r - p r - q r\right)}{p D_{9,1}}, \\
  c_{0,2,2} &= \frac{\left(p - q\right) \left(q - 1\right) \left(r - 1\right) \left(p^{2} q r - p^{2} q + p q r - p r - q r\right)}{p D_{9,1}}, \\
  c_{1,0,2} &= - \frac{r \left(p - 1\right) N_{9,1,3}}{p^{2} q D_{9,1}}, \\
  c_{1,1,0} &= - \frac{q^{2} \left(p - 1\right)^{2} \left(p r - p - r\right)}{p D_{9,1}}, \\
  c_{1,1,2} &= - \frac{\left(p - 1\right) (q r - q - r) P_9}{p^{2} q D_{9,1}}, \\
  c_{2,0,2} &= \frac{r \left(p - 1\right) \left(p - q\right) \left(r - 1\right) \left(2 p q - p - q\right)}{p D_{9,1}}, \\
  c_{2,1,0} &= \frac{r \left(p - 1\right) \left(p - q\right) \left(2 p q - p - q\right)}{p D_{9,1}}, \\
  c_{2,2,0} &= - \frac{\left(p - 1\right) \left(q - 1\right) \left(p^{2} q^{2} r - p^{2} q^{2} - 2 p^{2} q r + p^{2} r + p q^{2} r - q^{2} r\right)}{p D_{9,1}}, \\
  c_{2,2,2} &= - \frac{\left(p - 1\right) \left(q - 1\right) \left(r - 1\right) \left(p^{2} q^{2} r - p^{2} q^{2} - 2 p^{2} q r + p^{2} r + p q^{2} r - q^{2} r\right)}{p D_{9,1}}.
\end{align*}\end{small}
\noindent\textbf{Region 2 ($P_9 \le 0$)}. Define
\begin{align*}
  D_{9,2} &= p^{2} q r - p^{2} q - r, \\
  N_{9,2,1} &= p^{4} q^{2} r - p^{4} q^{2} - p^{4} q r + p^{4} q - p^{3} q^{2} r \\
  &\quad {}+ p^{3} q^{2} + p^{2} q^{2} r - p^{2} q^{2} - p^{2} q r + p^{2} r \\
  &\quad {}+ p q^{2} r - q^{2} r, \\
  N_{9,2,2} &= p^{3} q^{2} r - p^{3} q^{2} - 2 p^{2} q^{2} r + p^{2} q^{2} \\
  &\quad {}+ 2 p^{2} q r - p^{2} r - p q^{2} r + q^{2} r.
\end{align*}
\begin{small}\begin{align*}
  1 + \sum c &= \frac{q r \left(2 p^{2} q r - p^{2} q - p^{2} r - q r\right)}{D_{9,2}}, \\
  c_{0,0,2} &= - \frac{\left(r - 1\right) \left(p^{2} q - p^{2} r - q r + 2 r\right)}{D_{9,2}}, \\
  c_{0,1,2} &= \frac{r \left(p - 1\right) \left(p + 1\right) \left(q - 1\right) \left(r - 1\right)}{D_{9,2}}, \\
  c_{0,2,0} &= \frac{p^{4} q^{2} r - p^{4} q^{2} - p^{4} q r + p^{4} q - p^{3} q^{2} r + p^{3} q^{2} + p^{2} q^{2} r - p^{2} q^{2} - p^{2} q r + p^{2} r + p q^{2} r - q^{2} r}{p^{2} D_{9,2}}, \\
  c_{0,2,2} &= \frac{\left(r - 1\right) N_{9,2,1}}{p^{2} D_{9,2}}, \\
  c_{1,0,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{D_{9,2}}, \\
  c_{1,1,0} &= \frac{r \left(p - 1\right) \left(q - 1\right)}{D_{9,2}}, \\
  c_{1,2,0} &= - \frac{\left(p - 1\right) N_{9,2,2}}{p^{2} D_{9,2}}, \\
  c_{1,2,2} &= - \frac{\left(p - 1\right) \left(r - 1\right) N_{9,2,2}}{p^{2} D_{9,2}}, \\
  c_{2,0,2} &= \frac{p r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{D_{9,2}}, \\
  c_{2,1,0} &= \frac{p r \left(p - 1\right) \left(q - 1\right)}{D_{9,2}}, \\
  c_{2,2,0} &= \frac{\left(p - 1\right) \left(2 p^{2} q^{2} r - p^{2} q^{2} - 2 p^{2} q r + p^{2} r - q^{2} r\right)}{p D_{9,2}}, \\
  c_{2,2,2} &= \frac{\left(p - 1\right) \left(r - 1\right) \left(2 p^{2} q^{2} r - p^{2} q^{2} - 2 p^{2} q r + p^{2} r - q^{2} r\right)}{p D_{9,2}}.
\end{align*}\end{small}

\subsection*{Super-Case W10\_H}
\noindent\textbf{Region 1 ($A_{10} \le 0$)} (total weight $1 + \sum c = \frac{q r \left(2 p q r - p q - p r - q r\right)}{p q r - p q - r}$):
\begin{small}\begin{align*}
  c_{0,0,2} &= - \frac{\left(r - 1\right) \left(p q - p r - q r + 2 r\right)}{p q r - p q - r}, \\
  c_{0,1,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p q r - p q - r}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{q \left(q - 1\right) \left(r - 1\right) \left(p r - p - r\right)}{p q r - p q - r}, \\
  c_{1,0,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p q r - p q - r}, \\
  c_{1,1,0} &= \frac{r \left(p - 1\right) \left(q - 1\right)}{p q r - p q - r}, \\
  c_{1,2,0} &= \frac{r \left(p - 1\right) \left(q - 1\right)^{2}}{p q r - p q - r}, \\
  c_{2,2,2} &= \frac{p r \left(q - 1\right)^{2} \left(r - 1\right)}{p q r - p q - r}.
\end{align*}\end{small}
\noindent\textbf{Region 2 ($A_{10} \ge 0,\, B_{10} \ge 0$)}. Define
\begin{align*}
  D_{10,2} &= p^{2} q^{2} - p^{2} q - p^{2} r + p^{2} - 2 p q^{2} r + 2 p q r + p r \\
  &\quad {}+ q^{2} r - q r.
\end{align*}
\begin{small}\begin{align*}
  1 + \sum c &= - \frac{p q r \left(p q^{2} r - p q^{2} + p q - p - q r\right)}{D_{10,2}}, \\
  c_{0,0,2} &= - \frac{B_{10}}{p q D_{10,2}}, \\
  c_{0,1,2} &= \frac{r \left(q - 1\right) \left(p^{2} q^{2} - p^{2} q - p^{2} r + p^{2} - p q^{2} r - p q^{2} + 2 p q r - p q + q^{2}\right)}{q D_{10,2}}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{p \left(q - 1\right) \left(r - 1\right) \left(p q^{2} - p q - p r + p - q^{2} r + 2 q r\right)}{D_{10,2}}, \\
  c_{1,0,2} &= \frac{q r \left(p - 1\right) \left(p^{2} q + p^{2} r - 2 p^{2} - 2 p q r + p + q r\right)}{p D_{10,2}}, \\
  c_{1,1,0} &= - \frac{r \left(p - 1\right) \left(q - 1\right) \left(p q + p - q\right)}{D_{10,2}}, \\
  c_{1,2,0} &= - \frac{r \left(p - 1\right) \left(q - 1\right)^{2} \left(p q + p - q\right)}{D_{10,2}}, \\
  c_{2,0,2} &= - \frac{r A_{10}}{q D_{10,2}}, \\
  c_{2,1,2} &= - \frac{r \left(q - 1\right) A_{10}}{q D_{10,2}}, \\
  c_{2,2,2} &= - \frac{p r \left(q - 1\right)^{2} \left(r - 1\right) \left(p q + p - q\right)}{D_{10,2}}.
\end{align*}\end{small}
\noindent\textbf{Region 3 ($B_{10} \le 0,\, C_{10} \le 0$)}. Define
\begin{align*}
  D_{10,3} &= p^{3} q^{2} r - p^{3} q + p^{3} r^{2} - 2 p^{3} r + p^{3} \\
  &\quad {}- 2 p^{2} q^{2} r^{2} - p^{2} q^{2} r + 2 p^{2} q r - p^{2} r^{2} \\
  &\quad {}+ p^{2} r + 3 p q^{2} r^{2} - p q r - q^{2} r^{2}, \\
  N_{10,3,1} &= p^{2} q^{2} r + p^{2} q r - 2 p^{2} q - p^{2} r + p^{2} \\
  &\quad {}- p q^{2} r^{2} - p q^{2} r + p q r + q^{2} r^{2}, \\
  N_{10,3,2} &= p^{2} q^{2} - p^{2} q - p^{2} r^{2} + p^{2} r + p q^{2} r^{2} \\
  &\quad {}- 3 p q^{2} r + p q r^{2} + q^{2} r, \\
  N_{10,3,3} &= p^{3} q r - p^{3} q - p^{3} r^{2} + p^{3} r + p^{2} q^{2} r^{2} \\
  &\quad {}- p^{2} q r + p^{2} r^{2} - p^{2} r - 2 p q^{2} r^{2} + p q r \\
  &\quad {}+ q^{2} r^{2}, \\
  N_{10,3,4} &= p^{3} q^{2} - p^{3} q - p^{3} r^{2} + p^{3} r + p^{2} q^{2} r^{2} \\
  &\quad {}- 2 p^{2} q^{2} r + p^{2} q r^{2} + p^{2} q r + p^{2} r^{2} - p^{2} r \\
  &\quad {}- 2 p q^{2} r^{2} + p q^{2} r - p q r^{2} + q^{2} r^{2}.
\end{align*}
\begin{small}\begin{align*}
  1 + \sum c &= - \frac{p^{2} q r \left(r - 1\right) \left(p^{2} q - p^{2} r + p q^{2} r - 2 p q + p r + p - q^{2} r\right)}{D_{10,3}}, \\
  c_{0,1,2} &= \frac{p \left(q - 1\right) \left(r - 1\right) \left(p^{2} q r + p^{2} q + p^{2} r - p^{2} - p q r^{2} - 3 p q r + q r^{2} + q r\right)}{D_{10,3}}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{p \left(q - 1\right) \left(r - 1\right) N_{10,3,1}}{D_{10,3}}, \\
  c_{1,0,0} &= \frac{\left(p - 1\right) B_{10}}{q D_{10,3}}, \\
  c_{1,0,2} &= \frac{p q \left(p - 1\right) \left(r - 1\right) \left(p^{2} q - p^{2} r - 2 p q r + p r^{2} + 2 p r + q r - r^{2} - r\right)}{D_{10,3}}, \\
  c_{1,1,0} &= - \frac{p \left(p - 1\right) \left(q - 1\right) N_{10,3,2}}{q D_{10,3}}, \\
  c_{1,2,0} &= - \frac{\left(p - 1\right) \left(q - 1\right) N_{10,3,3}}{D_{10,3}}, \\
  c_{2,0,2} &= - \frac{p \left(r - 1\right) N_{10,3,4}}{q D_{10,3}}, \\
  c_{2,1,2} &= - \frac{p \left(q - 1\right) \left(r - 1\right) N_{10,3,4}}{q D_{10,3}}, \\
  c_{2,2,2} &= - \frac{p \left(q - 1\right) \left(r - 1\right) N_{10,3,3}}{D_{10,3}}.
\end{align*}\end{small}

\subsection*{Super-Case W7\_E}
\noindent\textbf{Region 1 ($A_7 \ge 0,\, B_7 \ge 0$)} (total weight $1 + \sum c = - \frac{p^{2} q r \left(r - 1\right)}{p^{2} - 2 p r + r}$):
\begin{small}\begin{align*}
  c_{0,0,2} &= - \frac{p^{2} q - p^{2} r - 2 p q r + p r^{2} + q r}{q \left(p^{2} - 2 p r + r\right)}, \\
  c_{0,1,2} &= \frac{r \left(p^{2} q - p^{2} - p q r - p q + p r + q\right)}{q \left(p^{2} - 2 p r + r\right)}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{p \left(p - r\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{1,1,0} &= - \frac{r \left(p - 1\right)^{2}}{p^{2} - 2 p r + r}, \\
  c_{1,2,0} &= - \frac{r \left(p - 1\right)^{2} \left(q - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{2,0,2} &= - \frac{p r \left(p - 1\right) \left(r - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{2,2,2} &= - \frac{p r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} - 2 p r + r}.
\end{align*}\end{small}
\noindent\textbf{Region 2 ($A_7 \le 0,\, C_7 \le 0$)} (total weight $1 + \sum c = - \frac{p^{2} q r \left(r - 1\right)}{p^{2} - 2 p r + r}$):
\begin{small}\begin{align*}
  c_{0,1,2} &= \frac{p \left(p - r\right) \left(r - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{p \left(p - r\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{1,0,0} &= \frac{\left(p - 1\right) \left(p^{2} q - p^{2} r - 2 p q r + p r^{2} + q r\right)}{q \left(p^{2} - 2 p r + r\right)}, \\
  c_{1,1,0} &= - \frac{p \left(p - 1\right) \left(p - r\right) \left(q - r\right)}{q \left(p^{2} - 2 p r + r\right)}, \\
  c_{1,2,0} &= - \frac{r \left(p - 1\right)^{2} \left(q - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{2,0,2} &= - \frac{p r \left(p - 1\right) \left(r - 1\right)}{p^{2} - 2 p r + r}, \\
  c_{2,2,2} &= - \frac{p r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} - 2 p r + r}.
\end{align*}\end{small}
\noindent\textbf{Region 3 ($B_7 \le 0,\, D_7 \le 0$)} (total weight $1 + \sum c = \frac{q r \left(2 p q r - p q - p r - q r\right)}{p q r - p q - r}$):
\begin{small}\begin{align*}
  c_{0,0,2} &= - \frac{p^{3} q r - p^{3} q - p^{3} r^{2} + p^{3} r + p^{2} q r^{2} + p^{2} r^{2} - 2 p^{2} r - 3 p q r^{2} + p q r + p r^{2} + q r^{2}}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{0,1,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(r - 1\right)}{p q r - p q - r}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{\left(q - 1\right) \left(p^{3} q r^{2} - 2 p^{3} q r + p^{3} q - 2 p^{2} q r^{2} + p^{2} q r + p^{2} r + 3 p q r^{2} - p q r - p r^{2} - q r^{2}\right)}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{1,0,2} &= - \frac{r \left(p - 1\right) \left(p^{2} q r - p^{2} - 3 p q r + p q + p r + q r\right)}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{1,1,0} &= \frac{r \left(p - 1\right) \left(q - 1\right)}{p q r - p q - r}, \\
  c_{1,2,0} &= \frac{r \left(p - 1\right) \left(q - 1\right)^{2}}{p q r - p q - r}, \\
  c_{1,2,2} &= - \frac{r \left(p - 1\right) \left(q - 1\right) \left(p^{2} q r - p^{2} - 3 p q r + p q + p r + q r\right)}{p^{2} \left(p q r - p q - r\right)}, \\
  c_{2,0,2} &= \frac{r \left(p - 1\right) \left(2 p q r - p q - p r - q r\right)}{p \left(p q r - p q - r\right)}, \\
  c_{2,2,2} &= \frac{r \left(p - 1\right) \left(q - 1\right) \left(2 p q r - p q - p r - q r\right)}{p \left(p q r - p q - r\right)}.
\end{align*}\end{small}
\noindent\textbf{Region 4 ($C_7 \ge 0,\, D_7 \ge 0$)} (total weight $1 + \sum c = - \frac{p^{2} q \left(r - 1\right) \left(p q - p r + q r\right)}{p^{2} r - p^{2} - 2 p q r + p q + q r}$):
\begin{small}\begin{align*}
  c_{0,1,2} &= \frac{p \left(p - r\right) \left(q - 1\right) \left(r - 1\right)}{p^{2} r - p^{2} - 2 p q r + p q + q r}, \\
  c_{0,2,0} &= q - 1, \\
  c_{0,2,2} &= \frac{p \left(p - r\right) \left(q - 1\right)^{2} \left(r - 1\right)}{p^{2} r - p^{2} - 2 p q r + p q + q r}, \\
  c_{1,0,0} &= - \frac{p^{3} q r - p^{3} q - p^{3} r^{2} + p^{3} r + p^{2} q r^{2} + p^{2} r^{2} - 2 p^{2} r - 3 p q r^{2} + p q r + p r^{2} + q r^{2}}{r \left(p^{2} r - p^{2} - 2 p q r + p q + q r\right)}, \\
  c_{1,0,2} &= \frac{p \left(p - r\right) \left(r - 1\right) \left(p q - p r + r\right)}{r \left(p^{2} r - p^{2} - 2 p q r + p q + q r\right)}, \\
  c_{1,1,0} &= \frac{p \left(p - r\right) \left(q - 1\right)}{p^{2} r - p^{2} - 2 p q r + p q + q r}, \\
  c_{1,2,0} &= - \frac{\left(q - 1\right) \left(p^{3} q r - p^{3} q - p^{3} r^{2} + p^{3} r + p^{2} q r^{2} - p^{2} q r + p^{2} r^{2} - p^{2} r - 2 p q r^{2} + p q r + q r^{2}\right)}{r \left(p^{2} r - p^{2} - 2 p q r + p q + q r\right)}, \\
  c_{1,2,2} &= \frac{p \left(p - r\right) \left(q - 1\right) \left(r - 1\right) \left(p q - p r + r\right)}{r \left(p^{2} r - p^{2} - 2 p q r + p q + q r\right)}, \\
  c_{2,0,2} &= - \frac{p \left(p - 1\right) \left(r - 1\right) \left(p q - p r + q r\right)}{p^{2} r - p^{2} - 2 p q r + p q + q r}, \\
  c_{2,2,2} &= - \frac{p \left(p - 1\right) \left(q - 1\right) \left(r - 1\right) \left(p q - p r + q r\right)}{p^{2} r - p^{2} - 2 p q r + p q + q r}.
\end{align*}\end{small}

All rational formulas for the multi-region witnesses and full symbolic positivity/slack/coverage assertions are machine-checked in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}.

\section{Branch-to-Certificate Audit Index (Section~5 $\leftrightarrow$ \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py})}\label{app:branch_index}

Table~\ref{tab:branch_index} maps every Section~5 case-split branch across all eight signatures $\#1$--$\#8$ directly to its exact label prefix(es) in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py} (\texttt{--list-cases}), enabling one-to-one verification that no case-tree branch is omitted.

\begin{table}[!htbp]
\centering
\caption{One-to-one correspondence between Section~5 branches and all $115$ super-cases ($219$ rational regions: $9/16$ for $\#1$ plus $106/203$ for $\#2$--$\#8$) verified in \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py}.}
\label{tab:branch_index}
\scriptsize
\begin{tabularx}{\linewidth}{@{}l l c c X@{}}
\toprule
Sig & Section~5 Stage / Branch & Cases & Regs & Exact \texttt{verify\_pd\_weak\_tiling\_all8\_lean\_handoff.py} Label Prefixes \\
\midrule
$\#1$ & Balanced Core (Sec.~\ref{sec:sig1}) & 9 & 16 & \texttt{W1\_A, W2\_D, W3\_F, W5\_I, W6\_M11, W8\_G, W9\_M6, W10\_H, W7\_E} \\
\midrule
$\#2$ & Stage~2 ($p^2 r$) & 4 & 6 & \texttt{S2-p\^{}2r (pq\^{}2|pq\^{}2r, p\^{}2q\^{}2|p\^{}2q\^{}2r)} \\
$\#2$ & Stage~3 ($p^2 q r$) & 4 & 5 & \texttt{S2-p\^{}2qr (pq\^{}2|pq\^{}2r, p\^{}2q\^{}2|p\^{}2q\^{}2r)} \\
$\#2$ & Stage~4 ($p^2 q$) & 5 & 7 & \texttt{S2-p\^{}2q (...)} (3 direct pairs + 2 sub-branches on $\{pr, pqr\}$) \\
\midrule
$\#3$ & Stages~2--3 Br.~A ($M \notin Z_A$) & 4 & 8 & \texttt{S3-pq\^{}2 A (p\^{}2q|p\^{}2qr)}, \texttt{S3-pq\^{}2r A (p\^{}2q|p\^{}2qr)} \\
$\#3$ & Stages~2--3 Br.~B ($M \in Z_A$) & 2 & 2 & \texttt{S3-pq\^{}2 B (Type-P/Q)}, \texttt{S3-pq\^{}2r B (Type-P/Q)} \\
$\#3$ & Stage~4 ($pr$, Br.~A \& B) & 3 & 8 & \texttt{S3-pr A (pqr,p\^{}2q|p\^{}2qr)}, \texttt{S3-pr B (pqr)} \\
\midrule
$\#4$ & Stages~2--3 Br.~A ($M \notin Z_A$) & 4 & 18 & \texttt{S4-pqr\^{}2 A (p\^{}2r|p\^{}2qr)}, \texttt{S4-pr\^{}2 A (p\^{}2r|p\^{}2qr)} \\
$\#4$ & Stages~2--3 Br.~B ($M \in Z_A$) & 4 & 5 & \texttt{S4-pqr\^{}2 B (p\^{}2r|p\^{}2qr,p\^{}2q\^{}2,p\^{}2q\^{}2r)}, \texttt{S4-pr\^{}2 B (...)} \\
$\#4$ & Stage~4 ($pq$, Br.~A \& B) & 4 & 7 & \texttt{S4-pq A (p\^{}2r|p\^{}2qr)}, \texttt{S4-pq B (p\^{}2r|p\^{}2qr,p\^{}2q\^{}2,p\^{}2q\^{}2r)} \\
\midrule
$\#5$ & Stage~2 ($p^2 q^2 r$) & 2 & 3 & \texttt{S5-p\^{}2q\^{}2r (pq|pqr)} \\
$\#5$ & Stage~3 ($p^2 q^2$) & 4 & 7 & \texttt{S5-p\^{}2q\^{}2 (pq)}, \texttt{S5-p\^{}2q\^{}2 (pqr, pr|pq\^{}2|pq\^{}2r)} \\
$\#5$ & Stage~4 ($p^2 r$) & 2 & 3 & \texttt{S5-p\^{}2r (pq|pqr, p\^{}2qr)} \\
\midrule
$\#6$ & Stage~2 ($p^2 q r^2$) & 4 & 14 & \texttt{S6-p\^{}2qr\^{}2 A (pr|pqr, pq\^{}2r\^{}2 | pq\^{}2,pq\^{}2r)} \\
$\#6$ & Stage~3 ($p^2 r^2$) & 8 & 18 & \texttt{S6-p\^{}2r\^{}2 A (pr, ...)} (2 cases), \texttt{S6-p\^{}2r\^{}2 A (pqr, ..., pq|pr\^{}2|pqr\^{}2)} (6 cases) \\
$\#6$ & Stage~4 ($p^2 q$, 3 subcases) & 10 & 15 & \texttt{S6-p\^{}2q (...)} (2), \texttt{S6-p\^{}2q A (...)} (2), \texttt{S6-p\^{}2q B (...)} (6) \\
\midrule
$\#7$ & Stage~2 ($p q^2 r^2$) & 9 & 14 & \texttt{S7-pq\^{}2r\^{}2 (M)}, \texttt{S7-pq\^{}2r\^{}2 (p\^{}2r|p\^{}2r\^{}2, ...)} (8 cases) \\
$\#7$ & Stage~3 ($p q^2$) & 10 & 16 & \texttt{S7-pq\^{}2 A (...)} (2), \texttt{S7-pq\^{}2 B (...)} (6), \texttt{S7-pq\^{}2 (p\^{}2r,p\^{}2q|p\^{}2q\^{}2,p\^{}2qr...)} (2) \\
$\#7$ & Stage~4 ($p r^2$) & 10 & 18 & \texttt{S7-pr\^{}2 A (...)} (2), \texttt{S7-pr\^{}2 B (...)} (6), \texttt{S7-pr\^{}2 (p\^{}2r,p\^{}2q|p\^{}2q\^{}2,p\^{}2qr...)} (2) \\
\midrule
$\#8$ & Stage~2 ($M \notin Z_A$) & 7 & 18 & \texttt{S8-M (pqr\^{}2 | pq\^{}2r\^{}2 | pq+pqr | pq+pq\^{}2r | pq\^{}2+pq\^{}2r | pq\^{}2+pqr+pq\^{}2r|q\^{}2r)} \\
$\#8$ & Stage~3 ($p^2 q^2$, Case~2) & 3 & 4 & \texttt{S8-p\^{}2q\^{}2 (pq\^{}2r\^{}2, p\^{}2q\^{}2r | p\^{}2r,q\^{}2r,p\^{}2qr|p\^{}2qr\^{}2)} \\
$\#8$ & Stage~4 ($p^2 r^2$, Case~2A) & 3 & 7 & \texttt{S8-p\^{}2r\^{}2 (pq\^{}2r\^{}2,p\^{}2qr\^{}2)}, \texttt{S8-p\^{}2r\^{}2 A (pq\^{}2r\^{}2,qr\^{}2,p\^{}2q,p\^{}2qr|p\^{}2q\^{}2r)} \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Total ($\#1$--$\#8$)}} & \textbf{115} & \textbf{219} & \textbf{All 115/115 proved over $\mathcal{C}$ (+ Unified Stage-1 \& Lemma~\ref{lem:two_prime_closure})} \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}